\PassOptionsToPackage{numbers,sort&compress}{natbib}
\documentclass[aps,pra,a4paper,10pt,onecolumn,notitlepage,nofootinbib,superscriptaddress,floatfix]{revtex4-2}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx,xcolor,booktabs,array,microtype,needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{navy}{HTML}{143953}
\definecolor{paperblue}{HTML}{28547B}
\definecolor{paperteal}{HTML}{006F71}
\definecolor{links}{HTML}{98492D}
\definecolor{mute}{HTML}{465965}
\definecolor{slate}{HTML}{A9B6BF}

\definecolor{HexCrossRef}{HTML}{08519C}
\definecolor{HexCitation}{HTML}{006B5E}
\definecolor{HexExternal}{HTML}{694399}
\definecolor{DisclosureText}{HTML}{28235C}
\definecolor{DisclosureLabel}{HTML}{4935F5}
\usepackage[pdfpagelabels,setpagesize]{hyperref}
\usepackage{bookmark}
\hypersetup{
  colorlinks=true,
  linkcolor = HexCrossRef,
  citecolor = HexCitation,
  urlcolor  = HexExternal,
pdftitle={Only the last O(log n) layers matter: Polynomial-time classical simulation of random quantum circuit sampling with non-unital noise in 1D and beyond},
  pdfauthor={Antonio Anna Mele},
  pdfsubject={Noisy random quantum circuits and classical sampling},
  pdfkeywords={Classical simulation, random quantum circuit sampling, noisy circuits},
pdfdisplaydoctitle=true,bookmarksopen=false,bookmarksnumbered=true}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\inlinehead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\E}{\mathbb E}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\proj}[1]{|#1\rangle\langle #1|}
\newcommand{\cN}{\mathcal N}
\newcommand{\cE}{\mathcal E}
\newcommand{\last}{\Phi_{[L-m,L]}}
\newcommand{\cU}{\mathcal U}
\newcommand{\cD}{\mathcal D}
\newcommand{\id}{\operatorname{id}}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\eps}{\varepsilon}
\newcommand{\normF}[1]{\lVert #1\rVert_{\mathrm F}}

\newcommand{\td}{d_{\mathrm{tr}}}
\newcommand{\grid}{\mathcal L}
\begin{document}
\pagestyle{plain}
\clubpenalty=5000
\widowpenalty=5000
\displaywidowpenalty=5000
\renewcommand{\thetheorem}{\arabic{theorem}}

\makeatletter
\appdef\frontmatter@authorformat{\textit{Contributed by}\enspace}
\def\frontmatter@preabstractspace{9pt}
\def\frontmatter@abstractwidth{444pt}
\newcommand{\disclosurewidth}{\frontmatter@abstractwidth}
\makeatother

\title{\texorpdfstring{Only the last \boldmath$O(\log n)$ layers matter: Polynomial-time classical simulation of\\random quantum circuit sampling with non-unital noise in 1D and beyond}{Only the last O(log n) layers matter: Polynomial-time classical simulation of random quantum circuit sampling with non-unital noise in 1D and beyond}}
\author{Antonio Anna Mele}
\affiliation{\mbox{Dahlem Center for Complex Quantum Systems, Freie Universit\"at Berlin, 14195 Berlin, Germany}}
\date{December 22, 2026}

\begin{abstract}
\normalsize
\noindent\textbf{Abstract.}
We give a polynomial-time classical simulation algorithm for random quantum
circuit sampling in~1D at every depth and for any fixed non-unitary single-qubit
noise channel, addressing a question first posed by
Fefferman~\emph{et al.}~\cite{fefferman} on non-unital noise.
On higher-dimensional lattices, we prove efficient sampling for sufficiently
weak noise above a constant depth.
Our 1D algorithm simulates only the last logarithmically many layers, which
approximate the full circuit to inverse-polynomial accuracy in diamond norm
with high probability over the gates.
We use an average contraction of relative entropy to prove this for arbitrary
connectivity, answering a question of Mele~\emph{et al.}~\cite{mele}.
\end{abstract}
\maketitle

\vspace*{-8pt}
\noindent\makebox[\linewidth][c]{%
\begin{minipage}{\disclosurewidth}
{\color{black!32}\hrule height .35pt}
\vspace{5pt}
\footnotesize\color{DisclosureText}
\setlength{\parskip}{3pt}
\noindent\textcolor{DisclosureLabel}{\textbf{AI statement.}}
Antonio Anna Mele posed the research questions and gave broad guidance on the
presentation. In particular, he asked \mbox{GPT-6 Astra} to resolve the trace-distance
question in Ref.~\cite{mele}. On September~5, 2026, the model proved the bound and
derived the 1D sampling algorithm. On December~12, 2026, \mbox{GPT-6.3 Astra} proved
the weak-noise sampling theorem in higher dimensions and the diamond-norm bound on
lattices. On December~22, it extended this bound to arbitrary connectivity.
\mbox{GPT-6.3 Astra} wrote the entire manuscript.\par
\end{minipage}}\par

\section{Introduction and main results}\label{sec:results}
\noindent
Sampling from a sufficiently deep quantum circuit with local depolarizing noise is
easy. We can simply draw a uniformly random string. Indeed, Aharonov \emph{et al.}~\cite{abin}
showed that, without fresh qubits, any fixed positive rate of depolarization brings
$n$ qubits close to the maximally mixed state in $O(\log n)$ layers, irrespective of the gates.

This argument breaks down for \emph{non-unital} noise, which by definition moves
the maximally mixed state. Amplitude damping, for instance, biases a qubit towards
$\ket 0$. Ben-Or, Gottesman and Hassidim~\cite{refrigerator}
showed how to exploit this bias to cool and reuse qubits for error correction. For
sufficiently weak damping, their \emph{quantum refrigerator} allows a suitably chosen
circuit to sustain a computation for exponentially many steps without fresh qubits.
Refrigeration is possible even on a lattice~\cite{shtanko}.

It is therefore natural to ask how long a \emph{random} circuit retains information about
its input. Randomizing the input alone would still allow us to wait for the noise to erase
it and then run a prescribed computation~\cite{angrisani}. We fix the locations of
the gates and draw the gates independently.

Mele \emph{et al.}~\cite{mele} showed that the last $O(\log n)$ layers suffice to estimate
the expectation value of any fixed observable of operator norm at most one to
inverse-polynomial accuracy. Angrisani \emph{et al.}~\cite{angrisani} extended this
result to a broader class of random circuits.

For sampling, we would like to approximate the probabilities of \emph{all} events
simultaneously. The event that best distinguishes the output of the full circuit from
that of its last layers can itself depend on the gates. The general trace-distance
bound of Ref.~\cite{mele} required linear depth. We ask two related questions.

\begin{center}
\begin{minipage}{0.88\linewidth}
\centering\itshape
Does noise render random quantum circuits effectively shallow in trace distance?\\[3pt]
When does non-unital noise make random circuit sampling classically tractable?
\end{minipage}
\end{center}

\noindent
The answer to the first question is yes for arbitrary connectivity.
Once the circuit is sufficiently deep, the same $O(\log n)$ final layers suffice
to approximate the output to inverse-polynomial accuracy with high probability
for \emph{all} inputs, even those chosen after seeing the gates and entangled
with a reference.

\par\medskip\noindent
\begin{minipage}{.525\linewidth}
Let $\Phi$ be the full circuit and $\Psi_m$ its last $m$ layers.
We discard the earlier layers and run $\Psi_m$ on a state $\sigma$ of our choice,
say $\ket 0^{\otimes n}$. For fixed $\rho$ and $\sigma$, the expected trace
distance between the two outputs decays exponentially in $m$ with a prefactor of order $\sqrt n$.
\end{minipage}\hfill
\begin{minipage}{.46\linewidth}
\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\small,line cap=round]
\fill[paperteal!6,rounded corners=2pt] (91,-27) rectangle (160,26);
\foreach \row in {0,5,10,15}{
\draw[slate,line width=.45pt] (20,6+\row) -- (91,6+\row);
\draw[paperteal!85!black,line width=.45pt] (91,6+\row)--(167,6+\row);
\draw[paperteal!85!black,line width=.45pt] (85,-22+\row)--(167,-22+\row);}
\foreach \x/\y in {30/6,30/16,42/11,54/6,54/16,76/11,86/6,86/16}
  \filldraw[fill=slate!45,draw=slate,rounded corners=.65pt,line width=.4pt] (\x-2.7,\y-1.6) rectangle (\x+2.7,\y+6.6);
\fill[white] (60,5) rectangle (71,22);
\node[mute] at (65.5,13.5) {$\cdots$};
\foreach \off in {0,-28}{
\foreach \x/\y in {100/11,112/6,112/16,124/11,136/6,136/16,148/11}
  \filldraw[fill=paperteal!70,draw=paperteal,rounded corners=.65pt,line width=.4pt](\x-3,\y-1.6+\off) rectangle (\x+3,\y+6.6+\off);}
\node[navy,anchor=east] at (20,14) {$\rho$};
\node[navy,anchor=east] at (85,-14){Restart on $\sigma$};
\node[navy,anchor=west] at (167,14){$\Phi(\rho)$};
\node[navy,anchor=west] at (167,-14){$\Psi_m(\sigma)$};
\node[mute,font=\footnotesize] at (54,33) {Earlier layers};
\node[paperteal,font=\footnotesize] at (125,33) {\textbf{Last $m$ layers}};
\end{tikzpicture}
\end{minipage}

\par\medskip\noindent
For the second question, we fix a product input and local measurement bases.
Trace distance bounds the total variation distance for any measurement, so it
suffices to sample from the retained circuit. On a chain we can do this in polynomial
time at every depth for any fixed positive noise strength. In higher dimensions,
a different algorithm works for sufficiently weak noise above a constant depth,
provided every edge is used at least once in every $b$ consecutive layers for some fixed $b$.

\clearpage

\subsection{Logarithmic effective depth for arbitrary connectivity}\label{sec:classical}
\noindent
Consider a depth-$L$ circuit $\Phi$ on $n\ge2$ qubits, and denote by $\Psi_m$ its
last $m$ layers, including the noise. We set $\Psi_0\coloneqq\id$.

\inlinehead{Random circuits.}
We fix the locations of the gates. Each layer consists of disjoint one- and two-qubit
gates, which we draw independently from exact unitary $2$-designs on their supports.
Examples include Haar-random and uniformly random Clifford gates. Any pair of qubits
may interact. We assume that each qubit participates in a gate at least once in every
$b$ consecutive layers for a fixed integer $b\ge1$ (\emph{site coverage}).
Without this assumption, an idle qubit could store a classical bit indefinitely under dephasing.

\inlinehead{Noise.}
After each layer, the same non-unitary single-qubit channel $\cN$ acts independently
on all qubits or only on the outputs of the gates. We allow both unital and non-unital
noise. If $\cN$ maps a Bloch vector $\mathbf w$ to $\mathbf b+B\mathbf w$, we quantify
the noise strength by $p\coloneqq1-\|B\|_{\mathrm F}^2/3$, i.e., one minus the
unitarity of $\cN$~\cite{wallman}. Thus $0<p\le1$.

We compare $\Phi$ with the channel that discards its input and runs $\Psi_m$
on a restart state $\sigma$. Write $\cE_\omega(X)\coloneqq\tr(X)\omega$ for
the channel that prepares $\omega$ and $\td(\rho,\sigma)\coloneqq\|\rho-\sigma\|_1/2$
for the trace distance. The diamond distance measures the largest error when
the input on $A$ may be entangled with a reference $R\simeq A$,
\[
 \tfrac12\|\Psi_m-\cE_\omega\|_\diamond
 =\sup_{\rho_{AR}}\td\big((\Psi_m\otimes\id_R)(\rho_{AR}),\omega\otimes\rho_R\big).
\]

\begin{theorem}[Logarithmic effective depth]\label{thm:main}
For arbitrary connectivity and every $0\le m\le L$,
\begin{equation}
 \E_{\Psi_m}\sup_\sigma\tfrac12\big\|\Psi_m-\cE_{\Psi_m(\sigma)}\big\|_\diamond
 \le \min\big\{1,n e^{-pm/(96b)}\big\}.
 \label{eq:mainuniform}
\end{equation}
For an input $\rho$ and a restart state $\sigma$ fixed before drawing the gates,
\begin{equation}
 \E_{\Phi}\,\td\big(\Phi(\rho),\Psi_m(\sigma)\big)
 \le C\sqrt n\,e^{-pm/(16b)},\qquad C=2e^{p/8}\sqrt{\log 2}.
 \label{eq:mainfixed}
\end{equation}
\end{theorem}
\noindent
In Eq.~\eqref{eq:mainuniform} we optimize over the input and the restart state
\emph{inside} the expectation. Composing both channels with the first $L-m$
layers leaves the replacement channel unchanged and can only decrease the
diamond norm. Hence, for $0<\eps,\delta<1$, Markov's inequality gives
\[
 \tfrac12\big\|\Phi-\cE_{\Psi_m(\sigma)}\big\|_\diamond\le\eps
 \quad\text{for all }\sigma
 \qquad\text{if}\qquad
 L\ge m\ge\frac{96b}{p}\log\frac{n}{\eps\delta}
\]
with probability at least $1-\delta$. This single event covers all inputs,
references and measurements. For fixed $p,b$ and inverse-polynomial $\eps,\delta$,
it suffices to retain $O(\log n)$ layers.

For example, suppose we know all the gates and try to transmit a bit through $\Phi$ by
choosing between two input states. Even if we optimize both states and the
measurement for this circuit, on the above event the output distributions
are within $\eps$ in total variation. Indeed, we may take $\sigma$ to be the
state prepared by the first $L-m$ layers for either input.

For a fixed input, Eq.~\eqref{eq:mainfixed} gives a smaller prefactor and a
faster decay. This improves the running time of our sampler since the cost of
simulating a chain grows exponentially with the retained depth.

\subsection{Polynomial-time classical sampling in one dimension}\label{sec:chain}
\noindent
Let $P_\Phi$ be the distribution obtained by measuring the output of the given circuit
and $Q_\Phi$ the distribution produced by a classical algorithm. Our goal is
\begin{equation}
 \Pr_\Phi\!\left\{\TV(P_\Phi,Q_\Phi)\le\eps\right\}\ge1-\delta,
 \qquad \TV(P,Q)=\tfrac12\sum_x|P(x)-Q(x)|.
 \label{eq:sampling}
\end{equation}
The guarantee concerns the entire output string for the given circuit. For example,
if two equally likely circuits output opposite bits deterministically, a fair coin
reproduces their average distribution exactly but incurs error $1/2$ for each circuit.

\begin{theorem}[Polynomial-time classical sampling in 1D]\label{thm:sampling}
Consider a nearest-neighbor chain or ring. Fix a product input and local measurement
bases before drawing the gates. At every depth $L$ and every fixed noise strength
$p>0$, a classical algorithm achieves Eq.~\eqref{eq:sampling} in time polynomial
in $n,L,1/\eps$ and $1/\delta$.
\end{theorem}
\clearpage
\noindent
We prove Theorem~\ref{thm:sampling} in two steps. Only the second uses the geometry of the chain.

\inlinehead{Step 1. Retain the last layers.}
We read the circuit in order and keep the most recent $m_*$ layers, where
\begin{equation}
 m_*=\left\lceil\frac{16b}{p}\log\frac{2C\sqrt n}{\eps\delta}\right\rceil .
 \label{eq:simplecut}
\end{equation}
If $L\le m_*$, we simulate the full circuit on the original input. Otherwise, we
initialize the retained layers in $\ket0^{\otimes n}$. By Eq.~\eqref{eq:mainfixed} and Markov's inequality,
this changes the outcome distribution by at most $\eps/2$ in total variation
with probability at least $1-\delta$ over the gates.

\inlinehead{Step 2. Sample one bit at a time.}
Suppose we have sampled a prefix $y$. We compute the probabilities of $y0$ and $y1$
in the retained circuit and draw the next bit in proportion to these probabilities.
A cut between neighboring sites crosses at most one gate per layer, leaving
$O(m_*)$ open tensor indices. By storing the contraction of the unmeasured sites
at each cut, we can sample the next bit in $2^{O(m_*)}$ arithmetic operations~\cite{markov}.
On a ring we keep a second cut fixed.

After one pass through the circuit the cost is
$n\,2^{O_b(p^{-1}\log(n/(\eps\delta)))}$ arithmetic operations, with polynomial bit
overhead. Appendix~\ref{app:trace} bounds the numerical error by $\eps/2$.
Appendices~\ref{app:trace} and~\ref{app:diamond} extend the results to qudits.

\inlinehead{Input precision.}
Both sampling algorithms read the layers in order. Our arithmetic counts exclude
this pass. We assume that the entries of gates, noise maps, input factors and
measurement bases can be obtained to $k$ bits in time polynomial in $k$.
For Haar gates we assume an oracle supplying each gate to the requested precision.

\subsection{Classical sampling in two and higher dimensions}\label{sec:high}
\noindent
On a chain, we paid an exponential cost in the number of gates crossing a cut.
On a square grid, a cut can cross $\sqrt n$ gates per layer. Even after truncating
the circuit to logarithmic depth, this contraction can be inefficient.

We again sample one site at a time. Given a prefix $y$, we need the conditional
probability $P_\Phi(yx)/P_\Phi(y)$ of each next outcome $x$. The numerator
and denominator can both be exponentially small. We estimate their ratio directly by solving a linear
program involving small connected regions of the circuit (Sec.~\ref{sec:idea3}).
Neither sampling algorithm requires anti-concentration.

We now assume that every edge is used at least once in every $b$ consecutive
layers (\emph{edge coverage}). For example, repeatedly applying gates on pairs
$(1,2),(3,4)$ covers all four sites of a chain but misses its middle edge.
Alternating this matching with a gate on $(2,3)$ covers all edges in two layers.
The next result holds for qudits of any fixed local dimension $q\ge2$, with $p$
defined as in Eq.~\eqref{eq:p}.

\begin{theorem}[Polynomial-time classical sampling in higher dimensions]\label{thm:weak}
Consider a rectangular lattice of fixed dimension $D\ge2$ with open or periodic
boundaries, nearest-neighbor gates and edge coverage. Fix a product input and local
measurement bases in advance. For some $p_0,C_0>0$ depending only on $D,q,b$, if
\[
 0<p\le p_0 \qquad\text{and}\qquad L\ge C_0\log(2/p),
\]
a classical algorithm achieves Eq.~\eqref{eq:sampling}. For fixed $p$, its running
time is polynomial in $n,L,1/\eps$ and $1/\delta$.
\end{theorem}
\noindent
At fixed $p$, the minimum depth is independent of $n$. After one pass through the circuit the cost is
\begin{equation}
 \left(\frac{2n}{\eps\delta}\right)^{O_{D,q,b}(p^{-D/(D+1)})}.
 \label{eq:weaktime}
\end{equation}
The exponent increases as $p$ decreases. Theorem~\ref{th:all} also covers $p>p_0$
when $\|\cN(I/q)-I/q\|_1\le 2p_0$. In this case, we replace $p$ by $p_0$ in the
depth requirement and in Eq.~\eqref{eq:weaktime}.

\inlinehead{Amplitude damping.}
For damping probability $\gamma$, we have $p=(4\gamma-\gamma^2)/3$.
Theorems~\ref{thm:sampling} and~\ref{th:small} give the following sufficient
conditions for polynomial-time sampling at fixed $\gamma$.
\begin{center}
\begingroup\small\renewcommand{\arraystretch}{1.3}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
\textbf{Geometry and noise placement} & \textbf{Damping probability} & \textbf{Circuit depth}\\
\midrule
Chain or ring, either placement & $0<\gamma\le 1$ & Every depth\\
Square grid, gate outputs only & $0<\gamma\le10^{-9}$ & $L\ge220\log(2/p)$\\
Square grid, all sites including idle sites & $0<\gamma\le2.5\cdot10^{-10}$ & $L\ge220\log(2/p)$\\
\bottomrule
\end{tabular*}
\endgroup
\end{center}
\noindent{\small On the square grid we assume that every edge is used at least once
in every four consecutive layers. If every qubit participates in every layer, both
noise placements coincide and the larger bound on $\gamma$ applies.\par}

\clearpage

\subsection*{How many layers are necessary?}
\noindent
Retaining $o(\log n)$ layers can fail in two ways. The output may still depend
on the input, and even for a known input, the earlier gates may matter for sampling.

\begin{theorem}[Necessity of logarithmic depth]\label{thm:necessity}
For qubits with arbitrary connectivity, let $0\le m\le \min\{L,c\log n\}$, where $c>0$ is a sufficiently small constant depending only on the noise channel.

\smallskip\noindent\textup{(i) Distinguishing inputs.}
Suppose every qubit participates in every layer and $\cN$ is not a replacement channel. On inputs $\ket{0}^{\otimes n}$ and $\ket{1}^{\otimes n}$, the trace distance between the two outputs of $\Psi_m$ tends to one in probability as $n\to\infty$.

\smallskip\noindent\textup{(ii) Predicting the output.}
For amplitude damping with $0<\gamma<1$, assume site coverage and $L\ge m+2b$. Fix any input and local measurement bases before drawing the gates. A predictor knows the input, the bases and the gate locations, but sees the gates only in the last $m$ layers $S$. For any distribution $Q_S$ it predicts, $\E_\Phi\,\TV(P_\Phi,Q_S)\to1$ as $n\to\infty$.
\end{theorem}
\noindent
In both cases we detect a weak signal by measuring many sites with disjoint backward
light cones (Appendix~\ref{sec:lower}). In part~(i) the signal comes from the input.
In part~(ii) the hidden gates rotate the bias created by amplitude damping. The lower
bound concerns how many layers the predictor sees and leaves open the cost of
sampling given the full circuit.

\subsection*{Open questions}\label{sec:open}
\noindent
Can we sample efficiently on the square lattice for every fixed damping probability
$0<\gamma<1$ and every depth? Even for weak noise, can we remove the depth
threshold in Theorem~\ref{thm:weak}?

\section{Proof ideas}\label{sec:sketch}
\subsection{From relative entropy to trace distance for fixed inputs}\label{sec:idea1}
\noindent
Non-unital noise can increase the purity of a state. To show that the circuit
forgets its input, we compare the output to the evolution of the maximally mixed
state $\tau\coloneqq I/2^n$ under the \emph{same} gates. For $m\ge1$ and full
layers, we show that the quantum relative entropy $D$ satisfies
\begin{equation}
 \E_{\Psi_m}D\big(\Psi_m(\rho)\Vert\Psi_m(\tau)\big)
 \le 2n\log 2\,(1-p/8)^{m-1}.
 \label{eq:sketchD}
\end{equation}
Here $\Psi_m(\tau)$ can itself be far from $\tau$. We chose it because averaging
over the first retained layer gives precisely this state.

\inlinehead{Information about the first layer.}
Write $\Psi_m(\rho)=\Lambda(U\rho U^\dagger)$, where $U$ is the first unitary layer
and $\Lambda$ includes the noise that follows it. Fix $\Lambda$. Since
$\E_U U\rho U^\dagger=\tau$, the mean output is $\Lambda(\tau)=\Psi_m(\tau)$.
The expected relative entropy to this mean equals the mutual information between
$U$ and the output $Y$.

Apply $\Lambda$ to half of a maximally entangled state to obtain its normalized
Choi state $J_\Lambda$ on $YV$. The operators $2^n(U\rho U^\dagger)^{\mathsf T}$
integrate to the identity under the law of $U$. Measuring $V$ with these operators
returns $U$ with this law and prepares $\Psi_m(\rho)$ on $Y$. By data processing,
\[
 \E_U D\big(\Psi_m(\rho)\Vert\Psi_m(\tau)\big)
 =I(U:Y)\le I(V:Y)_{J_\Lambda}
 =D\big(J_\Lambda\Vert\Lambda(\tau)\otimes\tau_V\big).
\]

\inlinehead{Contracting the mutual information.}
Starting from the transposed Choi state of the last noise layer, we construct
$J_\Lambda^{\mathsf T}$ by applying the preceding adjoints to $V$ in reverse order.
Each adjoint fixes the identity, so $V$ stays maximally mixed. At every step the
mutual information of the current state $w$ is $F_Y(w)\coloneqq D(w\Vert w_Y\otimes\tau_V)$.

For a gate $W$ with incoming noise $G$, the backward map $X\mapsto G^\dagger(W^\dagger X W)$
need not preserve trace. Recording $W$ makes the map a channel $\mathcal B_G$ by
the first design moment. By the second moment, $\mathcal B_G^*\mathcal B_G$ is
depolarizing with strength proportional to $1-\tr J_G^2$. Lemmas~\ref{lem:entlocal}
and~\ref{lem:entcover} give $\E[F_Y(w')\mid w]\le(1-p/8)F_Y(w)$ for one backward
layer. Iterating $m-1$ times and bounding the initial mutual information by $2n\log 2$
proves Eq.~\eqref{eq:sketchD}.

By Pinsker's and Jensen's inequalities,
\[
 \E_{\Psi_m}\td\big(\Psi_m(\rho),\Psi_m(\tau)\big)
 \le\sqrt{\tfrac12\E_{\Psi_m}D\big(\Psi_m(\rho)\Vert\Psi_m(\tau)\big)}
 \le\sqrt{n\log 2}\,(1-p/8)^{(m-1)/2}.
\]
Apply this bound twice, once to the state prepared by the earlier layers and
once to $\sigma$. Both are independent of $\Psi_m$. The triangle inequality
proves Eq.~\eqref{eq:mainfixed} for $b=1$. With idle sites, we average over the
first $b$ layers and obtain one contraction per subsequent block of $b$ layers.

\clearpage

\subsection{From a fixed input to all inputs}\label{sec:idea2}
\noindent
The first step of the preceding argument fails if we can choose $\rho$ after
seeing $U$. Indeed, we may set $\rho=U^\dagger\eta U$ so that $U\rho U^\dagger=\eta$
for any state $\eta$.

\inlinehead{One operator for all inputs.}
Consider full layers. We group each noise map with the next gate and leave
the terminal noise at the output. After the first unitary layer, write the
remaining circuit as an earlier part $\mathcal P$ followed by $\Gamma$.
We compare $\Gamma$ with $\Delta=\cE_{\Gamma(\tau)}$.
Choose isometries $A,B$ realizing these channels on a common environment and
set $M=(A-B)^\dagger(A-B)$. Apply $A$ and $B$ to the same purification
of $\mathcal P(\rho)$. The squared distance between the resulting vectors is
$\tr[\rho\,\mathcal P^\dagger(M)]$. Maximizing over the input gives
\[
 \tfrac12\|(\Gamma-\Delta)\circ\mathcal P\|_\diamond
 \le\|\mathcal P^\dagger(M)\|_\infty^{1/2}.
\]
This holds even when $\rho$ is the marginal of an entangled state. Constructing
$A,B$ from the square roots of the Choi states gives $0\le M\le4I$ and
$\tr(\tau M)\le D(J_\Gamma\Vert J_\Delta)$. The last quantity is precisely
the mutual information bounded in Sec.~\ref{sec:idea1}.

\inlinehead{Bounding the largest eigenvalue.}
The average eigenvalue of $M$ can be small even if its largest eigenvalue is one.
We now use the earlier gates, which are independent of $M$. We show that
$O(p^{-1}\log n)$ earlier layers suffice to give
\[
 \E_{\mathcal P}\|\mathcal P^\dagger(M)\|_\infty^2
 \le e\,\tr(\tau M^2)\le4e\,\tr(\tau M).
\]
We start with the second moment and increase its order by a factor $1+\Omega(p)$
per layer. Once the order reaches $n$, the normalized Schatten norm controls the
largest eigenvalue up to a constant factor. The key is that Jensen's inequality
reduces each higher moment to a second moment applied to a power of the operator.
Thus a unitary $2$-design suffices. Finally, the triangle inequality through
$\Gamma(\tau)$ covers every restart state at a cost of a factor of two
(Appendix~\ref{app:diamond}).

\subsection{Sampling beyond 1D via conditional probabilities}\label{sec:idea3}
\noindent
Suppose we make an error $e(y)$ in total variation when sampling site $i$ after
a prefix $y$. Its contribution to the error of the whole string is at most
$P_\Phi(y)e(y)$. This factor $P_\Phi(y)$ will cancel the small denominator in
$P_\Phi(yx)/P_\Phi(y)$.

\inlinehead{The component that affects site $i$.}
Divide space into tiles and time into slabs. A tile in one slab defines a box.
Form a graph $G$ on the boxes $V$, joining boxes whose forward cones can interact
within or across consecutive slabs. Deleting a box resets its tile to the
maximally mixed state and removes the displacement of its inter-gate noise.
We keep all gates and the final readout noise.

Let $P_H$ denote the outcome weights when we retain $H\subseteq V$. These can be
signed for qudits. We have $P_V=P_\Phi$, whereas $\mu\coloneqq P_\varnothing$
is a product distribution. By inclusion-exclusion, $P_H(y)/\mu(y)=\sum_{S\subseteq H}a_S(y)$,
where $a_S$ factors over connected components. The final boxes that can affect
site $i$ form a clique $V_i$. Hence at most one component $Q$ of $G[S]$ meets
$V_i$. Summing over the other components gives, for $P_V(y)>0$,
\[
 P_V(x\mid y)=\mu_i(x)+
 \sum_{\substack{Q\ {\rm connected}\\ Q\cap V_i\ne\varnothing}}
 \mu_i(x)\big(a_Q(yx)-a_Q(y)\big)
 \frac{P_{V\setminus N[Q]}(y)}{P_V(y)} .
\]
Here $N[Q]$ consists of $Q$ and its neighbors (Fig.~\ref{fig:delete}).
\par\medskip\noindent\makebox[\linewidth][c]{%
\begin{tikzpicture}[x=0.56cm,y=0.495cm,>=Stealth,font=\footnotesize]
\foreach \x/\lab in {0/Output site $i$,10/A connected set $Q$,20/Delete $N[Q]$}{
 \begin{scope}[shift={(\x,0)}]
 \node[navy] at (3,3.8) {\lab};
 \foreach \i in {0,...,6}{
  \foreach \j in {0,...,3}{
   \ifnum\i<6 \draw[slate,thin] (\i,\j) -- +(1,0);\fi
   \ifnum\j<3 \draw[slate,thin] (\i,\j) -- +(0,1);\fi
   \fill[paperblue] (\i,\j) circle (1.75pt);
  }}
 \end{scope}}
\foreach \x in {0}{
 \begin{scope}[shift={(\x,0)}]
 \draw[paperteal!25,line width=8pt,line cap=round] (1,3)--(2,3);
 \draw[paperteal,thick] (1,3)--(2,3);
 \foreach \i in {1,2} \fill[paperteal] (\i,3) circle (2.5pt);
 \node[paperteal,anchor=west] at (2.25,2.52) {$V_i$};
 \end{scope}}
\foreach \x in {10,20}{
 \begin{scope}[shift={(\x,0)}]
 \ifnum\x=10
 \draw[paperteal,very thick] (1,3)--(1,1)--(2,1)--(3,1);
 \foreach \i/\j in {1/3,1/2,1/1,2/1,3/1} \fill[paperteal] (\i,\j) circle (2.8pt);
 \else
 \foreach \i/\j in {1/3,1/2,1/1,2/1,3/1,0/3,0/2,0/1,1/0,2/0,3/0,2/2,2/3,3/2,4/1}{
 \fill[white] (\i,\j) circle (3.4pt);
 \draw[slate,line width=.6pt] (\i,\j) circle (2pt);}
 \fi
 \end{scope}}
\foreach \x in {7.05,17.05}{\draw[->,mute,thick] (\x,1.5)--+(1.9,0);}
\end{tikzpicture}}
\par\smallskip\noindent{\footnotesize\refstepcounter{figure}\label{fig:delete}\textsc{Fig.~\thefigure.}
Once we fix the component $Q$ meeting $V_i$, all other components must lie outside $N[Q]$.\par}

\inlinehead{Estimating the ratios.}
We take these ratios as the variables of a linear program. Expanding each numerator
recursively gives linear equations, which we truncate at logarithmic size.
We minimize a weighted sum of the resulting errors. Averaging over the true prefix
cancels the common denominator $P_V(y)$. Independence at alternating steps and
Cauchy--Schwarz then reduce the error to a second-moment bound (Sec.~\ref{sec:LP}).

Each selected box must inherit a traceless label or create one. For tile volume $W$
and slab duration $h$, choosing $pWh$ a large constant suppresses inherited labels.
Creation costs $O(p^2)$ per wire, hence $O(p)$ per box. This is where weak noise
enters. The input and measurement boundaries require $O(\log W)$ cycles, which
explains the minimum depth in Theorem~\ref{thm:weak}.

\clearpage
\appendix
\makeatletter
\renewcommand{\p@subsection}{}
\renewcommand{\p@subsubsection}{}
\makeatother
\renewcommand{\thesubsection}{\thesection.\arabic{subsection}}
\renewcommand{\thesubsubsection}{\thesubsection.\alph{subsubsection}}
\renewcommand{\thetheorem}{\thesection.\arabic{theorem}}
\renewcommand{\theHsection}{app.\thesection}
\renewcommand{\theHsubsection}{app.\thesubsection}
\renewcommand{\theequation}{\thesection\arabic{equation}}
\renewcommand{\theHequation}{app.\thesection.\arabic{equation}}

\section{Related work}\label{sec:related}
\noindent
For depolarizing noise, Aharonov, Ben-Or, Impagliazzo and Nisan~\cite{abin}
bounded the lifetime of information by tracking the entropy deficit from the
maximally mixed state. This deficit contracts after each layer, irrespective of
the gates. Non-unital noise can increase it, as illustrated by the quantum
refrigerator~\cite{refrigerator} and its geometrically local implementation~\cite{shtanko}.
For some non-unital channels, efficiently estimating even a single output Pauli
expectation for prescribed circuits on random inputs would imply
$\mathrm{BPP}=\mathrm{BQP}$~\cite{angrisani}.

For random gates, Mele \emph{et al.}~\cite{mele} obtained logarithmic effective depth
for a fixed observable. Their general trace-distance estimate required linear depth.
Proposition~3 of their preprint also gives logarithmic depth for arbitrary gates under
a strong-noise assumption. They asked whether one could obtain sublinear depth for
random gates at every fixed noise strength and whether one could sample efficiently.
Theorem~\ref{thm:main} answers the first question. Theorems~\ref{thm:sampling}
and~\ref{thm:weak} address the second.

Angrisani \emph{et al.}~\cite{angrisani} extended the fixed-observable result to
locally invariant ensembles. Under non-unital noise, their Pauli propagation
algorithm achieves inverse-polynomial accuracy in polynomial time for observables
with polynomially many Pauli terms and efficient access to the relevant coefficients.
Martinez \emph{et al.}~\cite{martinez} studied Pauli backpropagation for parametrized circuits.

The three notions of effective depth differ in what one can choose after seeing the gates.

\begin{center}
\begingroup\small\renewcommand{\arraystretch}{1.22}\setlength{\tabcolsep}{6pt}
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
&\textbf{Fixed observable} &\textbf{Output state} &\textbf{Channel}\\
& Mele \emph{et al.}~\cite{mele} & Eq.~\eqref{eq:mainfixed} & Eq.~\eqref{eq:mainuniform}\\
\midrule
Input chosen & Before the gates & Before the gates & After seeing the gates\\
Measurement chosen & Before the gates & After seeing the gates & After seeing the gates\\
Connectivity & Arbitrary & Arbitrary & Arbitrary\\
Error & Absolute error & Trace distance & Half diamond norm\\
\bottomrule
\end{tabular*}
\endgroup
\end{center}
\vspace{-2pt}\noindent{\small For comparison we use the full two-qubit layers and final single-qubit rotations of Ref.~\cite{mele}. In the first column the observable has operator norm at most one. The channel bound also allows an entangled reference.\par}
\medskip
For full layers of Haar-random two-qubit gates, Shtanko and Sharma~\cite{shtanko}
allow swap-symmetric noise on each pair. The prefactor in their expected trace-distance
bound is $2^{n/2}$ [Eq.~(173) of their preprint]. For independent single-qubit noise,
Eq.~\eqref{eq:mainfixed} gives a prefactor of order $\sqrt n$ for fixed inputs.
This yields logarithmic depth for Haar gates under amplitude damping, a case raised
by Nelson, Rajakumar and Gullans~\cite{memory}. Their question about worst-case
Clifford circuits is outside the scope of our result.

Aharonov, Gao, Landau, Liu and Vazirani~\cite{aharonov} gave a polynomial-time
classical sampler under local depolarization, assuming anti-concentration of the
ideal distribution. Depolarization at rate $\eta$ suppresses a Pauli path of weight
$w$ by $(1-\eta)^w$. Average orthogonality of paths and anti-concentration then
control the error from discarding paths of large weight. On an even ring, alternating
Haar layers anti-concentrate above a sufficiently large multiple of $\log n$~\cite{barak,dalzell},
and tensor contraction~\cite{markov} handles shorter circuits. Nelson \emph{et al.}~\cite{nelson}
used a polymer model to sample geometrically local unital circuits under depolarization
above a depth threshold independent of $n$.

Fefferman \emph{et al.}~\cite{fefferman} showed that non-unital noise can prevent
anti-concentration and asked whether one can still sample efficiently (Sec.~XII.A).
The same question appears in Ref.~\cite{angrisani}, Sec.~VI. For IQP circuits with
bounded gate size under amplitude damping, Shravan \emph{et al.}~\cite{iqp} gave a
polynomial-time algorithm above a logarithmic depth threshold.

Pu \emph{et al.}~\cite{pu} obtained polynomial time in 1D and quasi-polynomial time
in higher dimensions for arbitrary local gates under a strong-noise condition.
Their proof establishes logarithmic effective depth for noise sufficiently close
to a replacement channel. For Haar gates on an open chain, their Theorem~2
covers amplitude damping at $3/5\le\gamma<1$. Theorem~\ref{thm:sampling} covers
every fixed $0<\gamma\le1$ on a chain or ring for independent gates drawn from
exact unitary $2$-designs.

Lee \emph{et al.}~\cite{lee} proved efficient 1D sampling assuming exponential decay
of the conditional mutual information of the measurement outcomes on average.
They conjectured that logarithmically many layers suffice. Equation~\eqref{eq:mainfixed}
gives this depth for the joint distribution with arbitrary connectivity and without
any assumption on conditional mutual information. Our 1D algorithm truncates the
circuit only in \emph{time}, retaining correlations across the chain.

\clearpage

\section{Circuit model and noise estimates}\label{sec:bounds}

\subsection{Noise, gate schedules and notation}\label{sec:model}

We use the notation of Ref.~\cite{mele} for $n\ge2$ sites of fixed local dimension
$q\ge2$. We first fix the schedule, i.e., the disjoint one- and two-site supports in
each layer. We then draw the gates independently from exact unitary $2$-designs on
these supports. Thus their first and second moments coincide with the corresponding
Haar moments. Examples include the Haar distribution and, for qubits, the uniform
Clifford distribution. Denoting by $U_j$ the product of the gates in layer $j$,
we write the depth-$L$ circuit as
\begin{equation}
 \Phi=(\mathcal Q^{(L)}\circ\cU_L)\circ\cdots\circ(\mathcal Q^{(1)}\circ\cU_1),
 \qquad \cU_j(X)=U_j X U_j^\dagger,\qquad
 \mathcal Q^{(j)}=\bigotimes_{i=1}^n\cN^{e_{ij}} .
 \label{eq:circuit}
\end{equation}
Here $\cN$ is a fixed completely positive trace-preserving map on one site and
$\cN^0=\id$. For noise on \emph{all sites} we set $e_{ij}=1$. For noise on
\emph{gate outputs} we set $e_{ij}=1$ if site $i$ participates in layer $j$ and
$e_{ij}=0$ otherwise. We apply the noise independently and discard the environment.

Final one-site rotations as in Ref.~\cite{mele} preserve trace distance and diamond
norm. We can absorb them into the measurement bases. The fixed bases in
Appendix~\ref{sec:lower} refer to the output of Eq.~\eqref{eq:circuit}.

\inlinehead{Site and edge coverage.} Unless stated otherwise, each site participates in a gate at least once in every $b$ consecutive layers for a fixed integer $b\ge1$ (\emph{site coverage}). A bound in terms of depth alone would otherwise fail even with noise on every site, since an idle qubit under dephasing can store a classical bit indefinitely. Section~\ref{sec:fixedproof} relaxes this condition for fixed inputs.

On a rectangular lattice $\grid$ of fixed dimension $D$ with open or periodic boundaries, two-site gates act on nearest neighbors. The refinement in Appendix~\ref{app:refinement} and the weak-noise sampling theorem require every edge to be used in every $b$ consecutive layers (\emph{edge coverage}). Alternating even and odd bonds on a chain satisfies both conditions for $b=2$.

We denote by $\Phi_{[i,j]}$ the channel consisting of layers $i+1,\ldots,j$,
including the noise after each layer. In particular,
\begin{equation}
 \Psi_m=\last=(\mathcal Q^{(L)}\circ\cU_L)\circ\cdots\circ(\mathcal Q^{(L-m+1)}\circ\cU_{L-m+1}),
 \qquad \Phi=\last\circ\Phi_{[0,L-m]} .
 \label{eq:suffix}
\end{equation}
We set $\Phi_{[i,i]}=\id$. The gates $S$ in the last $m$ layers determine $\last$, so $\E_S=\E_{\last}$. The expectation $\E_\Phi$ averages over all gates.

\inlinehead{Entropies and Choi states.}
We take all logarithms to base $e$. We write $\tau_A\coloneqq I_A/\dim A$,
$S(A)_\rho\coloneqq-\tr(\rho_A\log\rho_A)$, $S(A|B)\coloneqq S(AB)-S(B)$
and $I(A:B)\coloneqq S(A)-S(A|B)$. We use the quantum relative entropy
$D(\rho\Vert\sigma)\coloneqq\tr[\rho(\log\rho-\log\sigma)]$, with value $+\infty$
unless $\mathrm{supp}(\rho)\subseteq\mathrm{supp}(\sigma)$. For probability
distributions, we use the corresponding classical relative entropy and
$\TV(P,Q)\coloneqq\|P-Q\|_1/2$.

For a channel $G$ with input dimension $d$, we denote its normalized Choi state by
$J_G\coloneqq(G\otimes\id)(\proj{\Omega_d})$, where
$\ket{\Omega_d}\coloneqq d^{-1/2}\sum_{i=1}^d\ket i\ket i$.

\inlinehead{Noise strength.} Choose a Hermitian operator basis $F_0=I,F_1,\ldots,F_s$, with $s=q^2-1$ and $\tr(F_aF_b)=q\delta_{ab}$. In the coordinates $w_a=\tr(F_a\rho)$, $1\le a\le s$, the channel acts as
\begin{equation}
 \mathbf w\longmapsto\mathbf b+B\mathbf w,\qquad
  p\coloneqq1-\frac{\normF B^2}{q^2-1}.
 \label{eq:p}
\end{equation}
Here $\|\cdot\|_{\mathrm F}$ denotes the Frobenius norm. The displacement $\mathbf b$ describes how the channel moves the maximally mixed state. The noise strength $p$ depends only on the linear part $B$ and equals one minus the unitarity of $\cN$~\cite{wallman}. Lemma~\ref{lem:noise} gives $0\le p\le1$, with $p=0$ precisely for unitary channels.

For qubits, separate input and output rotations bring the channel to the normal form of Ref.~\cite{mele}, with $\mathbf b=\mathbf t$ and $B=\diag(D_X,D_Y,D_Z)$ in the Pauli basis. We work in a common basis throughout, so that the linear part of $\cN^k$ on an idle site is $B^k$ even when $B$ is not diagonal.

\subsection{Noise on a single wire}\label{sec:wire}

On an idle site, several applications of $\cN$ can separate two consecutive gates.
We need to bound the mean squared length of the traceless component, uniformly
in the number of applications. This will give us both a bound on Choi purity in
Appendix~\ref{app:trace} and a second-moment estimate in
Appendices~\ref{app:diamond}--\ref{app:weak}.

For $1\le k\le b$, the transfer matrix $\mathrm T^{(k)}=\mathrm T(\cN^k)$ in the basis of Eq.~\eqref{eq:p} is
\begin{equation}
 \mathrm T^{(k)}_{da}=q^{-1}\tr\big[F_d\cN^k(F_a)\big],\qquad
 \mathrm T^{(k)}=\begin{pmatrix}1&0\\ \mathbf b_k&B^k\end{pmatrix}.
 \label{eq:transfer}
\end{equation}
We distinguish the contribution from traceless inputs from that of the identity.
To this end, let
\begin{equation}
 \lambda_k=\frac{\normF{B^k}^2}{s},\qquad
 c_k=\frac1s\sum_{d=1}^s\sum_{a=0}^s |\mathrm T^{(k)}_{da}|^2
     =\lambda_k+\frac{\|\mathbf b_k\|_2^2}{s},\qquad
 u_k=\tr J_{\cN^k}^2 .
 \label{eq:nu}
\end{equation}
Thus $c_k$ includes the contribution from the identity input $a=0$, whereas
$\lambda_k$ only includes traceless inputs. In particular, $\lambda_1=1-p$ and
$\mathbf b_1=\mathbf b$. For qubits, $c_1=(\|\mathbf D\|_2^2+\|\mathbf t\|_2^2)/3$
in the normal form of Sec.~\ref{sec:model}, which is the constant $c$ of
Mele \emph{et al.}~\cite{mele}.

\begin{lemma}[Loss of weight on one wire]\label{lem:noise}
We have $0\le p\le1$, with $p=0$ precisely for unitary channels. For any channel and $1\le k\le b$,
\begin{equation}
 1-c_k\ge \frac{q}{q+1}(1-\lambda_k),\qquad
 1-\lambda_k\ge 1-u_k\ge\frac{p}{4}.
 \label{eq:noisecost}
\end{equation}
\end{lemma}
\begin{proof}
Denote by $Y$ the output and by $A$ the reference of $\Omega\coloneqq J_{\cN}$.
Expanding $\Omega=q^{-2}\sum_a\cN(F_a)\otimes F_a^{\mathsf T}$ in the orthogonal
basis of Eq.~\eqref{eq:p} gives
\[
 q^2\tr(\Omega^2)=1+\|\mathbf b\|_2^2+\normF B^2=1+s c_1 .
\]
Since $\tr(\Omega^2)\le1$, we have $0\le1-p\le c_1\le1$. If $p=0$, the Choi
state is pure. The channel then admits a single Kraus operator, which is unitary
since the input and output dimensions coincide. Conversely, unitary conjugation
preserves the Hilbert--Schmidt norm and gives $p=0$.

\inlinehead{Bounding the contribution from the identity.}
For a state $\rho$, we have $\|\mathbf w\|_2^2=q\tr(\rho^2)-1\le q-1$.
For a Haar-random pure state, the two-copy formula gives
$\E\mathbf w=0$ and $\E\mathbf w\mathbf w^{\mathsf T}=I_s/(q+1)$. Hence
\[
 c_k-\lambda_k
 =\frac{\E\|\mathbf b_k+B^k\mathbf w\|_2^2-\E\|B^k\mathbf w\|_2^2}{s}
 \le\frac{q-1}{s}-\frac{\lambda_k}{q+1}
 =\frac{1-\lambda_k}{q+1}.
\]
In the inequality we bounded the squared length of the output vector by $q-1$
and evaluated the second expectation using the covariance. Rearranging gives
the first bound in Eq.~\eqref{eq:noisecost}.

\inlinehead{Controlling the displacement.}
We will also need a bound on how far $\cN$ moves the maximally mixed state.
Since $\lambda_{\max}(\Omega)\ge\tr(\Omega^2)$, we can write
$\Omega=(1-\xi)\proj{\psi}+\xi\sigma$ with $\xi\le sp/q^2\le p$.
By the Schmidt decomposition, there is a unitary $V$ such that
$V\psi_A V^\dagger=\psi_Y$. Using $\Omega_A=I/q$, we obtain
\begin{equation}
 \|\cN(I/q)-I/q\|_1
 =\|\Omega_Y-V\Omega_A V^\dagger\|_1
 =\xi\|\sigma_Y-V\sigma_A V^\dagger\|_1\le 2p .
 \label{eq:bias}
\end{equation}
The pure part cancels in the second equality.

\inlinehead{Repeated applications of the noise.}
The Choi purity $u_k$ need not decrease with $k$. We instead bound the largest
eigenvalue of the Choi state. Precomposing $\cN$ with $\cN^{k-1}$ gives
\[
 J_{\cN^k}^{\mathsf T}
 =\big(\id\otimes(\cN^{k-1})^\dagger\big)J_{\cN}^{\mathsf T}.
\]
Here we transpose both registers. The identity follows by expanding the maximally
entangled state in matrix units, as in Eq.~\eqref{eq:backwardchoi} below.
The map on the right is positive and unital, so it sends
$0\le X\le c I$ to an operator in the same interval. Consequently
\[
 \begin{aligned}
 1-\lambda_k
 &\ge 1-u_k\\
 &\ge 1-\|J_{\cN^k}\|_\infty
 \ge 1-\|J_{\cN}\|_\infty\\
 &\ge 1-\sqrt{u_1}\ge\tfrac12(1-u_1)\ge\tfrac{q-1}{2q}p .
 \end{aligned}
\]
The first line uses $1-u_k=s(1-c_k)/q^2$ and $c_k\ge\lambda_k$.
The second uses $\tr J_{\cN^k}=1$ and the unitality argument.
In the last line we bounded the operator norm by the Frobenius norm
and applied the first inequality in Eq.~\eqref{eq:noisecost} at $k=1$.
Since $q\ge2$, this proves the claim.
\end{proof}

\section{Trace distance and classical sampling in 1D}\label{app:trace}

We prove the fixed-input estimate in Eq.~\eqref{eq:mainfixed} and the sampling
algorithm in Theorem~\ref{thm:sampling}. Our main estimate bounds the relative
entropy to a common output state, even in the presence of a reference. It follows
from a bound on the mutual information of a Choi state, which we will use again
in Appendix~\ref{app:diamond} for the uniform estimate in Eq.~\eqref{eq:mainuniform}.
Only the sampling algorithm in Sec.~\ref{sec:sampling} uses the 1D geometry.

\subsection{Trace-distance bound for fixed inputs}\label{sec:fixedstatement}

\inlinehead{Choosing the restart state.}
Cut the circuit after layer $\ell=L-br\ge b$, retaining $r$ blocks of $b$ layers.
To obtain a state independent of the input, we average over the $b$ layers just
before the cut. For each site, only the noise since its last gate matters.

More precisely, for $j\ge b$ let $t_i(j)$ be the last layer at or before $j$ in
which site $i$ participates in a gate. Let $h_i(j)$ count the noise applications
on that site from layer $t_i(j)$ through layer $j$. For noise on all sites,
$h_i(j)=j-t_i(j)+1$. For noise on gate outputs alone, $h_i(j)=1$.
We define the restart state $\pi_\ell$ and its output $\omega_\ell$ by
\begin{equation}
 \pi_\ell=\bigotimes_{i=1}^n\cN^{h_i(\ell)}(I/q),\qquad
 \omega_\ell=\Phi_{[\ell,L]}(\pi_\ell).
 \label{eq:cutstate}
\end{equation}
The restart state $\pi_\ell$ depends only on the schedule and the noise. For perfect matchings, $\pi_\ell=\cN(I/q)^{\otimes n}$. With alternating bonds and noise on every site, an idle endpoint may instead require $\cN^2(I/q)$.

\inlinehead{Contraction rate.}
Consider a gate acting on $a\in\{1,2\}$ sites. Let $d\coloneqq q^a$ and let
$G\coloneqq\bigotimes_{i=1}^a\cN^{k_i}$ be the noise on the incoming wires
since the preceding gate on each site. Thus $1\le k_i\le b$ for noise on all
sites and $k_i=1$ for noise on gate outputs alone. Define
\begin{equation}
 C_d=\max\{16,d^2\},\qquad
 \kappa_d(G)=\frac{2C_d}{3(C_d-1)\log C_d}\big(1-\tr J_G^2\big),\qquad
 \kappa_*=\min_{a,k_1,\ldots,k_a}\kappa_{q^a}(G).
 \label{eq:kappadef}
\end{equation}
The minimum runs over the allowed exponents and both gate sizes. If every gate acts on two sites, we take $a=2$ alone. We show below that $\kappa_*\ge c_q p$ for some $c_q>0$. Write $\iota_{\cN}=I(\mathrm{out}:\mathrm{in})_{J_{\cN}}\le2\log q$.

\begin{theorem}[Relative entropy and trace distance for fixed inputs]\label{thm:fixed}
Consider the circuit in Eq.~\eqref{eq:circuit} with site coverage and a non-unitary
channel $\cN$. Let $r\ge0$ be an integer with $L\ge b(r+1)$ and set $\ell=L-br$.
Before drawing the gates, fix a state $\rho_{AR}$ on the $n$ qudits $A$ and an
arbitrary finite-dimensional reference $R$. Write
$\omega_{AR}\coloneqq(\Phi\otimes\id_R)(\rho_{AR})$. Then
\begin{align}
 \E_\Phi D\big(\omega_{AR}\Vert\omega_\ell\otimes\rho_R\big)
 &\le n\iota_{\cN}(1-\kappa_*)^r,\label{eq:fixedD}\\
 \E_\Phi\,\td\big(\omega_{AR},\omega_\ell\otimes\rho_R\big)^2
 &\le \tfrac12 n\iota_{\cN}(1-\kappa_*)^r .\label{eq:fixedT}
\end{align}
In particular, for any two input states $\rho,\sigma$ fixed independently of the gates,
\begin{equation}
 \E_\Phi\,\td\big(\Phi(\rho),\Phi(\sigma)\big)
 \le 2\sqrt{n\log q}\,(1-\kappa_*)^{r/2}\,\td(\rho,\sigma).
 \label{eq:fixedpair}
\end{equation}
For any fixed finite measurement on the circuit output, let $P$ and $P_\ell$ be its outcome distributions on $\Phi(\rho_A)$ and $\omega_\ell$. Then
\begin{equation}
 \E_\Phi D(P\Vert P_\ell)\le n\log q\,(1-\kappa_*)^r .
 \label{eq:fixedmeas}
\end{equation}
\end{theorem}

When $b=1$ and $r=L-1\ge0$, the first unitary layer preserves $I/q^n$, so $\omega_1=\Phi(I/q^n)$ for every circuit. In this case Eq.~\eqref{eq:fixedD} directly bounds the error of replacing the input by the maximally mixed state and discarding its correlations with the reference.

\inlinehead{Proof of Eq.~\eqref{eq:mainfixed} from Theorem~\ref{thm:fixed}.}
Suppose $m\ge b$. Condition on the first $L-m$ layers and denote the state they
prepare by $\eta\coloneqq\Phi_{[0,L-m]}(\rho)$. In the last $m$ layers we can
use $r=\lfloor m/b\rfloor-1$ blocks for contraction, leaving at least one full
block for initialization. Thus
\[
 \begin{aligned}
 \E_{\Psi_m}\td\big(\Phi(\rho),\Psi_m(\sigma)\big)
 &=\E_{\Psi_m}\td\big(\Psi_m(\eta),\Psi_m(\sigma)\big)\\
 &\le 2\sqrt{n\log q}\,(1-\kappa_*)^{r/2}\td(\eta,\sigma)\\
 &\le 2e^{\kappa_*}\sqrt{n\log q}\,e^{-\kappa_*m/(2b)} .
 \end{aligned}
\]
In the second line we applied Eq.~\eqref{eq:fixedpair} since both inputs are now
fixed independently of $\Psi_m$. In the last line we used $\td(\eta,\sigma)\le1$,
$1-\kappa_*\le e^{-\kappa_*}$ and $r\ge m/b-2$. The bound is independent of the
earlier gates, so we can average over them. For qubits, we can use $p/8$ in place
of $\kappa_*$ in the second line, as shown below. This gives
Eq.~\eqref{eq:mainfixed}. For $m<b$ it follows from $\td\le1$.

\inlinehead{Dependence on the noise.}
The one-wire bound in Lemma~\ref{lem:noise} gives
\[
 1-u_k=\frac{q^2-1}{q^2}(1-c_k)
 \ge \frac{q-1}{q}(1-\lambda_k),\qquad 1-u_k\ge p/4 .
\]
Since $\tr J_G^2=\prod_i u_{k_i}$, Eq.~\eqref{eq:kappadef} gives
$\kappa_*\ge q^4 p/[24(q^4-1)\log q]$. Here we used $C_d\le q^4$ and
that $C/((C-1)\log C)$ decreases for $C>1$.

For qubits, contractivity of trace distance between antipodal states on the Bloch
sphere implies $\|B\|_\infty\le1$. Hence $\lambda_k\le\lambda_1=1-p$ and
$u_k\le1-p/2$. For both gate sizes the coefficient of $1-\tr J_G^2$ in
Eq.~\eqref{eq:kappadef} is $32/(45\log 16)>1/4$. We obtain $\kappa_*\ge p/8$.
If all gates act on pairs, we can use $1-\tr J_G^2\ge 1-(1-p/2)^2\ge 3p/4$
to obtain $\kappa_*\ge3p/16$.

For amplitude damping of probability $0<\gamma<1$, the two nonzero eigenvalues of the single-qubit Choi state are $1-\gamma/2$ and $\gamma/2$. Thus $u_1=1-\gamma+\gamma^2/2$. Since $\cN^k$ is amplitude damping of probability $1-(1-\gamma)^k$, $u_k\le u_1$ in this example. In particular, when all gates act on pairs and $0<\gamma\le1$,
\begin{equation}
 \kappa_*\ge (1-u_1^2)/4\ge 3\gamma/16.
 \label{eq:adkappa}
\end{equation}
The last step uses $u_1\le1-\gamma/2$. Choi purity need not decrease under iteration of a general channel. For example, $\cN=\tfrac14\id+\tfrac34\cE_{\proj0}$ has $u_1=7/16$ and $u_2=121/256$.

\subsection{Entropy contraction in the backward evolution}\label{sec:entropy}

For depolarizing noise, entropy estimates bound the performance of optimization algorithms~\cite{franca} and the distance of random circuit outputs from the uniform distribution~\cite{deshpande}. Non-unital noise can decrease entropy, so the output's entropy deficit from the maximally mixed state need not decay. We instead work backwards. The adjoint of the noise fixes the identity, but it may change the trace. Averaging over a random gate restores trace preservation. Keeping a classical record of that gate lets us bound the average error for individual circuits. For background on complete entropy contraction inequalities, see Gao and Rouz\'e~\cite{gaorouze}.

\subsubsection{The backward channel for one gate}

Let $\dim A=d\ge2$ and $\tau_A=I_A/d$. A forward step $X\mapsto UG(X)U^\dagger$ combines the noise channel $G$ on the incoming wires with a gate $U$ drawn from an exact unitary $2$-design $\mu$. Define
\begin{equation}
  [\mathcal B_G(X)](U)=G^\dagger(U^\dagger XU),
  \qquad \tr_\mu F=\int \tr F(U)\,d\mu(U).
  \label{eq:backwardgate}
\end{equation}
We use densities relative to $\mu$ and the corresponding trace pairing throughout. For a discrete design the unnormalized block at $U$ is $\mu(U)[\mathcal B_G(X)](U)$. The weight $\mu(U)$ thus occurs once in the adjoint formula below. For positive densities $F,H$ with $\tr_\mu F=\tr_\mu H=1$, the joint classical and quantum relative entropy is
\[
 D_\mu(F\Vert H)=\int \tr\!\left[F(U)\big(\log F(U)-\log H(U)\big)\right]d\mu(U).
\]
A constant density represents a state independent of the record.

\begin{lemma}[Entropy contraction with a reference]\label{lem:entlocal}
Let $J_G$ be the normalized Choi state of $G$. Set
\[
 \theta=\tr(J_G^2),\qquad C=\max\{16,d^2\},\qquad
 \kappa_d(G)=\frac{2C(1-\theta)}{3(C-1)\log C}.
\]
For $d\le4$, $\kappa_d(G)\ge (1-\theta)/4$. Given a state $\rho_{AR}$ with any finite-dimensional reference $R$, put $\sigma=\tau_A\otimes\rho_R$. Then
\begin{equation}
 D_\mu\big((\mathcal B_G\otimes\id_R)(\rho_{AR})\Vert\sigma\big)
 \le \big(1-\kappa_d(G)\big)D(\rho_{AR}\Vert\sigma).
 \label{eq:entlocal}
\end{equation}
\end{lemma}

\begin{proof}
We first show that applying the backward channel followed by its adjoint gives a
depolarizing channel. We then compare the decrease in relative entropy under this
depolarizing channel with the loss in a single application of $\mathcal B_G$.

\inlinehead{A depolarizing channel from the second moment.}
Write $\mathcal B\coloneqq\mathcal B_G$. Trace preservation of $G$ gives
$\mathcal B(I)(U)=I$. By the first design moment,
\[
 \tr_\mu\mathcal B(X)=\tr\!\left[X\int U G(I) U^\dagger\,d\mu(U)\right]=\tr X .
\]
Thus $\mathcal B$ is a channel with unital adjoint
$\mathcal B^*(F)=\int UG(F(U))U^\dagger\,d\mu(U)$. In particular,
\[
 P(X)\coloneqq(\mathcal B^*\mathcal B)(X)
 =\int U(G\circ G^\dagger)(U^\dagger XU)U^\dagger\,d\mu(U).
\]
The integrand has degree two in both $U$ and $\overline U$, so this integral
equals the Haar twirl of $G\circ G^\dagger$. It fixes $I$ and acts by a scalar
$a$ on the traceless subspace. Twirling preserves the superoperator trace. Thus
$1+(d^2-1)a=\sum_{i,j}\|G(\ket i\bra j)\|_2^2=d^2\theta$, where $\|\cdot\|_2$
denotes the Hilbert--Schmidt norm. We obtain
\begin{equation}
 P(X)=a X+(1-a)\tr(X)\tau_A,\qquad
 a=\frac{d^2\theta-1}{d^2-1}\in[0,1].
 \label{eq:enttwirl}
\end{equation}

\inlinehead{Entropy loss.}
Write $\rho\coloneqq\rho_{AR}$ and suppress the identity map on $R$. To make the
number of iterations independent of $\dim R$, we need an upper bound on $\rho$
in terms of $\sigma$. Pinching in a basis of $A$ gives
\[
 \rho\le d\sum_i\proj{i}\otimes\bra i\rho\ket i
 \le d I_A\otimes\rho_R=d^2\sigma.
\]
For the first inequality, average over the $d$ diagonal phase shifts including the identity. For the second, use $\sum_i\bra i\rho\ket i=\rho_R$. Work on the support of $\sigma$ and regularize $\rho$ to $(1-u)\rho+u\sigma$, $0<u<1$.

Let $\ell\coloneqq D(\rho\Vert\sigma)-D_\mu(\mathcal B(\rho)\Vert\sigma)$.
Following Lemma~2.1 of Gao \emph{et al.}~\cite{gaojunge}, for any full-rank state
$\omega$ on this support we have
\begin{align*}
 D(\rho\Vert P(\omega))
 &\le \tr(\rho\log\rho)-\tr_\mu\!\left[\mathcal B(\rho)\log\mathcal B(\omega)\right]\\
 &=\ell+D_\mu\big(\mathcal B(\rho)\Vert\mathcal B(\omega)\big)\\
 &\le\ell+D(\rho\Vert\omega).
\end{align*}
In the first line we used operator concavity of $\log$ for the unital map
$\mathcal B^*$. In the second line the $\log\sigma$ terms cancel since
$\sigma=\tau_A\otimes\rho_R$ and the averaged map preserves the marginal on $R$.
The last line follows from data processing. For continuous designs we can first
record a finite partition of the unitary group and then let its mesh tend to zero.
The regularized densities are continuous and uniformly positive on the chosen support.

Applying this inequality with $\omega=P^{k-1}(\rho)$ and iterating, we obtain
\begin{equation}
 \begin{aligned}
 D\big(\rho\Vert (1-a^k)\sigma+a^k\rho\big)
 &=D(\rho\Vert P^k(\rho))\\
 &\le\ell+D(\rho\Vert P^{k-1}(\rho))\\
 &\le k\ell .
 \end{aligned}
 \label{eq:entiteration}
\end{equation}
Here the equality follows from Eq.~\eqref{eq:enttwirl}, and the iteration ends
with $D(\rho\Vert\rho)=0$.

For $0<a<1$, take $k=\lceil\log C/(-\log a)\rceil$. Then $a^k\le1/C$ and
\[
 k(1-a)\le \tfrac12(1+a)\log C+1-a\le\log C,
\]
by $-\log a\ge2(1-a)/(1+a)$ and $\log C\ge2$. For $a=0$ take $k=1$. Applying Eq.~\eqref{eq:entmix} below with $\alpha=a^k$ to Eq.~\eqref{eq:entiteration} gives
\[
 \ell\ge\frac{2}{3k}D(\rho\Vert\sigma)
 \ge\frac{2(1-a)}{3\log C}D(\rho\Vert\sigma)
 \ge\kappa_d(G)D(\rho\Vert\sigma),
\]
since $d^2/(d^2-1)\ge C/(C-1)$. For $a=1$, data processing suffices. The uniform bound $\mathcal B(\rho)(U)\le C\sigma$ permits $u\to0$ by continuity and dominated convergence. For $d\le4$ use $\log16<128/45$.
\end{proof}

\inlinehead{The mixture estimate.}
For completeness, we derive the following special case of the relative-entropy
comparison of Gao and Zhao~\cite{gaozhao}. If $\rho\le C\sigma$, $C\ge16$ and
$0\le\alpha\le1/C$, then
\begin{equation}
 D\big(\rho\Vert(1-\alpha)\sigma+\alpha\rho\big)\ge\tfrac23 D(\rho\Vert\sigma).
 \label{eq:entmix}
\end{equation}
Set $X\coloneqq\rho-\sigma$, $\rho_t\coloneqq\sigma+tX$ and
$f(t)\coloneqq\tr(\rho_t\log\rho_t)$, regularizing as above. We have
\[
 \begin{aligned}
 D(\rho\Vert\rho_\alpha)
 &= f(1)-f(\alpha)-(1-\alpha)f'(\alpha)\\
 &=\int_\alpha^1(1-t)\Gamma_{\rho_t}(X)\,dt,\qquad
 \Gamma_M(X)\coloneqq\int_0^\infty\tr\!\left[X(M+sI)^{-1}X(M+sI)^{-1}\right]ds .
 \end{aligned}
\]
In the first line we used $f'(t)=\tr(X\log\rho_t)$ since $\tr X=0$.
In the second line we used Taylor's formula with integral remainder and the
resolvent formula for the derivative of $\log$, which gives $f''(t)=\Gamma_{\rho_t}(X)$.

To compare the integral with the one starting at zero, note that $\Gamma_M$
decreases in the positive semidefinite order on $M$. Indeed, the integrand is a
quadratic form with matrix $R^{\mathsf T}\otimes R$, where $R=(M+sI)^{-1}$.
Also, $\Gamma_{cM}=c^{-1}\Gamma_M$ for $c>0$. For $g(t)\coloneqq1+(C-1)t$, the identity
\[
 g(t)\rho_s-g(s)\rho_t=(t-s)(C\sigma-\rho)\ge0\qquad(s<t)
\]
shows that $g(t)\Gamma_{\rho_t}(X)$ is nondecreasing. With weight $(1-t)/g(t)$, its average on $[\alpha,1]$ is at least its average on $[0,1]$. Since $\alpha\le1/C$, for $\rho\ne\sigma$ we obtain
\[
 \frac{D(\rho\Vert\rho_\alpha)}{D(\rho\Vert\sigma)}
 \ge\frac{\int_{1/C}^1(1-t)/g(t)\,dt}{\int_0^1(1-t)/g(t)\,dt}
 =\frac{C\log\!\big(C/(2-1/C)\big)-(C-1)^2/C}{C\log C-C+1}.
\]
The ratio is at least $2/3$ exactly when
$\log C-3\log(2-1/C)-1+4/C-3/C^2\ge0$.
By $\log(1-x)\le-x$, the left-hand side is at least
$\log(C/8)-1+11/(2C)-3/C^2$, increasing for $C\ge16$ and equal to $\log2-171/256>0$ at $16$. This proves Eq.~\eqref{eq:entmix}.

\subsubsection{A block of gates covering all sites}

We now sum the losses from individual gates. Their supports may overlap, and each gate can change the state seen by later gates. Let $V$ denote the $n$ sites and $Y$ any quantum reference. For a state $r$ on $VY$, define
\begin{align*}
 F_Y(r)&=D(r\Vert\tau_V\otimes r_Y)=n\log q-S(V\mid Y)_r,\\
 h_A(r)&=D(r\Vert\tau_A\otimes r_{(V\setminus A)Y})
       =|A|\log q-S(A\mid (V\setminus A)Y)_r .
\end{align*}
Here $\tau_A=I_A/q^{|A|}$. Replacing $A\subseteq V$ by $\tau_A$ independently of the remaining systems reduces the entropy deficit $F_Y$ by exactly $h_A$.

\begin{lemma}[Contraction over a cover]\label{lem:entcover}
Apply Eq.~\eqref{eq:backwardgate} successively to prescribed, possibly overlapping supports $A_1,\ldots,A_s$ covering $V$, with independent design measures. Suppose each rate in Lemma~\ref{lem:entlocal} is at least $\kappa\ge0$. For the normalized state $r_{\rm out}$ conditioned on the full record,
\begin{equation}
 \E F_Y(r_{\rm out})\le (1-\kappa)F_Y(r).
 \label{eq:entcover}
\end{equation}
The expectation uses the record law induced by the maps.
\end{lemma}

\begin{proof}
\inlinehead{One step on a conditional state.}
Set $Z\coloneqq(V\setminus A)Y$ and suppress $\id_Z$. Write
$z(U)\coloneqq[\mathcal B_G(r)](U)$, $w(U)\coloneqq\tr z(U)$ and
$r_U\coloneqq z(U)/w(U)$ when $w(U)>0$. The probability measure on the record is
$w(U)d\mu(U)$. We first bound the entropy deficit of the joint output,
\begin{align*}
 D_\mu(z\Vert\tau_V\otimes r_Y)
 &=D_\mu(z\Vert\tau_A\otimes r_Z)
   +D(r_Z\Vert\tau_{V\setminus A}\otimes r_Y)\\
 &\le (1-\kappa)h_A(r)+D(r_Z\Vert\tau_{V\setminus A}\otimes r_Y)\\
 &=F_Y(r)-\kappa h_A(r).
\end{align*}
The first equality uses $\int z(U)_Z\,d\mu(U)=r_Z$. In the second line we applied
Lemma~\ref{lem:entlocal} with reference $Z$. In the last line we used the entropy
chain rule. To pass to the normalized conditional states, we expand the left-hand
side over the record,
\[
 D_\mu(z\Vert\tau_V\otimes r_Y)
 =D(w\,d\mu\Vert d\mu)
 +\int w(U)\left[F_Y(r_U)+D\big((r_U)_Y\Vert r_Y\big)\right]d\mu(U).
\]
In general the record law differs from $\mu$, and conditioning on the record may change the marginal on $Y$. Dropping the two nonnegative correction terms gives $F_Y(r)-\E F_Y(r_U)\ge\kappa h_A(r)$.

\inlinehead{Summing the local losses.}
Since the supports may overlap, we count each site the first time we visit it.
Let $r_j$ denote the state conditioned on the record before step $j$ and set
\[
 B_j\coloneqq A_j\setminus\bigcup_{i<j} A_i,\qquad
 V_j\coloneqq V\setminus\bigcup_{i\le j}A_i .
\]
Thus $B_j$ consists of the newly visited sites and $V_j$ of those still unvisited.
Earlier steps act outside $B_jV_jY$ and preserve trace on average. Hence
$\E (r_j)_{B_jV_jY}=r_{B_jV_jY}$, even though the conditional marginals may change.
We obtain
\[
 \begin{aligned}
 \E h_{A_j}(r_j)
 &\ge \E D\big((r_j)_{B_j V_jY}\Vert\tau_{B_j}\otimes(r_j)_{V_jY}\big)\\
 &\ge D(r_{B_j V_jY}\Vert\tau_{B_j}\otimes r_{V_jY})\\
 &=|B_j|\log q-S(B_j\mid V_jY)_r .
 \end{aligned}
\]
First we traced out the previously visited sites. Then we used joint convexity
and the identity for the averaged marginal. Finally, $V_j=\bigcup_{i>j}B_i$
and the $B_j$ partition $V$. Summing the one-step losses gives
\[
 F_Y(r)-\E F_Y(r_{\rm out})
 \ge\kappa\sum_j\E h_{A_j}(r_j)
 \ge\kappa\big[n\log q-S(V\mid Y)_r\big]
 =\kappa F_Y(r),
\]
where the second inequality uses the chain rule for conditional entropy.
\end{proof}

\subsection{From the Choi state to fixed inputs}\label{sec:fixedproof}

A bound on the Choi state of a channel usually incurs a factor exponential in $n$
when we apply it to a particular input. To avoid this factor, we use the randomness
of the block just before the cut. We move the last noise on each wire of this
block to the remaining channel. Averaging the block then gives a maximally
mixed input to this channel, independent of the reference. This lets us prepare
the ensemble of inputs by acting on the reference of the Choi state.

\subsubsection{Preparing the input from the Choi state}

Let $V$ be a copy of $A$, with $Q=q^n$, $\tau_A=I_A/Q$ and $\tau_V=I_V/Q$. For a channel $\Lambda$ from $A$ to $Y$, write the normalized Choi state with output first,
\[
 J_\Lambda=\frac{1}{Q}\sum_{i,j=1}^Q
       \Lambda(\ket i\bra j)\otimes(\ket i\bra j)_V .
\]

\begin{lemma}[Preparing an ensemble of inputs]\label{lem:prepare}
Let the ensemble $\rho^z_{AR}$ have common marginal $\rho_R$ and average $\E_z\rho^z_{AR}=\tau_A\otimes\rho_R$. For every fixed channel $\Lambda$,
\begin{equation}
 \E_z D\!\left((\Lambda\otimes\id_R)(\rho^z_{AR})\,\middle\|\,
              \Lambda(\tau_A)\otimes\rho_R\right)
 \le D\!\left(J_\Lambda\,\middle\|\,\Lambda(\tau_A)\otimes\tau_V\right).
 \label{eq:prepare}
\end{equation}
\end{lemma}
\begin{proof}
Write $\rho^z_{AR}=\sum_{i,j}\ket i\bra j\otimes\rho^z_{ij}$ and define $\mathcal P_z$ from $V$ to $R$ by
$\mathcal P_z(\ket i\bra j)=Q\rho^z_{ij}$.
The block matrix $[\mathcal P_z(\ket i\bra j)]_{ij}=Q\rho^z_{AR}$ is positive, so $\mathcal P_z$ is completely positive~\cite{watrous}. The assumptions give
\[
 \mathcal P_z(\tau_V)=\rho_R,\qquad
 \E_z\mathcal P_z(X)=\tr(X)\rho_R.
\]
Thus $X\mapsto[\mathcal P_z(X)]_z$ is a channel with a classical record $z$
relative to the ensemble measure. Each $\mathcal P_z$ need only be completely
positive. Applying this channel to $V$ gives
\begin{align*}
 (\id_Y\otimes\mathcal P_z)(J_\Lambda)
   &= (\Lambda\otimes\id_R)(\rho^z_{AR}),\\
 (\id_Y\otimes\mathcal P_z)(\Lambda(\tau_A)\otimes\tau_V)
   &= \Lambda(\tau_A)\otimes\rho_R .
\end{align*}
Both outputs have trace one for each $z$. The record therefore has the same
distribution in both cases. Applying data processing to the two inputs gives
Eq.~\eqref{eq:prepare}.

For a continuous ensemble we can first record a finite partition of state space and
then let its mesh tend to zero. The same pinching argument as in
Lemma~\ref{lem:entlocal} gives $\rho^z_{AR}\le Q^2\tau_A\otimes\rho_R$.
Applying $\Lambda\otimes\id_R$ shows that the first output is bounded above by
$Q^2$ times the second. Hence the relative entropy is continuous and uniformly
bounded on the relevant support.
\end{proof}

\subsubsection{The block preceding the retained layers}

Set $\ell=L-br\ge b$ and condition on the gates through layer $\ell-b$. The resulting state $\xi_{AR}$ has marginal $\rho_R$ and is independent of both the next $b$ layers of gates $Z$ and the retained gates in layers $\ell+1,\ldots,L$. For $j=\ell,L$, collect the noise since each site's last gate in
\[
 \mathcal T_j=\bigotimes_{i=1}^n\cN^{h_i(j)} .
\]
To apply Lemma~\ref{lem:prepare}, we need an ensemble with mean
$\tau_A\otimes\rho_R$. We therefore move the noise following the last gate on
each wire in $Z$, including any subsequent idle noise, to the end of the block.
We only interchange maps on disjoint sites. Denoting the remaining circuit by
$\Xi_Z$, we have
\begin{equation}
 \Phi_{[\ell-b,\ell]}=\mathcal T_\ell\circ\Xi_Z,
 \qquad \mathcal T_\ell(\tau_A)=\pi_\ell .
 \label{eq:cutblock}
\end{equation}
With noise only on gate outputs, $h_i(j)=1$ on every wire.

By the first design moment, averaging a gate in $\Xi_Z$ replaces the state on its
support by the maximally mixed state, independently of the remaining systems.
This replacement factors over sites. In particular, any trace-preserving noise
preceding the last replacement on a wire has no effect on the average.
Since the gates are independent and $Z$ covers every site, we obtain
\[
 \rho^Z_{AR}\coloneqq(\Xi_Z\otimes\id_R)(\xi_{AR}),\qquad
 \E_Z\rho^Z_{AR}=\tau_A\otimes\rho_R,\qquad
 (\rho^Z)_R=\rho_R .
\]
The independence of $\xi_{AR}$ from $Z$ is essential for the second equality.

Let $\mathcal M$ be the identity or a fixed measurement with finitely many outcomes stored in a classical register. For fixed retained gates, set
\begin{equation}
 \Lambda=\mathcal M\circ\Phi_{[\ell,L]}\circ\mathcal T_\ell,
 \qquad \Lambda(\tau_A)=\mathcal M(\omega_\ell).
 \label{eq:tailmap}
\end{equation}
The true output is $(\Lambda\otimes\id_R)(\rho^Z_{AR})$. The channel $\Lambda$
is independent of $Z$. Lemma~\ref{lem:prepare} therefore bounds the relative entropy
averaged over $Z$ by $I(Y:V)_{J_\Lambda}$. It remains to bound this mutual information
on average over the retained gates.

\subsubsection{Propagating the Choi state backwards}

Transposing the entire Choi state makes it easy to work backwards. Precomposing a channel with a gate or noise map then amounts to applying its adjoint on the input register. For a channel $\Gamma$ from a $Q$-dimensional register to a $K$-dimensional register $Y$, define
\begin{equation}
 W_\Gamma=\frac KQ(\id_Y\otimes\Gamma^\dagger)(\proj{\Omega_K}),
 \qquad \ket{\Omega_K}=\frac1{\sqrt K}\sum_{y=1}^K\ket{y}\ket{y}.
 \label{eq:backwardchoi}
\end{equation}
Since $\bra{y,i}W_\Gamma\ket{z,j}=Q^{-1}\bra z\Gamma(\ket j\bra i)\ket y$, we have $W_\Gamma=J_\Gamma^{\mathsf T}$ with both registers transposed. Its marginal on $V$ is $\tau_V$. Relative entropy is invariant under simultaneous transposition, so
\begin{equation}
 F_Y(W_\Gamma)=D\!\left(J_\Gamma\,\middle\|\,\Gamma(\tau_A)\otimes\tau_V\right)
              =I(Y:V)_{J_\Gamma}.
 \label{eq:choinfo}
\end{equation}

For a channel $T$ on the $Q$-dimensional register, Eq.~\eqref{eq:backwardchoi} gives the exact identity
\[
 W_{\Gamma\circ T}=(\id_Y\otimes T^\dagger)(W_\Gamma).
\]
Hence we can build $W_\Lambda$ from $W_{\mathcal M\circ\mathcal T_L}$ by traversing
the retained gates backwards. To identify the noise associated with each gate,
consider consecutive gates on site $i$ in layers $u<v$, with $v>\ell$.
Move the intervening noise immediately before the gate at $v$. With noise on all
sites we obtain $\cN^{v-u}$, where $1\le v-u\le b$ by site coverage.
With noise on gate outputs alone we obtain $\cN$. If $u\le\ell$, the factor
$\mathcal T_\ell$ in Eq.~\eqref{eq:tailmap} supplies the noise through the cut.
The noise following the final gate on each site is already in $\mathcal T_L$.

\inlinehead{Law of the gate record.}
In Lemma~\ref{lem:entcover} we averaged over the record law induced by the
backward maps. Here this law agrees with the original gate distribution. Indeed,
the marginal on $V$ starts at $\tau_V$ and the map $X\mapsto G^\dagger(U^\dagger XU)$
fixes the identity for every choice of $U$. The conditional weight $w(U)$ is
therefore one at every step, even though the marginal on $Y$ may change.

Write $W_j$ for the state after $j$ reversed blocks. We have
$W_0=W_{\mathcal M\circ\mathcal T_L}$ and $W_r=W_\Lambda$. For $r\ge1$,
\begin{equation}
 \begin{aligned}
 \E_{\Phi_{[\ell,L]}} I(Y:V)_{J_\Lambda}
 &= \E F_Y(W_r)\\
 &\le (1-\kappa_*)\E F_Y(W_{r-1})\\
 &\le (1-\kappa_*)^r I(Y:V)_{J_{\mathcal M\circ\mathcal T_L}} .
 \end{aligned}
 \label{eq:choicovers}
\end{equation}
In the first line we used Eq.~\eqref{eq:choinfo}. In the second line we
conditioned on $W_{r-1}$ and applied Lemma~\ref{lem:entcover} to the next block,
which covers every site. Iterating and using Eq.~\eqref{eq:choinfo} for $W_0$
gives the last line. If $r=0$, the initial and final states coincide.

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
Set $\mathcal M=\id$. Starting with the quantity in Eq.~\eqref{eq:fixedD}, we have
\[
 \begin{aligned}
 \E_\Phi D\big(\omega_{AR}\Vert\omega_\ell\otimes\rho_R\big)
 &\le \E_{\Phi_{[\ell,L]}} I(Y:V)_{J_\Lambda}\\
 &\le (1-\kappa_*)^r I(Y:V)_{J_{\mathcal T_L}}\\
 &= (1-\kappa_*)^r \sum_{i=1}^n\iota_{\cN^{h_i(L)}}\\
 &\le n\iota_{\cN}(1-\kappa_*)^r .
 \end{aligned}
\]
In the first line we applied Lemma~\ref{lem:prepare} to the block $Z$ and averaged
over the remaining gates. In the second line we used Eq.~\eqref{eq:choicovers}.
The third line follows from additivity of mutual information on product states.
In the last line we applied data processing, since $J_{\cN^h}$ is obtained by
applying $\cN^{h-1}$ to the output of $J_{\cN}$ for every $h\ge1$. Pinsker's
inequality $\td^2\le D/2$ now gives Eq.~\eqref{eq:fixedT}.

To prove Eq.~\eqref{eq:fixedpair}, suppose $\rho\ne\sigma$ and let $\rho_+,\rho_-$
be the normalized positive and negative parts of $\rho-\sigma$. By linearity,
\[
 \begin{aligned}
 \E_\Phi\,\td\big(\Phi(\rho),\Phi(\sigma)\big)
 &=\td(\rho,\sigma)\,\E_\Phi\,\td\big(\Phi(\rho_+),\Phi(\rho_-)\big)\\
 &\le\td(\rho,\sigma)\sum_{z\in\{+,-\}}
         \sqrt{\E_\Phi\,\td\big(\Phi(\rho_z),\omega_\ell\big)^2}\\
 &\le 2\sqrt{n\log q}\,(1-\kappa_*)^{r/2}\td(\rho,\sigma).
 \end{aligned}
\]
In the second line we applied the triangle inequality through the same
$\omega_\ell$ and then Cauchy--Schwarz. In the last line we used
Eq.~\eqref{eq:fixedT} for each fixed input and $\iota_{\cN}\le2\log q$.
For $L\ge b$ we can take $r=\lfloor L/b\rfloor-1$.

Finally, take a trivial reference $R$ and let $\mathcal M$ be the given
measurement. The first two lines of the relative-entropy bound now give
$\E_\Phi D(P\Vert P_\ell)\le(1-\kappa_*)^r I(Y:V)_{J_{\mathcal M\circ\mathcal T_L}}$.
Since $Y$ is classical, $S(V|Y)$ is an average of nonnegative entropies.
Hence $I(Y:V)\le S(V)=n\log q$, proving Eq.~\eqref{eq:fixedmeas}.
\end{proof}

\inlinehead{Blocks of unequal length.}
For qubits, partition the last $m$ layers into $r+1$ consecutive blocks of any lengths, each covering every qubit. Let $\ell$ be the end of the first block and replace $b$ in Eq.~\eqref{eq:cutblock} by its length. Apply Lemma~\ref{lem:entcover} to the remaining $r$ blocks in reverse order. The proof of $\kappa_*\ge p/8$ in Sec.~\ref{sec:fixedstatement} holds uniformly for all noise powers $\cN^k$, $k\ge1$. Thus Eq.~\eqref{eq:fixedpair} holds for these $m$ layers with $(1-p/8)^{r/2}$ in place of $(1-\kappa_*)^{r/2}$. Bounded gaps convert the block count to a depth bound.

\subsection{Classical sampling on a chain or ring}\label{sec:sampling}

\begin{proof}[Proof of Theorem~\ref{thm:sampling}]
We give the algorithm for qudits of any fixed dimension $q$. By applying the
relative-entropy bound directly to the measured distribution, we obtain a slightly
shorter cutoff. For qubits, setting $\kappa_0=p/8$ below halves the coefficient
of $\log(1/\delta)$ compared with Eq.~\eqref{eq:simplecut}.

\inlinehead{Choosing the retained layers.}
Fix a lower bound $0<\kappa_0\le\kappa_*$ with $\kappa_0=\Omega_q(p)$ and take
\begin{equation}
 r=\left\lceil\frac{1}{\kappa_0}\log\frac{2n\log q}{\eps^2\delta}\right\rceil,\qquad
 m_{\rm TV}=br .
 \label{eq:cutoff}
\end{equation}
If $L\ge m_{\rm TV}+b$, we initialize the last $m_{\rm TV}$ layers in the product
state $\pi_{L-m_{\rm TV}}$ of Eq.~\eqref{eq:cutstate}. We thus need the gate locations
in the preceding $b$ layers, which we can store during the same pass.
The all-zero restart of Sec.~\ref{sec:classical} only uses the retained layers.
If $L<m_{\rm TV}+b$, we keep the full circuit and its original input.

Let $P'$ denote the resulting measurement distribution. In the first case,
\begin{equation}
 \Pr_\Phi\{\TV(P_\Phi,P')>\eps/2\}
 \le \frac{2}{\eps^2}\E_\Phi D(P_\Phi\Vert P')
 \le \frac{2n\log q}{\eps^2}(1-\kappa_*)^r\le\delta .
 \label{eq:sampleprob}
\end{equation}
In the first inequality we used Markov's inequality and $\TV^2\le D/2$.
The second follows from Eq.~\eqref{eq:fixedmeas} and the last from our choice of $r$.
In the second case $P'=P_\Phi$.

If all gates act on pairs and the noise is amplitude damping, Eq.~\eqref{eq:adkappa}
allows $\kappa_0=3\gamma/16$. In particular, we can take
\[
 m_{\rm TV}=b\left\lceil\frac{16}{3\gamma}\log\frac{2n\log 2}{\eps^2\delta}\right\rceil .
\]
An open chain with alternating matchings uses $b=2$, whereas a perfect matching in every layer requires just $b=1$. With single-qubit gates as well, one can take $\kappa_0=p/8\ge\gamma/8$.

For both cutoffs, first certify a dyadic lower bound on $p$ within a factor two by refining an interval for $p$. This takes constant time at fixed noise. Use this lower bound for the decay rate and round $\eps,\delta$ down to powers of two within a factor two. In Eq.~\eqref{eq:simplecut} one may use $C\le2$. In Eq.~\eqref{eq:cutoff} choose $\kappa_0$ as above. Enclose the expression inside the ceiling in an interval of width less than one and round the upper endpoint up. This adds at most one layer or block to the cutoff for the rounded parameters and avoids deciding exact equality at an integer.

\inlinehead{Tensor network contraction.} Let $m\le m_{\rm TV}+b-1$ be the retained depth. Each wire of the density matrix network has dimension $q^2$. A cut between neighboring sites crosses at most one gate per layer. Assigning that gate to one side leaves at most two open indices per layer. On a ring, fix a second cut and move the first along the chain.

We need $P'(yx)$ for each extension $x$ of the sampled prefix $y$.
To compute this probability we insert the measurement effects for $yx$ and trace
out the remaining sites. Before sampling, we contract the unmeasured columns from
right to left, storing the result at each cut. At site $i$ we combine the contraction
for $y$ on the left, the effect for each of the $q$ candidate outcomes at $i$ and
the stored contraction on the right. Once we draw $x$, we update the left contraction
from $y$ to $yx$. The total cost is $n q^{O(m+1)}$ arithmetic operations.

\inlinehead{Small prefix probabilities.} Dividing by a small prefix probability can amplify numerical errors. We bound the error in the conditional law weighted by the probability of reaching that prefix. Define the exact conditional law arbitrarily if $P'(y)=0$. Given $y$, approximate the masses $v_x=P'(yx)$, take the real parts $\widehat v$, clip negative entries to zero and normalize. Use the uniform distribution if the clipped sum vanishes. The resulting conditional law $K_y$ satisfies
\begin{equation}
 P'(y)\,\TV(P'(\cdot\mid y),K_y)\le\|v-\widehat v\|_1 .
 \label{eq:clip}
\end{equation}
To see this, write $v^+_x\coloneqq\max\{0,\widehat v_x\}$. If $\|v^+\|_1>0$, then
\[
 2P'(y)\,\TV(P'(\cdot\mid y),K_y)
 =\|v-P'(y)K_y\|_1
 \le\|v-v^+\|_1+\big|\|v^+\|_1-P'(y)\big|
 \le2\|v-\widehat v\|_1 .
\]
We used $K_y=v^+/\|v^+\|_1$, $\|v\|_1=P'(y)$ and the fact that clipping cannot
increase the error in a nonnegative vector. If $v^+=0$, the right-hand side of
Eq.~\eqref{eq:clip} is at least $P'(y)$.

Let $\widehat P$ be the law obtained by using the kernels $K_y$.
We compute each mass to additive accuracy $\eps/(4q^{n+1})$. Then
\begin{equation}
 \begin{aligned}
 \TV(P',\widehat P)
 &\le\sum_{i=1}^n\sum_{|y|=i-1}P'(y)\,\TV\big(P'(\cdot\mid y),K_y\big)\\
 &\le\sum_{i=1}^n\sum_{|y|=i-1}\sum_x|P'(yx)-\widehat v_x(y)|
 \le \eps/4 .
 \end{aligned}
 \label{eq:kernels}
\end{equation}
For the first line we replace the exact kernels one at a time, starting at the
last site. When replacing the kernel at site $i$, the first $i-1$ kernels are still
exact, so the prefix $y$ has probability $P'(y)$. The second line follows from
Eq.~\eqref{eq:clip} and the fact that there are fewer than $q^{n+1}$ nonempty
prefixes. The sum over all prefixes is only needed in the analysis. The algorithm
computes the $q$ extensions of the one prefix it has sampled.

Finally, round the cumulative probabilities of each $K_y$ down to the coarsest dyadic
mesh of width at most $\eps/(4nq)$, keeping the final endpoint at one. This changes
each conditional law by at most $\eps/(4n)$ in total variation and requires
$O(\log(nq/\eps))$ random bits per symbol. Summing over the $n$ sites gives
$\TV(\widehat P,Q_\Phi)\le\eps/4$. Thus $\TV(P',Q_\Phi)\le\eps/2$ for every
circuit. Together with Eq.~\eqref{eq:sampleprob} this proves Eq.~\eqref{eq:sampling}.

\inlinehead{Bit complexity.} There are $O(n(m+1))$ local tensors of bounded dimension and norm. Expanding one probability gives at most $q^{O(n(m+1))}$ products. Telescoping the products shows that $O_q(n(m+1)+\log(1/\eps))$ bits after the binary point suffice when rounding each tensor. A common dyadic denominator per tensor allows exact rational contraction of the rounded network at polynomial bit length. This proves the claimed complexity, including for $L=0$.
\end{proof}

On an open chain, at most two open indices per layer give the retained state an exact matrix product operator representation of bond dimension at most $q^{4m}$. Our error bound concerns discarding early layers. It does not bound the error of compressing the state after each layer, as in numerical tensor network simulations~\cite{noh,cheng,wei}. Cichy \emph{et al.}~\cite{cichy} give a different guarantee in terms of observed truncation errors for pure-state trajectories.

The same contraction works on strips of fixed width by grouping columns into sites. For a square lattice, even one layer can cross the cut along its entire length. Other approaches exploit approximate Markov properties of measurement outcomes to condition only on nearby sites~\cite{napp,zhang,lee}. For shallow chains with depolarizing noise before each layer, K\"onig and Tomamichel~\cite{koenig} also obtain a parallel sampler.

\section{Logarithmic effective depth in diamond norm}\label{app:diamond}

We prove the uniform bound in Theorem~\ref{thm:main}. The input may now depend
on the entire circuit. The main step is to reduce the optimization over this input
and its reference to estimating the largest eigenvalue of a single positive
operator. We can then use the randomness of the earlier gates to bound this
eigenvalue.

\subsection{The order of the quantifiers}\label{sec:uniform}
Suppose we reveal the gates \emph{at the output}. Let $\ell=L-br\ge b$ as in
Theorem~\ref{thm:fixed}. Consider two channels that draw the same random circuit
and return a classical record of its gates. The first, $\mathfrak F$, applies
$\Phi$ to the input. The second, $\mathfrak R$, discards it and prepares
$\omega_\ell$ from Eq.~\eqref{eq:cutstate}. The trace norm adds over records,
so the state characterization of diamond distance~\cite{watrous} and
Eq.~\eqref{eq:fixedT} give
\begin{equation}
 \tfrac12\|\mathfrak F-\mathfrak R\|_\diamond
 =\sup_{\rho_{AR}}\E_\Phi\,\td\big((\Phi\otimes\id_R)(\rho_{AR}),\omega_\ell\otimes\rho_R\big)
 \le\sqrt{n\iota_{\cN}/2}\,(1-\kappa_*)^{r/2}.
 \label{eq:flagged}
\end{equation}
For continuous gate distributions we interpret the left-hand side as the limit
over finite partitions of the gate space. For a cell $B$, the corresponding
block of $\mathfrak F$ is $\int_B\Phi(\cdot)\,d\Pr(\Phi)$, and similarly for
$\mathfrak R$. The error in replacing the integral of the trace norm by the sum of
the block norms is bounded by the largest variation of the output difference
within a cell. It tends to zero uniformly in the input by compactness, since we
can take $\dim R=q^n$.

\inlinehead{Revealing the gates before choosing the input.}
The supremum now moves \emph{inside} the expectation. A simple example shows
that the two quantities can differ exponentially. Draw $j$ uniformly from
$\{1,\ldots,d\}$ with $d=2^n$. Compare the binary measurement
$\{\proj j,I-\proj j\}$ with a channel returning an independent Bernoulli bit of
mean $1/d$. For a fixed input $\rho_{AR}$ the two blocks of the output difference
are negatives of one another. The mean trace distance is therefore
\[
 \frac1d\sum_{j=1}^d\big\|\bra j\rho_{AR}\ket j-\rho_R/d\big\|_1
 \le\frac1d\sum_{j=1}^d\left(\tr[\bra j\rho_{AR}\ket j]+\frac1d\right)
 =\frac2d .
\]
Knowing $j$ lets us choose $\ket j$, giving trace distance $1-1/d$.

\inlinehead{A single comparison state suffices.}
We use the diamond norm of a linear map $\Lambda$ with input dimension $d$,
\[
 \|\Lambda\|_\diamond\coloneqq\sup_{\|Z\|_1=1}\|(\id_d\otimes\Lambda)(Z)\|_1 .
\]
For a difference of channels the supremum can be taken over states~\cite{watrous}.
For any channel $\Psi$, set
\begin{equation}
 f(\Psi)\coloneqq\sup_\sigma\tfrac12\|\Psi-\cE_{\Psi(\sigma)}\|_\diamond .
 \label{eq:fdiamond}
\end{equation}
For any output state $\omega$ and preceding channel $\mathcal P$,
\begin{equation}
 f(\Psi\circ\mathcal P)
 \le \|(\Psi-\cE_\omega)\circ\mathcal P\|_\diamond
 \le \|\Psi-\cE_\omega\|_\diamond .
 \label{eq:replace}
\end{equation}
Indeed, the triangle inequality gives
\[
 \begin{aligned}
 \big\|\Psi\circ\mathcal P-\cE_{\Psi(\mathcal P(\sigma))}\big\|_\diamond
 &\le \big\|(\Psi-\cE_\omega)\circ\mathcal P\big\|_\diamond
       +\|\omega-\Psi(\mathcal P(\sigma))\|_1 \\
 &\le 2\big\|(\Psi-\cE_\omega)\circ\mathcal P\big\|_\diamond .
 \end{aligned}
\]
In the first line we used that the diamond norm of the difference of two
replacement channels is the trace norm of the difference of their output states.
In the second line we evaluated the channel difference on $\sigma$. Taking the
supremum gives the first inequality in Eq.~\eqref{eq:replace}. The second follows
from $\|\mathcal P\|_\diamond=1$. We will exploit the freedom to choose $\omega$
using only the later gates.

\subsection{From a Choi estimate to one positive operator}\label{sec:isometries}

Write $\tau=I/Q$ for the maximally mixed state on a $Q$-dimensional input and
$\tr_\tau X\coloneqq\tr X/Q$. Given a channel $\Gamma$, let
$\omega=\Gamma(\tau)$ and $\Delta=\cE_\omega$. Appendix~\ref{app:trace} bounds
the relative entropy between $J_\Gamma$ and $J_\Delta=\omega\otimes\tau$ when
$\Gamma$ is the later part of the circuit. We first show what this tells us
about distinguishing $\Gamma$ and $\Delta$ after an arbitrary earlier channel.

\begin{lemma}[One operator for all inputs]\label{lem:isometry}
For two channels $\Gamma,\Delta$ with the same input and output spaces,
there is an operator $0\le M\le4I$ depending only on these channels such that
\begin{equation}
 \tr_\tau M\le D(J_\Gamma\Vert J_\Delta),\qquad
 \tfrac12\|(\Gamma-\Delta)\circ\mathcal P\|_\diamond
 \le\|\mathcal P^\dagger(M)\|_\infty^{1/2}
 \label{eq:positive}
\end{equation}
for every channel $\mathcal P$ with output dimension $Q$.
\end{lemma}

\begin{proof}
We construct two isometries $A,B$ into the same output and environment
and take $M\coloneqq(A-B)^\dagger(A-B)$. The second bound then follows by
applying both isometries to the same purification. Our choice of isometries
will ensure that their squared distance, averaged over a basis, is small.

With the output index first as in Appendix~\ref{sec:bounds}, put
\[
 A\ket i\coloneqq\sqrt Q\sum_{y,j}
         (\sqrt{J_\Gamma})_{yi,j}\ket y\ket j ,
\]
where $j$ indexes the columns of $\sqrt{J_\Gamma}$. Tracing out the $j$ register
in $A\ket i\bra{i'}A^\dagger$ gives matrix elements
$Q(J_\Gamma)_{yi,y'i'}=\bra y\Gamma(\ket i\bra{i'})\ket{y'}$.
Hence $A$ realizes $\Gamma$, and trace preservation gives $A^\dagger A=I$.
Define $B$ in the same way using $\Delta$. Thus $M\le4I$ and
\[
 \tr_\tau M
 =\tfrac1Q\normF{A-B}^2
 =\normF{\sqrt{J_\Gamma}-\sqrt{J_\Delta}}^2
 \le D(J_\Gamma\Vert J_\Delta).
\]
For the inequality, let $a_i,b_j$ be the eigenvalues of the two states with
eigenvectors $u_i,v_j$. Multiply
$(\sqrt a-\sqrt b)^2\le a\log(a/b)-a+b$ at $a=a_i,b=b_j$ by
$|\langle u_i|v_j\rangle|^2$ and sum. The scalar inequality follows from
$x\log x-x+1\ge0$ at $x=\sqrt{a/b}$, with the usual limits at zero.

Now fix any joint input with marginal $\rho$ on the system and purify the state
after applying $\mathcal P$ to the system. Denote the purification by $\ket\psi$.
For the two outputs, including the original reference, we obtain
\[
 \begin{aligned}
 \td(\rho_{\rm out}^\Gamma,\rho_{\rm out}^\Delta)^2
 &\le \|[(A-B)\otimes I]\ket\psi\|_2^2\\
 &=\tr[M\mathcal P(\rho)]
 =\tr[\mathcal P^\dagger(M)\rho]\\
 &\le\|\mathcal P^\dagger(M)\|_\infty .
 \end{aligned}
\]
In the first line we used contractivity under partial trace and the fact that
the trace distance between two pure states is at most the Euclidean distance
between their vectors. The second line uses the definition of $M$.
Taking the supremum over joint inputs proves Eq.~\eqref{eq:positive}.
\end{proof}

A small $\tr_\tau M$ alone gives little control over $\|M\|_\infty$.
For example, a rank-one projector has normalized trace $1/Q$ and operator norm
one. We next show how independent earlier gates resolve this problem.

\subsection{The effect of the earlier gates on a positive operator}\label{sec:smoothing}

We consider $s_0$ consecutive blocks of $b$ layers on $n$ qudits. In this
subsection the noise is grouped with the \emph{next} gate on each site.
Thus each gate is $\cU\circ G$, with incoming noise $G$ as in
Eq.~\eqref{eq:kappadef}. Even the first gate on each wire receives noise
from a preceding gate outside these blocks. We include no noise after the
last gate on each wire, since that noise will be part of $\Gamma$.

Set $Q=q^n$ and use the normalized Schatten norms
$\|X\|_{r,\tau}\coloneqq(\tr_\tau |X|^r)^{1/r}$.
We choose the number of blocks so that the final norm index is at least
$2\log Q$. At this index, the normalization costs at most a factor $\sqrt e$
when we pass to the operator norm.

\begin{lemma}[From the normalized $2$-norm to the operator norm]\label{lem:smooth}
For $p>0$, set
\[
 h\coloneqq 1+\frac{p}{16\log q},\qquad
 s_0\coloneqq\left\lceil\frac{\log(n\log q)}{\log h}\right\rceil .
\]
Let $\mathcal P$ consist of $s_0$ blocks as above. For every $M\ge0$
fixed independently of its gates,
\begin{equation}
 \E_{\mathcal P}\|\mathcal P^\dagger(M)\|_\infty^2
 \le e\,\|M\|_{2,\tau}^2 .
 \label{eq:smooth}
\end{equation}
\end{lemma}

We will increase the norm index by a factor $h$ per block. We first compare
one block with independent depolarization in the $2$-norm and then prove the
required norm inequality for depolarization.

\inlinehead{One block in the $2$-norm.}
Write $\cD_z(X)\coloneqq zX+(1-z)\tr(X)I/q$ and let $\cD_{z,R}$ apply
$\cD_z$ on each site of $R$, acting as the identity elsewhere. For a block
$\mathcal T$ of $b$ layers we claim that
\begin{equation}
 \E_{\mathcal T}\|\mathcal T^\dagger(X)\|_{2,\tau}^2
 \le\|\cD_z^{\otimes n}(X)\|_{2,\tau}^2,\qquad z=e^{-p/8}.
 \label{eq:smoothblock}
\end{equation}
To see this, traverse the gates backwards. Let $R$ be the set of sites
we have yet to visit. If the next gate acts on $A$, put $R'=R\setminus A$
and write $K_U(X)=G^\dagger(U^\dagger XU)$ for its backward action.
Condition on all gates visited so far, so $X$ is fixed. With
$\langle X,Y\rangle_\tau=\tr_\tau(X^\dagger Y)$ we have
\[
 \begin{aligned}
 \E_U\|\cD_{z,R'}K_U(X)\|_{2,\tau}^2
 &=\E_U\|K_U(\cD_{z,R'}X)\|_{2,\tau}^2\\
 &=\langle \cD_{z,R'}X,P_A(\cD_{z,R'}X)\rangle_\tau\\
 &\le\|\cD_{z,R}X\|_{2,\tau}^2 .
 \end{aligned}
\]
The first line uses $A\cap R'=\varnothing$. In the second line $P_A$ is
the map $\mathcal B_G^*\mathcal B_G$ in Eq.~\eqref{eq:enttwirl}, tensored with
the identity off $A$. It fixes operators proportional to the identity on $A$.
On the traceless subspace of $A$ its eigenvalue is
\[
 a_G=\frac{d^2\tr J_G^2-1}{d^2-1}
 \le\tr J_G^2\le(1-p/4)^{|A|}\le z^{2|A|},
 \qquad d=q^{|A|},
\]
by Lemma~\ref{lem:noise} and multiplicativity of Choi purity on tensor products.
For the last line, expand in the product basis of Eq.~\eqref{eq:p}.
If a label is nonidentity on $A$ and has $j$ nonidentity factors on $A\cap R$,
its squared coefficient gets a factor $a_G\le z^{2j}$ on the left and $z^{2j}$
on the right. Identity labels on $A$ give equality. Iterating from all sites
to $R=\varnothing$ proves Eq.~\eqref{eq:smoothblock} by site coverage.

\inlinehead{A norm inequality for depolarization.}
For all matrices $X$ and $0\le\theta\le1$ we will use
\begin{equation}
 \|\cD_{q^{-\theta}}^{\otimes n}(X)\|_{2,\tau}
 \le\|X\|_{u,\tau},\qquad u=\frac{2}{1+\theta/2}.
 \label{eq:hyper}
\end{equation}
We give a proof for every local dimension $q$. By duality the endpoint
$\theta=1$ amounts to bounding the $4$-norm by the $2$-norm. We prove
this bound first for classical functions and then for matrices.

On a uniform space of $q^2$ points, write a complex function as $a+g$,
where $\E g=0$ and $v=\E|g|^2$. The classical noise operator $T_z$ sends
$a+g$ to $a+zg$. At $z=1/q$ we have
\[
 \begin{aligned}
 \E|a+zg|^4
 &\le |a|^4+6z^2|a|^2v+4z^3q|a|v^{3/2}+z^4q^2v^2\\
 &\le |a|^4+\tfrac8{q^2}|a|^2v+\tfrac3{q^2}v^2
 \le (|a|^2+v)^2 .
 \end{aligned}
\]
In the first line we expanded the fourth power and used
$\|g\|_\infty\le q\sqrt v$. In the second line we used
$2|a|\sqrt v\le |a|^2+v$ and $q\ge2$.
This bound tensorizes. For two variables apply it first in $x$ at fixed $y$,
use Minkowski's inequality
$\|f\|_{L_4(y;L_2(x))}\le\|f\|_{L_2(x;L_4(y))}$, then apply the bound in $y$.
Induction gives $\|T_{1/q}^{\otimes n}f\|_4\le\|f\|_2$.

Now expand $X=\sum_\mu x_\mu W_\mu$ in tensor products of the cyclic shift
and phase operators, indexed by $\mu\in(\mathbb Z_q^2)^n$. These Weyl
operators are orthonormal for $\langle\cdot,\cdot\rangle_\tau$ and their
products add the labels up to a phase. For the characters $\chi_\mu$ of
the same group put $f=\sum_\mu |x_\mu|\chi_\mu$. Then
\[
 \|\cD_{1/q}^{\otimes n}(X)\|_{4,\tau}^4
 \le\|T_{1/q}^{\otimes n}f\|_4^4
 \le\|f\|_2^4=\|X\|_{2,\tau}^4.
\]
Indeed, both noise operators multiply the corresponding coefficient by
$q^{-|\mu|}$, where $|\mu|$ counts the nonidentity sites.
In $\tr_\tau[(X^\dagger X)^2]$ only terms with
$-\mu+\nu-\rho+\sigma=0$ survive. Taking absolute values drops their
phases and gives exactly the classical fourth moment. This proves the first
inequality after applying the noise. By self-adjointness and duality,
$\cD_{1/q}^{\otimes n}$ therefore maps the normalized Schatten $4/3$-norm
to the $2$-norm with norm at most one.

To interpolate, take $\|X\|_{u,\tau}=\|Y\|_{2,\tau}=1$ and write $X=V|X|$.
Apply the three-lines theorem on $0\le\Re w\le1$ to
\[
 g(w)=\tr_\tau\!\left[
   Y^\dagger\cD_{q^{-w}}^{\otimes n}\big(V|X|^{u(1/2+w/4)}\big)\right],
\]
setting the power to zero on the kernel of $|X|$.
At $\Re w=0$ the argument of the map has $2$-norm one, and at $\Re w=1$
it has $4/3$-norm one, both normalized. The imaginary part in $q^{-w}$
only adds phases to the Weyl coefficients, preserving the output $2$-norm.
Thus $|g(w)|\le1$ on both boundaries. Since $u(1/2+\theta/4)=1$,
taking the supremum over $Y$ at $w=\theta$ proves Eq.~\eqref{eq:hyper}.

\begin{proof}[Proof of Lemma~\ref{lem:smooth}]
We want to increase the moment order using only the second moment of the gates.
For a fixed realization of one block let $K=\mathcal T^\dagger$. For every
$M\ge0$ and real $t\ge1$ we have
\begin{equation}
 \tr_\tau[K(M)^{2t}]\le\tr_\tau[K(M^t)^2].
 \label{eq:scalarpower}
\end{equation}
Indeed, let $v_i$ be an eigenbasis of $K(M)$ with eigenvalues $\lambda_i$.
Since $K$ is positive and unital, $X\mapsto\langle v_i,K(X)v_i\rangle$
is a state. Scalar Jensen applied to the spectral decomposition of $M$ gives
$\lambda_i^t\le\langle v_i,K(M^t)v_i\rangle$. Squaring and summing proves
Eq.~\eqref{eq:scalarpower}, since the sum of squared diagonal entries is at
most the squared Frobenius norm.

With $\theta=p/(8\log q)$, Eq.~\eqref{eq:hyper} has $q^{-\theta}=e^{-p/8}$
and $u=2/h$. Thus, for one block,
\[
 \begin{aligned}
 \E_{\mathcal T}\|\mathcal T^\dagger(M)\|_{2t,\tau}^{2t}
 &\le \E_{\mathcal T}\|\mathcal T^\dagger(M^t)\|_{2,\tau}^2\\
 &\le \|\cD_{e^{-p/8}}^{\otimes n}(M^t)\|_{2,\tau}^2\\
 &\le \|M^t\|_{2/h,\tau}^2=\|M\|_{2t/h,\tau}^{2t}.
 \end{aligned}
\]
The three inequalities are Eqs.~\eqref{eq:scalarpower}, \eqref{eq:smoothblock}
and~\eqref{eq:hyper}, respectively.

Let $M_j$ be the operator after $j$ backward blocks, starting at $M_0=M$.
At step $j$ take $t=h^j$. The next block is independent of $M_{j-1}$, so
Jensen's inequality for the power $1/t$ gives
\[
 \E\big[\|M_j\|_{2h^j,\tau}^2\mid M_{j-1}\big]
 \le \|M_{j-1}\|_{2h^{j-1},\tau}^2 .
\]
Since $h^{s_0}\ge n\log q=\log Q$, we conclude that
\[
 \E\|M_{s_0}\|_\infty^2
 \le Q^{1/h^{s_0}}\E\|M_{s_0}\|_{2h^{s_0},\tau}^2
 \le e\,\E\|M_{s_0-1}\|_{2h^{s_0-1},\tau}^2
 \le e\,\|M\|_{2,\tau}^2 .
\]
The first inequality bounds the largest eigenvalue by the Schatten norm
before normalization. The last two steps use the conditional inequality,
first once and then for all remaining blocks.
\end{proof}

\subsection{Proof of the uniform estimate}\label{sec:joint}

We prove the diamond-norm bound for qudits of any fixed dimension $q$.
In the notation of Lemma~\ref{lem:smooth}, suppose first that
$m\ge b(s_0+1)$. Write
\[
 m=a+b s_0+b r,\qquad
 r=\lfloor m/b\rfloor-1-s_0,\qquad b\le a<2b .
\]
Number the retained layers from $1$ to $m$. Reserve the first $a$ layers
so that every subsequent gate has a preceding gate on each of its wires.
As in Sec.~\ref{sec:fixedproof}, move the noise between consecutive gates
to the incoming wire of the later gate. Leave the final noise on each site
at the output. We obtain $\Psi_m=\Gamma\circ\mathcal P\circ\mathcal P_0$,
as shown in Fig.~\ref{fig:split}. The channel $\mathcal P_0$ contains the
operations left in the reserved layers, $\mathcal P$ consists of the next
$s_0$ blocks with their incoming noise, and $\Gamma$ contains the last $r$
blocks and the terminal noise.

\par\medskip\noindent\begin{minipage}{\linewidth}
\centering
\begin{tikzpicture}[x=1pt,y=1pt,>=Stealth,font=\small,line cap=round]
\draw[navy,->] (-21,0)--(388,0);
\foreach \x/\w/\col/\name/\size in
  {0/80/mute/{\mathcal P_0}/{$a$ layers},
   113/102/paperblue/{\mathcal P}/{$s_0$ blocks},
   253/108/paperteal/{\Gamma}/{$r$ blocks}}{
  \filldraw[rounded corners=2pt,draw=\col,fill=\col!5,line width=.6pt]
       (\x,-13) rectangle ++(\w,26);
  \node[\col] at (\x+\w/2,0){$\name$};
  \node[\col,font=\footnotesize] at (\x+\w/2,22){\size};}
\foreach \x in {96,234}{
  \draw[slate,densely dashed] (\x,11)--(\x,-22);}
\node[paperteal] (M) at (234,-31) {$M$};
\node[paperblue] (PM) at (96,-31) {$\mathcal P^\dagger(M)$};
\draw[paperblue,->,line width=.7pt] (M.west)--(PM.east);
\draw[paperteal,->,line width=.7pt] (305,-15) |- (M.east);
\end{tikzpicture}
\par\smallskip\raggedright\footnotesize\refstepcounter{figure}\label{fig:split}\textsc{Fig.~\thefigure.}
The circuit acts from left to right. We first use $\Gamma$ to construct $M$
at its input (Lemma~\ref{lem:isometry}). Holding $M$ fixed, we propagate it
backwards through the independent gates of $\mathcal P$ (Lemma~\ref{lem:smooth}).
\end{minipage}
\par\medskip\noindent
Let $\ell=m-br$ be the cut between $\mathcal P$ and $\Gamma$.
For example, if $b\ge3$ and $r\ge1$, a site may have consecutive gates in
layers $\ell-1$ and $\ell+2$.
With noise on all sites, $\Gamma$ starts on this wire with $\cN^3$,
including two applications from layers at or before the cut. With noise on
gate outputs alone, it starts with $\cN$. In both cases we have interchanged
only operations on disjoint wires. The schedule fixes the noise powers, so the
gates of the three channels remain independent.

With the indexing above we have
$\Gamma=\Phi_{[\ell,m]}\circ\mathcal T_\ell$ as in Eq.~\eqref{eq:tailmap}.
This also holds for $r=0$, when $\Gamma=\mathcal T_m$.
Taking $\mathcal M=\id$ in Eq.~\eqref{eq:choicovers} gives, for
$\Delta=\cE_{\Gamma(\tau)}$,
\begin{equation}
 \E_\Gamma D(J_\Gamma\Vert J_\Delta)
 \le n\iota_{\cN}(1-\kappa_*)^r .
 \label{eq:latechoi}
\end{equation}

Take the operator $M$ from Lemma~\ref{lem:isometry} for these $\Gamma,\Delta$.
By Eq.~\eqref{eq:replace} we may drop $\mathcal P_0$ and use the single
comparison state $\Gamma(\tau)$. Thus
$f(\Psi_m)\le\|(\Gamma-\Delta)\circ\mathcal P\|_\diamond
\le2\|\mathcal P^\dagger(M)\|_\infty^{1/2}$.
Taking fourth powers, we obtain
\begin{equation}
 \begin{aligned}
 \E_{\Psi_m} f(\Psi_m)^4
 &\le16\,\E_\Gamma\E_{\mathcal P}\|\mathcal P^\dagger(M)\|_\infty^2\\
 &\le16e\,\E_\Gamma\tr_\tau(M^2)\\
 &\le64e\,\E_\Gamma D(J_\Gamma\Vert J_\Delta)\\
 &\le64e\,n\iota_{\cN}(1-\kappa_*)^r .
 \end{aligned}
 \label{eq:fourth}
\end{equation}
In the second line we applied Lemma~\ref{lem:smooth} at fixed $\Gamma$.
This is where independence matters. In the third line we used $M^2\le4M$
and Eq.~\eqref{eq:positive}. The last line is Eq.~\eqref{eq:latechoi}.
The supremum defining $f$ was taken before any gate average.

\inlinehead{Depth at a prescribed accuracy.}
Since $\iota_{\cN}\le2\log q$, Markov's inequality gives
\begin{equation}
 \Pr_{\Psi_m}\{f(\Psi_m)>\eps\}\le\delta
 \quad\text{if}\quad
 m\ge b\left(1+s_0+
  \left\lceil\frac1{\kappa_*}\log\frac{128e\, n\log q}{\eps^4\delta}\right\rceil\right).
 \label{eq:depth}
\end{equation}
In particular, $O_q((b/p)\log(n/(\eps\delta)))$ layers suffice. Thus, with probability
at least $1-\delta$, all states $\rho_{AR}$ at time $L-m$ and all restart
states $\sigma$ simultaneously satisfy
\begin{equation}
 \td\big((\Psi_m\otimes\id_R)(\rho_{AR}),\Psi_m(\sigma)\otimes\rho_R\big)
 \le\eps .
 \label{eq:reference}
\end{equation}

\inlinehead{The exponential bound at every depth.}
For each fixed $q$ there is a constant $c_q>0$ such that
\begin{equation}
 \E_{\Psi_m} f(\Psi_m)\le\min\{1,n e^{-c_q pm/b}\}.
 \label{eq:diamond}
\end{equation}
Indeed, $s_0+2=O_q(p^{-1}\log n)$ and $\kappa_*\ge c'_q p$ by
Sec.~\ref{sec:fixedstatement}. Once $pm/b\ge A_q\log n$ for a sufficiently
large $A_q$, we have $r\ge m/(2b)$ and
$128e\, n\log q\le e^{c'_q pm/(4b)}$. Taking fourth roots in
Eq.~\eqref{eq:fourth} gives the claim with $c_q=\min\{1/A_q,c'_q/16\}$.
Below the threshold we use $f\le1$.

\Needspace{10\baselineskip}
\inlinehead{The qubit constant.}
We verify $c_2=1/96$ in Theorem~\ref{thm:main}.
It suffices to treat $pm/b\ge96\log n$. Since $\log(1+x)\ge x/(1+x)$ and
$\log 2<1$, we have
\[
 s_0\le 1+\frac{16\log 2+p}{p}\log n
 \le 1+\frac{13}{p}\log n .
\]
Thus $m\ge b(s_0+1)$ even for $n=2$, and $r\ge m/b-3-13(\log n)/p$.
Since $\kappa_*\ge p/8$, Eq.~\eqref{eq:fourth} yields
\[
 \begin{aligned}
 \E_{\Psi_m} f(\Psi_m)
 &\le (128e\,n\log 2)^{1/4} e^{-pr/32}\\
 &\le 2\sqrt2\,e^{1/4+3/32}(2\log 2)^{1/4}
       n^{21/32}e^{-pm/(32b)}\\
 &\le n^3e^{-pm/(32b)}\le n e^{-pm/(96b)} .
 \end{aligned}
\]
In the second line we substituted the lower bound on $r$ and used $p\le1$.
In the last line the numerical prefactor is below $4.5$, $n\ge2$ and
$pm/(48b)\ge2\log n$. This proves Eq.~\eqref{eq:mainuniform}.

For any $\rho,\sigma$ we have $\td(\Psi_m(\rho),\Psi_m(\sigma))\le f(\Psi_m)$.
Taking $m=L$ thus gives
\begin{equation}
 \E_\Phi\sup_{\rho,\sigma}\|\Phi(\rho)-\Phi(\sigma)\|_1
 \le 2n e^{-c_q pL/b}.
 \label{eq:full}
\end{equation}
This reduces the exponential prefactor in Eq.~(B36) of the preprint of
Ref.~\cite{mele} to $2n$ for arbitrary connectivity. For two inputs fixed in
advance, Eq.~\eqref{eq:fixedpair} gives a prefactor of order $\sqrt n$.
In particular, for qubits and $m\ge (32b/p)\log(C\sqrt n)$,
Eq.~\eqref{eq:mainfixed} bounds the expected trace distance by $e^{-pm/(32b)}$,
as asked in Sec.~III.B.1 of that preprint.

Other contraction estimates concern tensor powers of a non-unital qubit
channel~\cite{fawzi}, global random gates~\cite{quek} or an average over input
states~\cite{ibarrondo}. In Eq.~\eqref{eq:full} the gates act on at most two
sites and the input pair may depend on all the gates.

\section{A refinement for weak noise on lattices}\label{app:refinement}

Theorem~\ref{thm:main} applies to any connectivity. When the noise strength
decreases with $n$, lattice geometry can reduce the required depth.
For instance, at $p=1/n$ and fixed accuracy and failure probability,
the general bound gives $O(n\log n)$ layers. We now show that under edge
coverage, $O(n)$ layers suffice.

\begin{proposition}[Depth under edge coverage]\label{prop:edge}
Consider a rectangular lattice of fixed dimension $D$ with nearest-neighbor
gates and open or periodic boundaries. Suppose every edge is used at least once
in every $b$ consecutive layers. There exists a constant $C_{D,q,b}>0$ such that, for any $p>0$,
Eq.~\eqref{eq:reference} holds simultaneously for all inputs and restart states
with probability at least $1-\delta$ whenever
\begin{equation}
 L\ge m\ge C_{D,q,b}\left(\frac{\log(2+np)}{p}
           +\max\left\{1,\frac1{np}\right\}\log\frac1{\eps\delta}\right).
 \label{eq:sharper}
\end{equation}
\end{proposition}

We only need to treat $0<p<p_{\rm cut}$ for a sufficiently small constant
$p_{\rm cut}>0$ depending on $D,q,b$. Indeed, for $p\ge p_{\rm cut}$,
Eq.~\eqref{eq:depth} suffices since $1/p\le1/p_{\rm cut}$ and
$\log n\le\log(2+np)+\log(1/p_{\rm cut})$.

\subsection{Localizing the change in the channel}\label{sec:cut}
We depolarize a middle block of layers and track how the change can reach the
output. This gives a replacement channel, so we can use Eq.~\eqref{eq:replace}.
For local depolarizing noise, Nelson, Rajakumar and Gullans~\cite{percolated}
analyze connected components of output Pauli supports. Since non-unital noise
can create traceless components, we track connectivity in both space and time.

\subsubsection{Expanding the circuit into active boxes}

Let $\Psi$ comprise the last $(4r+1)H$ layers, grouped into slabs of $H\ge4b$ layers indexed chronologically by $-2r,\ldots,2r$. Partition the lattice into $N$ fixed rectangular tiles. Assign each gate to one of its sites according to the architecture. A \emph{box} contains the gates assigned to one tile in one slab.

Two distinct boxes are adjacent if they contain consecutive gates on a wire, skipping idle layers. Site coverage ensures their slab indices differ by at most one. Our tilings have degree at most $\Delta=3^{D+1}$, and each box touches at most $W$ distinct sites, counting both ends of each gate. We specify $H,W$ in Sec.~\ref{app:sharp}.

Delete the boxes of slab zero in a fixed order. Here deleting a box means
replacing every gate in it by complete depolarization on its support, while
keeping all single-site noise. Since every site participates in slab zero, after
the last deletion we have a replacement channel $\cE_\omega$.

Let $\Psi^{(s)}$ be the circuit after $s$ deletions. We write
\[
 \Psi-\cE_\omega
 =\sum_{s=1}^N\big(\Psi^{(s-1)}-\Psi^{(s)}\big).
\]
Fix a summand and let $v$ be the box deleted in this step. Denote by $G_u$ and
$D_u$ the tensor products of the gates in box $u$ and their depolarizing
replacements, respectively. We form these products before contracting the wires,
so gates in different boxes may interleave. Box $v$ carries $G_v-D_v$ and
previously deleted boxes carry $D_u$. At each remaining box we expand
\begin{equation}
 G_u=D_u+(G_u-D_u).
 \label{eq:expand}
\end{equation}
We call a box \emph{active} if it carries $G_u-D_u$ and denote by $A$ the set of
active boxes. In particular $v\in A$. Expanding each gate in $G_u$ as
$\cD_g+(\cU_g-\cD_g)$, the all-depolarizing term cancels against $D_u$.
Thus every active box contains a nonempty set of \emph{active gates}, each carrying
$\cU_g-\cD_g$.

A path assigns a product basis label from Eq.~\eqref{eq:p} to each gate input
and output. The map $\cD_g$ only transmits the all-identity label, whereas
$\cU_g-\cD_g$ requires a nonidentity label on both its input and its output.
By Eq.~\eqref{eq:transfer}, noise can turn identity into a traceless label,
while trace preservation forbids the reverse. In every nonzero path we can
therefore follow a nonidentity label from any active gate to the output, switching
wires at gates if needed. Since every wire meets a gate in every slab, the active
component containing $v$ reaches every later slab.

\subsubsection{Choosing the time window}
\noindent\begin{minipage}{.48\linewidth}
The cost of converting a second-moment bound to a diamond-norm bound grows
exponentially in the number of wires we cut. We choose two cuts so that the
component containing $v$ touches few wires there relative to its size
(Fig.~\ref{fig:cuts}).

Let $I_j$ contain the boxes in slabs $-j,\ldots,j$ and $C_j$ be the component
of $v$ in $A\cap I_j$. Write $M_j=|C_j|$ and let $k_j$ count its boxes in
slabs $\pm j$.
\end{minipage}\hfill
\begin{minipage}{.49\linewidth}\centering
\begin{tikzpicture}[x=0.39cm,y=0.315cm,>=Stealth,font=\footnotesize]
\draw[-{Stealth[length=2mm]},black!75] (-.7,.1)--(-.7,9.95) node[above]{time};
\fill[black!5] (0,0) rectangle (15,2);
\fill[black!5] (0,9) rectangle (15,11);
\fill[paperblue!9] (0,5) rectangle (15,6);
\foreach \x/\y in {5/2,5/3,6/3,7/3,4/4,5/4,7/4,8/4,5/5,6/5,7/5,8/5,9/5,6/6,7/6,8/6,9/6,6/7,7/7,8/7,9/7,8/8}
 \fill[paperteal!55] (\x,\y) rectangle +(1,1);
\fill[paperteal] (7,5) rectangle +(1,1);
\draw[step=1,thin,black!36] (0,0) grid (15,11);
\foreach \y in {2,9} \draw[links,thick,densely dashed] (-.12,\y)--(15.15,\y);
\foreach \x in {5.23,5.63} \draw[links,thick,->] (\x,1.3)--(\x,2.4);
\foreach \x in {8.23,8.63} \draw[links,thick,->] (\x,8.55)--(\x,9.7);
\node[white] at (7.5,5.5) {$v$};
\node[paperteal!70!black] at (11.4,6.6) {$C_j$};
\draw[->,paperteal!70!black] (10.85,6.6)--(9.7,6.55);
\node[links,anchor=west] at (9.1,9.74) {$Y$};
\node[links,anchor=east] at (4.8,1.1) {$X$};
\node[anchor=west] at (15.22,8.5) {slab $j$};
\node[anchor=west] at (15.22,5.5) {slab $0$};
\node[anchor=west] at (15.22,2.5) {slab $-j$};
\draw[<->,black!60] (0,-.55)--(15,-.55) node[midway,fill=white]{space};
\end{tikzpicture}
\par\smallskip\footnotesize\refstepcounter{figure}\label{fig:cuts}\textsc{Fig.~\thefigure.}
The dashed cuts intersect the component $C_j$ on the input wires $X$ and output wires $Y$.
\end{minipage}
\par\medskip\noindent
Choose an integer $r$ with
\begin{equation}
 r\ge \zeta\log(4N),\qquad \zeta=2+2W\log q .
 \label{eq:window}
\end{equation}
Stop at the first $j\in\{r,\ldots,2r\}$ with $k_j\le M_j/\zeta$. A pair $(j,C)$ is \emph{attainable} if some allowed $A$ stops at $j$ with $C_j=C$, irrespective of the gate values.

\begin{lemma}[Choice of the time window]\label{lem:stop}
Every nonzero term stops and its component $C=C_j$ meets slab $j$. For any attainable $(j,C)$, summing all terms stopping there, including zero terms, gives $G_u-D_u$ on $C$, depolarization on its external neighbors in $I_j$ and on previously deleted boxes, and the original gates elsewhere.
\end{lemma}
\begin{proof}
Fix a nonzero term. The forward path from $v$ remains in $C_i$ up to its first
visit to slab $i$, so $M_i\ge i+1$. Also $C_{i-1}\subseteq C_i$, and all $k_i$
boxes in the two outer slabs are new. If the test failed at every step, then
$M_i-M_{i-1}\ge k_i>M_i/\zeta$ for $r<i\le 2r$. Consequently,
\[
 \begin{aligned}
 M_{2r}
 &>(1-1/\zeta)^{-1}M_{2r-1}\\
 &\ge(1-1/\zeta)^{-r}M_r\\
 &\ge e^{r/\zeta}(r+1)>N(4r+1).
 \end{aligned}
\]
In the second line we iterated the growth bound. In the last line we used
$M_r\ge r+1$ and Eq.~\eqref{eq:window}. This exceeds the total number of boxes
in $\Psi$, so a stopping time exists.

We next show that we can sum the terms for a given $(j,C)$ without conditioning
on any gate. For $i\le j$, the component of $v$ in $C_j\cap I_i$ is precisely
$C_i$. Hence $C_j$ determines all earlier stopping tests. Fixing $C_j=C$ forces
the boxes in $C$ to be active and their external neighbors in $I_j$ to be inactive.
All choices outside these boxes and the earlier deletions are free. Summing them
restores the original gates by Eq.~\eqref{eq:expand}.
\end{proof}

\subsubsection{The map between the cuts}
On each wire move the noise before its first gate in $I_j$ to the preceding channel and the noise after its last gate to the following channel. This only interchanges operations on disjoint wires. Every internal connection carries $\cN^k$, with $k$ equal to the gap between gates for noise on all sites and one for noise on gate outputs. Thus $1\le k\le b$. Define
\begin{align*}
 X&=\{i:\text{the first gate on wire }i\text{ in the window belongs to } C\},\\
 Y&=\{i:\text{the last gate on wire }i\text{ in the window belongs to } C\}.
\end{align*}
Every wire meets a gate in each boundary slab. Thus, writing $M=|C|$,
\begin{equation}
 |X|+|Y|\le W k_j\le WM/\zeta .
 \label{eq:boundary}
\end{equation}
By Lemma~\ref{lem:stop}, each connection between $C$ and its complement inside
the window meets a depolarizing gate. Split every such gate into traces on its
inputs and maximally mixed preparations on its outputs. A wire entering $C$ then
carries a fresh maximally mixed state followed by the intervening noise. A wire
leaving $C$ ends in a trace, which absorbs the noise by trace preservation.

Up to permutations the window now factors as $\Lambda_C\otimes\Gamma_C$, where
$\Lambda_C$ maps $X$ to $Y$ and $\Gamma_C$ is a channel from $X^c$ to $Y^c$.
In particular, $\Lambda_C$ need not be a channel. Since
$\|\Gamma_C\|_\diamond=1$ and tensoring with the identity preserves the diamond
norm, $\|\Lambda_C\otimes\Gamma_C\|_\diamond\le\|\Lambda_C\|_\diamond$.
The channels before and after the cuts have diamond norm one as well.
Hence $\|\Lambda_C\|_\diamond$ bounds the norm of the entire sum grouped at
$(j,C)$, even for inputs entangled across the cut.

We can compute $\Lambda_C$ on the full lattice by deleting every box outside $C$
in the window, supplying the maximally mixed state on $X^c$ and tracing out $Y^c$.
This works because the additional deletions only change $\Gamma_C$.
Set $d_X\coloneqq q^{|X|}$ and $d_Y\coloneqq q^{|Y|}$. For product labels
$\mu,\beta$ on $X,Y$, respectively, define
\[
 R_{\beta\mu}=d_X^{-1}\tr[F_\beta\Lambda_C(F_\mu)] .
\]
This is the transfer coefficient of the entire window with $\mu,\beta$ extended by zeros on $X^c,Y^c$. The maximally mixed input supplies the remaining factor $q^{-|X^c|}$.

\begin{lemma}[Cost of the boundary]\label{lem:choi}
The component transfer matrix $R$ satisfies
\begin{equation}
 \E\|\Lambda_C\|_\diamond
 \le d_X\big(\E\normF R^2\big)^{1/2}.
 \label{eq:row}
\end{equation}
\end{lemma}
\begin{proof}
Since $\Lambda_C$ is a linear map, we use its \emph{unnormalized} Choi matrix,
with the input register first,
\[
 \widehat J_C=\sum_{i,j=1}^{d_X}\ket i\bra j\otimes\Lambda_C(\ket i\bra j)
 =d_X^{-1}\sum_\mu F_\mu^{\mathsf T}\otimes\Lambda_C(F_\mu).
\]
We first bound the diamond norm by the trace norm of this matrix. By singular
value decomposition, it suffices to consider inputs $\ket u\bra v$ with $u,v$
unit vectors. We can write $\ket u=(A\otimes I)\sum_i\ket i\ket i$ and
$\ket v=(B\otimes I)\sum_i\ket i\ket i$, where $\normF A=\normF B=1$. Hence
\[
 \|(\id\otimes\Lambda_C)(\ket u\bra v)\|_1
 =\|(A\otimes I)\widehat J_C(B^\dagger\otimes I)\|_1
 \le\|\widehat J_C\|_1,
\]
since $\|A\|_\infty,\|B\|_\infty\le1$. By orthogonality,
\[
 \normF{\widehat J_C}^2=d_X^{-1}\sum_\mu\normF{\Lambda_C(F_\mu)}^2
              =\frac{d_X}{d_Y}\sum_{\mu,\beta}|R_{\beta\mu}|^2 .
\]
Combining the two bounds gives
$\|\Lambda_C\|_\diamond\le\sqrt{d_Xd_Y}\normF{\widehat J_C}=d_X\normF R$.
Taking the expectation and applying Cauchy--Schwarz gives Eq.~\eqref{eq:row}.
\end{proof}

\subsubsection{From one component to the entire circuit}
There are $d_X^2d_Y^2$ transfer coefficients in Lemma~\ref{lem:choi}.
By Eq.~\eqref{eq:boundary} and $\zeta=2+2W\log q$ the cost of summing them
and passing to the diamond norm is at most
\[
 d_X^2d_Y=q^{2|X|+|Y|}\le \exp\big(2WM\log q/\zeta\big)\le e^M .
\]
We will absorb this factor into the decay in the component size $M$.
More precisely, for each stopped component meeting slab $j$, it suffices to show
\begin{equation}
 \E\|\Lambda_C\|_\diamond\le (4\Delta^2)^{-M}.
 \label{eq:price}
\end{equation}
Indeed, a walk starting at $v$ and traversing a spanning tree twice encodes the
component, so there are at most $\Delta^{2(M-1)}$ choices of size $M$.
By Lemma~\ref{lem:stop}, groups missing slab $j$ vanish. Otherwise the largest
slab index in $C$ determines $j$ and $M\ge j+1\ge r+1$. Summing over the groups
and the $N$ possible choices of $v$ gives
\begin{equation}
 \E\|\Psi-\cE_\omega\|_\diamond
 \le N\sum_{M\ge r+1}\Delta^{2(M-1)}(4\Delta^2)^{-M}
 \le N4^{-r} .
 \label{eq:sum}
\end{equation}

\inlinehead{Exponential decay in the number of layers.}
For $m\ge8H\zeta\log(4N)$ choose $r=\lceil m/(8H)\rceil$. Then Eq.~\eqref{eq:window} holds and $(4r+1)H\le m/2+5H\le m$ since $\zeta\ge2$ and $N\ge1$. The unused layers precede $\Psi$, so Eqs.~\eqref{eq:replace} and \eqref{eq:sum} give
\begin{equation}
 \E_S f(\last)\le N 4^{-r}
 \le N\exp\!\left(-\frac{m\log 4}{8H}\right)
 \qquad\text{for }m\ge8H\zeta\log(4N).
 \label{eq:late}
\end{equation}
In particular, Markov's inequality gives Eq.~\eqref{eq:reference} with
probability at least $1-\delta$ once
\begin{equation}
 m\ge 8H\left[\zeta\log(4N)+\log\frac1{\eps\delta}\right],
 \label{eq:windowdepth}
\end{equation}
since $\log 4>1$ and $\zeta\ge2$.

\subsection{Second moments on a connected region}\label{app:sharp}
To prove Eq.~\eqref{eq:price}, we first express the second moment of each
transfer coefficient as a sum of nonnegative weights. We then show that, under
edge coverage, noise on a connected region of order $1/p$ sites gives a constant
contraction in $b$ layers. Appendix~\ref{app:weak} will also use this local
estimate to analyze the sampling algorithm.

\subsubsection{The second moment of a gate}
We use the transfer matrix of Eq.~\eqref{eq:transfer} and the bound in Lemma~\ref{lem:noise}. For a gate of dimension $d=q$ or $q^2$, put $U_{ab}^{\mathrm{ad}}=d^{-1}\tr(F_aUF_bU^\dagger)$, with product labels for pairs. The identity label is fixed. On traceless labels,
\begin{equation}
 \E U^{\mathrm{ad}}_{ab}=0,\qquad
 \E U^{\mathrm{ad}}_{ab} U^{\mathrm{ad}}_{a'b'}
 =\frac{\delta_{aa'}\delta_{bb'}}{d^2-1}.
 \label{eq:twirl}
\end{equation}
This is Schur orthogonality for conjugation on traceless matrices. For the Pauli basis, see Eq.~(3.7) in the preprint of Harrow and Low~\cite{harrowlow} and Lemma~1 of Aharonov \emph{et al.}~\cite{aharonov}. The entries are real and every exact unitary $2$-design reproduces both Haar moments.

When we square $R_{\beta\mu}$, each term contains two paths. At a given gate the
cross term between $\cU_g-\cD_g$ and $\cD_g$ vanishes by the first moment.
When both copies carry $\cU_g-\cD_g$, the second moment in Eq.~\eqref{eq:twirl}
forces the two input labels to agree and the two output labels to agree.
The remaining weights are nonnegative. On an idle wire no random gate enforces
this agreement, so we compose all $k$ noise maps \emph{before} squaring.

Write $a_g,b_g$ for the output and input labels of gate $g$ and $d_g$ for its dimension. With $0$ the all-identity label, set
\[
 w_g(a,b)=\begin{cases}
 1 & a=b=0,\\
 (d_g^2-1)^{-1} & a\ne0,\ b\ne0,\\
 0 & \text{otherwise}.
 \end{cases}
\]
Let $A(\pi)$ consist of boxes containing a gate with $a_g\ne0$ in path $\pi$. Each internal wire $e=(g,h,i)$ connects successive gates $g,h$ at site $i$ through $k_e$ noise applications. Fixing the boundary labels to the zero extensions of $\mu,\beta$ gives
\begin{equation}
 \E |R_{\beta\mu}|^2
 =\sum_{\pi:\,A(\pi)=C}\ \prod_g w_g(a_g,b_g)
  \prod_{e=(g,h,i)}
  \left|\mathrm T^{(k_e)}_{b_{h,i},a_{g,i}}\right|^2 .
 \label{eq:path-sum}
\end{equation}
Each surviving path occurs once, since nonzero output labels specify the nonempty subset of gates in each active box.

\subsubsection{The two-dimensional space on each wire}

In Eq.~\eqref{eq:path-sum}, a gate treats every traceless label in the same way.
Indeed, its averaged squared transfer matrix fixes the identity label and equals
the all-ones matrix divided by $d^2-1$ on the other labels. We can therefore
compress each wire to the span of two orthonormal vectors, the identity label
$e_0$ and the normalized sum $e_1$ of the $s=q^2-1$ traceless labels.
In the ordered basis $00,01,10,11$, a two-site gate becomes the orthogonal projection
\begin{equation}
 P=\proj{00}+\proj{\chi},\qquad
 \chi=\frac{(0,1,1,\sqrt s)^{\mathsf T}}{\sqrt{q^2+1}},
 \qquad
 \operatorname{ran}P=\operatorname{span}\{v^{\otimes2},w^{\otimes2}\},
 \label{eq:P}
\end{equation}
where $v\coloneqq e_0$ and $w\coloneqq(e_0+\sqrt s\,e_1)/q$. In this basis a
single-site gate gives the identity. Depolarization selects the all-zero projection,
and a gate difference selects the remaining summand. All these matrices are
entrywise nonnegative. A fixed boundary label compresses to $e_0$ or $e_1/\sqrt s$,
so the boundary vectors for $R_{\beta\mu}$ have norm at most one.

In backward time the compressed entrywise square of the wire transfer in Eq.~\eqref{eq:transfer} is
\begin{equation}
 N_k=\begin{pmatrix}1&\beta_k\\0&\lambda_k\end{pmatrix}
     =D_{\lambda_k}+\beta_k J,\qquad
 D_z=\diag(1,z),\quad J=e_0 e_1^{\mathsf T},\quad
 \beta_k=\frac{\|\mathbf b_k\|_2^2}{\sqrt s}.
 \label{eq:N}
\end{equation}
The diagonal part suppresses occupied wires. In forward time the off-diagonal term
creates a traceless label with weight of order at most $p^2$. With
$K_q\coloneqq(q^2-1)(1+2q)$ as in Theorem~\ref{th:all}, we will use
\begin{equation}
 \lambda_k\le\lambda\coloneqq1-p/K_q,\qquad
 \beta_k\le Kp^2,\qquad K=4qb^2/\sqrt s .
 \label{eq:small}
\end{equation}
The first bound follows from Lemma~\ref{lem:noise} since $K_q\ge4$.
For the second, put $\tau=I/q$ and
telescope the displacement,
\[
 \|\cN^k(\tau)-\tau\|_1
 \le \sum_{j=0}^{k-1}\big\|\cN^j\big(\cN(\tau)-\tau\big)\big\|_1
 \le k\|\cN(\tau)-\tau\|_1\le 2kp .
\]
We used contractivity of trace distance and Eq.~\eqref{eq:bias}. Since
$\|\mathbf b_k\|_2^2=q\normF{\cN^k(\tau)-\tau}^2\le4qk^2p^2$ and $k\le b$,
this proves the bound on $\beta_k$.

\subsubsection{Contraction in a connected region}

A cycle consists of $b$ layers traversed backwards. First ignore wire transfers. On a nonempty connected region $A$, internal gates fix both $v^{\otimes A}$ and $w^{\otimes A}$. Let $\Pi_A$ project onto their span, acting as the identity elsewhere. The contraction on the orthogonal complement is uniform in $|A|$.

\begin{lemma}[Contraction on an occupied region]\label{lem:gap}
Let $T_0$ be a product of the pair projections in Eq.~\eqref{eq:P} whose edges form a connected graph on $A$. Then
\begin{equation}
 T_0^\dagger T_0\le \tfrac{16}{25} I+\tfrac9{25}\Pi_A \le \tfrac45 I+\tfrac15\Pi_A .
 \label{eq:gap}
\end{equation}
\end{lemma}
\begin{proof}
In the nonorthogonal tensor basis of words in $v,w$, $P$ obeys the two-copy update rule of Ref.~\cite{dalzell} [Eqs.~(B14)--(B16) of the preprint]. It fixes constant pairs and acts on mismatches by
\[
 P(v\otimes w)=P(w\otimes v)=\frac{q}{q^2+1}(v\otimes v+w\otimes w).
\]
Consider a nonconstant word. Until the first projection on a mismatched pair
it stays unchanged. Such a pair must occur since the edges connect $A$.
The sum of the absolute values of its coefficients then drops to
$2q/(q^2+1)\le4/5$ and cannot increase in the subsequent steps. This argument
applies both to $T_0$ and to the reversed product $T_0^\dagger$.

To pass from this coefficient bound in a nonorthogonal basis to an operator norm,
take the quotient by the span of the two constant words. In the remaining word
basis each product has maximum absolute column sum at most $4/5$. Hence their
composition has spectral radius at most $(4/5)^2$ on the quotient.
Since $T_0^\dagger T_0$ is self-adjoint and fixes both constant words, the
quotient has the same spectrum as its restriction to their orthogonal complement.
This proves Eq.~\eqref{eq:gap}. For a singleton $\Pi_A=I$ and the claim is immediate.
\end{proof}

\inlinehead{Collecting the gates.}
A configuration in the $e_0,e_1$ basis is \emph{occupied} on $A$ if at least
one site in $A$ carries $e_1$. Put $Q_A=I-\proj{v^{\otimes A}}$ and
$F_A=D_\lambda^{\otimes A}Q_A$. For a connected region $A$, consider a cycle
starting with $F_A$. Collect each pair projection meeting the current region
and add its other site. The resulting region $A'$ lies within distance $b$ of
$A$. The collected edges connect $A'$ since edge coverage supplies every
edge within $A$ and each new site is joined to the current region.

We need to apply this argument to several regions in the same cycle.
Let $K_0$ denote the product of the operations after the entrance factors
$F_{A_i}$. For now these operations are full pair projections, identities
and exceptional maps $J$ (or $J^{\mathsf T}$ in forward time). Below we
reduce to this case by increasing entries of nonnegative matrices.

Take connected regions $A_i$ whose enlargements $A_i'$ are disjoint, and
suppose no exceptional map acts on a growing region during the cycle.
Let $T_i$ be the product collected on $A_i'$. An uncollected operation acts
outside every region grown so far. We can thus commute it past all previously
collected operations. Preserving the relative order of the uncollected
operations gives $K_0=(\prod_i T_i)U$, where $U$ is a contraction acting
trivially on every $A_i$. Both constant words on $A_i'$ restrict to constant
words on $A_i$, so $\Pi_{A_i'}\le\Pi_{A_i}$ with identity extensions.
Applying Lemma~\ref{lem:gap} to each $T_i$ gives
\[
 K_0^\dagger K_0
 \le U^\dagger\left[\prod_i\left(\tfrac{16}{25} I+\tfrac9{25}\Pi_{A_i}\right)\right]U
 \le\prod_i\left(\tfrac{16}{25} I+\tfrac9{25}\Pi_{A_i}\right).
\]
The first inequality uses disjointness of the enlarged regions. For the second,
$U$ commutes with each $\Pi_{A_i}$ and satisfies $U^\dagger U\le I$.
This argument works in either time direction and for any subsequence of a cycle
containing all edges internal to each initial region. We will use the displayed
bound in Appendix~\ref{app:weak}. Here it suffices to replace each factor by
the larger operator $\tfrac45 I+\tfrac15\Pi_{A_i}$.

It remains to control the two directions that the gates preserve.
For $u\coloneqq|A|$, an orthonormal basis of the range of $\Pi_A$ on $A$ is
$v^{\otimes A}$ and
$\xi_A\coloneqq(w^{\otimes A}-q^{-u}v^{\otimes A})/\sqrt{1-q^{-2u}}$.
Since $F_Av^{\otimes A}=0$, we have
$\|\Pi_AF_A\|_\infty=\|F_A\Pi_A\|_\infty=\|F_A\xi_A\|_2$.
Consequently,
\begin{equation}
 \begin{aligned}
 \|K_0F_A\|_\infty^2
 &\le \tfrac45+\tfrac15\|\Pi_A F_A\|_\infty^2\\
 &=\tfrac45+\tfrac15\frac{(1+s\lambda^2)^u-1}{q^{2u}-1}\\
 &\le\tfrac45+\tfrac15 e^{-3pu/(4K_q)} .
 \end{aligned}
 \label{eq:bulk}
\end{equation}
In the first line we used the bound on $K_0^\dagger K_0$ and $\|F_A\|_\infty\le1$.
For the second we expanded $w^{\otimes A}$, omitted the all-zero term and used
$D_\lambda e_1=\lambda e_1$. The last line uses
$(x^u-1)/(y^u-1)\le(x/y)^u$ for $1\le x\le y$, $y>1$, together with
$s/q^2\ge3/4$ and $1-\lambda^2\ge p/K_q$. If $u\ge V$ and $pV\le1$, we obtain
\begin{equation}
 \|K_0F_A\|_\infty\le e^{-pV/(40K_q)} .
 \label{eq:region}
\end{equation}
Indeed $1-e^{-3x/4}\ge x/4$ on $[0,1]$. For disjoint enlargements as above, sandwich the product bound for $K_0^\dagger K_0$ between the $F_{A_i}$ to multiply the bounds in Eq.~\eqref{eq:region}.

\subsubsection{From occupied regions to the diamond norm}

\begin{proof}[Proof of Proposition~\ref{prop:edge}]
It remains to prove Eq.~\eqref{eq:price} for sufficiently small $p$.
We choose the volume scale $V$ and slab duration $H$ so that $pVH$ is a large
constant. This gives a constant contraction per slab in Eq.~\eqref{eq:region}.

\inlinehead{Tiling.}
Take an integer $A_0\ge8b$ so large that
\begin{equation}
 z=\frac{A_0}{320 b K_q 3^D}\ge 3+2\log(4\Delta^2),
 \qquad V=\min\{n,1/p\},\qquad H=\left\lceil\frac{A_0}{pV}\right\rceil .
 \label{eq:scales}
\end{equation}
Then $A_0\le pVH\le2A_0$. For $n\le1/p$ use one tile.
Otherwise $H=A_0$ and $V=1/p$. Denote the side lengths by $N_i$ and take the
smallest integer $\ell_{\rm tile}$ with $\prod_i\min\{N_i,\ell_{\rm tile}\}\ge V$.
Divide each axis into intervals of length $\ell_{\rm tile}$, merging any remainder
with the last interval and leaving shorter axes intact. By minimality, each tile
has volume between $V$ and $4^D V$. Indeed, increasing $\ell_{\rm tile}-1$ to
$\ell_{\rm tile}$ and merging the remainder each cost at most a factor two per axis.
Since $\ell_{\rm tile}\ge p^{-1/D}$, every interval on a subdivided axis has length
at least $16H$ for $p\le(16A_0)^{-D}$.

In either case $N\le n/V$ and the degree bound of Sec.~\ref{sec:cut} holds.
We can take $W=8^D V$ to allow gates extending one site beyond a tile.
Each box contains at most $4^D VH$ gates.

\inlinehead{Disjoint regions.}
Use the stopping rule of Sec.~\ref{sec:cut}. Fix a stopped component of size $M$
and boundary labels $\mu,\beta$. Discard the $k_j\le M/2$ boxes in the two
boundary slabs. In each remaining slab greedily choose boxes at pairwise
$\ell_\infty$ distance at least two in tile indices, using periodic distance
where appropriate. One choice excludes at most $3^D$ boxes, so we select at
least $(M-k_j)/3^D\ge M/(2\cdot3^D)$ boxes in total.

In the \emph{next} slab, enlarge each selected tile by $2H+1$ sites in every
direction, clipping or wrapping at the boundaries. The resulting connected
region has volume at least $V$ and stays occupied throughout that slab on
every contributing path. Indeed, some gate in the selected box has a
nonidentity output label. It starts at most one site outside the tile.
By trace preservation an occupied input to a wire cannot become the identity,
and a gate reached by this label has a nonidentity output by
Eq.~\eqref{eq:path-sum}. We can thus follow an occupied site for at most $2H$
layers to the end of the next slab, moving at most one step per layer. This
holds term by term in Eq.~\eqref{eq:N} since $J^{\mathsf T}e_1=0$ in forward
time. Enlarging by another $b$ sites contains the growing regions above.
The enlargements are disjoint within each slab since $2(2H+1+b)<16H$ on
subdivided axes.

In each target slab take $\lfloor H/(2b)\rfloor$ consecutive cycles of $b$ layers, leaving at least $b$ layers unused at both ends. At each backward entrance cut, site coverage gives an internal gate-to-gate connection on every wire. Place its transfer there. A connection spans at most $b$ consecutive cuts, so entrances spaced $b$ layers apart never use it twice. Place every remaining transfer anywhere on its connection, using identities elsewhere.

\inlinehead{Accounting for the displacement.}
Expand every internal wire as in Eq.~\eqref{eq:N} and let $E$ be the set of
connections on which we choose the exceptional term $\beta_k J$.
In forward time such a term creates a nonidentity input to the receiving gate,
so this gate belongs to an active box. Each gate has at most two inputs. Hence
there are at most $2\cdot4^D VHM\le4\cdot4^D A_0M/p$ eligible connections.
Their locations, the selected boxes and the positions of the transfers depend
only on $C$ and the architecture.

Fix $E$ and take out the factor $\prod_{e\in E}\beta_{k(e)}$. Each selected box
gives a region in the next slab and at least $H/(4b)$ cycles. Thus we obtain at
least $MH/(8b\,3^D)$ pairs of a region and a cycle. We discard a pair from the
contraction estimate if an exception occurs in the enlarged region during its
cycle, including the entrance cut. We assign a shared cut only to the cycle it
starts. By disjointness, each exception removes at most one pair.

For each remaining pair we insert $Q_A$ at the entrance. This leaves every
contributing path unchanged since the region is occupied. We can now drop the
activity constraints. The weights are nonnegative and each path occurs once,
since its active gates determine its active boxes. Summing both choices at each
gate restores the full averaged gate projection.

Finally, increase the diagonal transfers on $A$ at each retained entrance to
$D_\lambda$ and all other diagonal transfers to identities. This entrywise
upper bound gives precisely the entrance map $F_A$ followed by $K_0$.
We multiply the bounds in Eq.~\eqref{eq:region} within each cycle by disjointness
and across cycles by submultiplicativity. All other factors have norm at most one.

Thus the contribution of $E$ is at most
\[
 (Kp^2)^{|E|}
 \exp\left[-\frac{pV}{40K_q}
       \left(\frac{MH}{8b\,3^D}-|E|\right)\right]
 \le e^{-zM}\big(Kp^2e^{1/(40K_q)}\big)^{|E|}.
\]
There are $O(M/p)$ possible locations for exceptions, each with a weight of order $p^2$. Summing over all subsets of these locations yields
\begin{equation}
 \E |R_{\beta\mu}|^2
 \le e^{-zM}\big(1+Kp^2 e^{1/(40K_q)}\big)^{4\cdot4^D A_0M/p}
 \le e^{-(z-1)M},
 \label{eq:coeff}
\end{equation}
where we used $1+x\le e^x$ and required $4\cdot4^D A_0 K e^{1/(40K_q)}p\le1$.
Together with $p\le(16A_0)^{-D}$, this fixes a positive threshold $p_{\rm cut}$
depending only on $D,q,b$.

\inlinehead{Boundary cost.}
We can now sum over the boundary labels,
\[
 \begin{aligned}
 \E\|\Lambda_C\|_\diamond
 &\le d_X\left(\sum_{\beta,\mu}\E |R_{\beta\mu}|^2\right)^{1/2}\\
 &\le q^{2|X|+|Y|}e^{-(z-1)M/2}\\
 &\le e^{M-(z-1)M/2}\le(4\Delta^2)^{-M}.
 \end{aligned}
\]
The first line is Lemma~\ref{lem:choi}. In the second we used Eq.~\eqref{eq:coeff}
for each of the $d_X^2d_Y^2$ coefficients. The last line uses
$(2|X|+|Y|)\log q\le 2WM\log q/\zeta\le M$ and our choice of $z$.
This proves Eq.~\eqref{eq:price}.

It remains to substitute our parameters in Eq.~\eqref{eq:windowdepth}.
Since $N\le n/V$, $\zeta=O_{D,q}(V)$ and $H=O_{D,q,b}(1/(pV))$, we obtain
\[
 8H\left[\zeta\log(4N)+\log\frac1{\eps\delta}\right]
 =O_{D,q,b}\left(\frac{\log(4n/V)}p+\frac1{pV}\log\frac1{\eps\delta}\right).
\]
Taking $V=\min\{n,1/p\}$ gives Eq.~\eqref{eq:sharper}.
\end{proof}

\inlinehead{Dependence on accuracy.}
The factor $1/p$ multiplying $\log(1/\eps)$ is necessary for a bound uniform in $n$, even under edge coverage. Take two neighboring qudits with a gate on the pair in each layer and local depolarization of eigenvalue $\sqrt{1-p}$ on traceless operators. The smallest Hilbert--Schmidt singular value of the two-qudit noise is $1-p$, and unitary conjugations are isometries. For orthogonal pure inputs $\rho,\sigma$ and every gate choice,
\[
 \td(\last(\rho),\last(\sigma))
 \ge \frac1{\sqrt2}\normF{\last(\rho-\sigma)}
 \ge (1-p)^m ,
\]
where the first step uses $\|Z\|_1\ge\sqrt2\|Z\|_{\mathrm F}$ for traceless Hermitian $Z$. For $0<p\le1/2$, $-\log(1-p)\le2p$, so trace distance at most $\eps$ requires $m\ge\log(1/\eps)/(2p)$. The optimal joint dependence on $p$ and $n$ remains open.

\section{Classical sampling on higher-dimensional lattices}\label{app:weak}

On a chain, we computed each prefix probability by contracting the circuit along
the spatial direction. In higher dimensions we instead estimate the conditional
probability of the next outcome directly. The key observation is the factor $P'(y)$
in Eq.~\eqref{eq:kernels}. When we average the conditional error over the true
prefix, this factor cancels the denominator in $P_\Phi(yx)/P_\Phi(y)$.

We first expand the conditional probability over connected regions of the circuit
(Sec.~\ref{sec:boxes}). We then use a linear program to estimate the ratios in this
expansion (Sec.~\ref{sec:LP}). The argument combines ideas from polymer
expansions~\cite{nelson,bfp} and approximate counting~\cite{moitra}.
Cheng~\cite{chengpeps} also uses the probability of a measured prefix to control
normalization factors in random tensor networks.

The algorithm needs a bound on the mean square of each expansion coefficient,
given in Eq.~\eqref{eq:m}. We prove it by treating the input and measurement
boundaries in Sec.~\ref{sec:boundary} and the intervening layers in Sec.~\ref{sec:moment}.
We give the parameters and runtime for the square lattice in Sec.~\ref{sec:numbers}
and for fixed dimension $D$ in Sec.~\ref{sec:all}.

\subsection{An expansion over connected regions}\label{sec:boxes}
Partition space into rectangular tiles and time into consecutive slabs of lengths between $h$ and $h'$, with $b\le h\le h'\le 2h$. Each tile in each slab defines a \emph{box}, which we regard as a vertex in a set $V$. We can simulate a single site directly. Otherwise edge coverage ensures that every site participates in a gate in every slab.

\inlinehead{Deleting a vertex.}
We want an expansion around a product distribution whose one-site probabilities
we can compute easily. To this end we use a different deletion from
Appendix~\ref{app:refinement}. We keep every gate, including gates straddling two
tiles, and change only the input to a box and the noise on its wires.

Combine the noise between successive gates on each site into one
wire map $\mathcal N^k$, assigned to the tile of that site in the slab
of the receiving gate. Thus a wire crossing a slab boundary carries
its entire map on the receiving side of the cut. Include any initial idle noise in the product input to each site's first gate. The noise after its last gate is always part of the readout.

Deleting a vertex has two effects. At the slab entrance, reset its
tile to independent copies of $\tau=I/q$, discarding the previous
contents before applying the crossing wire maps. In the first slab,
instead replace the corresponding input factors, including their
initial idle noise, by $\tau$. In either case replace every wire map
assigned to the vertex, including those internal to the slab, by
\[
 \mathcal L_k(X)=\mathcal N^k(X)
 -\operatorname{Tr}(X)\big(\mathcal N^k(\tau)-\tau\big).
\]
This linear map preserves the trace, Hermiticity and $\tau$.
For qubits it is automatically a channel. Indeed, the spin flip
$\mathcal S(X)=Y X^{\mathsf T}Y$ negates the traceless Pauli
coordinates, so
$\mathcal L_k=(\mathcal N^k+\mathcal S\circ\mathcal N^k\circ\mathcal S)/2$.
If $\mathcal N^k$ has Kraus operators $K_a$, the conjugated map
has Kraus operators $Y\overline{K_a}Y$.

Let $P_H$ be the outcome weights when we retain precisely the boxes in $H\subseteq V$. For $q>2$ these weights may be signed, but they always sum to one. The two extremes are probability distributions. We have $P_V=P_\Phi$, while $\mu=P_\varnothing$ is a product distribution because deleting every box preserves $\tau^{\otimes n}$ until the final readout noise.

\inlinehead{The dependency graph.}
From the entrance tile of each vertex $v$ propagate a forward cone
within its slab, following idle sites and both outputs of every
reached gate. Write $B_v$ for the sites reached at the slab exit.
Form a graph $G$ on $V$. Within a slab join vertices whose exit sets intersect. Between successive slabs join two vertices if the earlier exit set intersects the later entrance tile. Cones sharing a gate in a slab share an exit
site. If tile intervals have length at least $2h'+2b+4$ or span the
axis, the degree is at most $3^{D+1}-1$. Indeed, each cone grows by
at most $h'$ lattice steps, so neighbors have equal or neighboring
indices in every coordinate, including time.

In the final slab let $O_v\coloneqq B_v$ and in all other slabs let
$O_v\coloneqq\varnothing$. Write $O(S)\coloneqq\bigcup_{v\in S}O_v$.
We assume $\mu_i(x)>0$ for every site and symbol, as verified below under
the hypotheses of Theorems~\ref{th:small} and~\ref{th:all}.

\inlinehead{Expanding around the product distribution.}
For a partial outcome $y$, define
\[
 F_H(y)\coloneqq\frac{P_H(y)}{\mu(y)},\qquad
 a_S(y)\coloneqq\sum_{J\subseteq S}(-1)^{|S|-|J|}F_J(y).
\]
By inclusion-exclusion $F_H(y)=\sum_{S\subseteq H}a_S(y)$ and
$a_\varnothing(y)=1$. Both $F_S$ and $a_S$ factor over the connected
components $C$ of the subgraph $G[S]$ induced by $S$,
\begin{equation}
 F_S(y)=\prod_C F_C(y),\qquad a_S(y)=\prod_C a_C(y).
 \label{eq:componentfactors}
\end{equation}

To see why, consider a cut between slabs. Deleted tiles discard all arriving correlations. A retained tile can
receive a disturbed wire only from a preceding cone adjacent to it.
Within the slab, sites outside the growing cones of retained vertices
carry independent copies of $\tau$, since all their wire maps are
unital and every retained bias acts within its own cone. Cones of
different components cannot meet at a gate. Induction over slabs thus
separates the component tensors, leaving the independent factor $\mu$
off $O(S)$. The argument uses only linear tensor identities.
Summing separately over subsets of each component proves the second
identity. Both $F_S$ and $a_S$ use only outcomes in $O(S)$ and gates
in the slab cones of $S$. Thus disjoint nonadjacent sets depend on independent data when we draw the gates and independently draw $y$ from $\mu$.

\inlinehead{The conditional probability of the next outcome.}
Let $\Delta\ge3$ bound the degree of $G$. Write $N[Q]$ for $Q$ together with
its neighbors and $N_H[Q]\coloneqq N[Q]\cap H$. Only vertices in
$V_i\coloneqq\{v:i\in O_v\}$ can directly affect the next site $i$.
Since their exit sets all contain $i$, these vertices form a clique of size at
most $\Delta+1$. Thus at most one component of $G[S]$ meets $V_i$.

For a prefix $y$ with $P_V(y)>0$, we obtain
\begin{equation}
 \begin{aligned}
 P_V(x\mid y)-\mu_i(x)
 &=\mu_i(x)\frac{F_V(yx)-F_V(y)}{F_V(y)}\\
 &=\sum_{\substack{G[Q]\ {\rm connected}\\ Q\cap V_i\ne\varnothing}}
 \underbrace{\mu_i(x)\big(a_Q(yx)-a_Q(y)\big)}_{\displaystyle c_Q}
 \frac{P_{V\setminus N[Q]}(y)}{P_V(y)} .
 \end{aligned}
 \label{eq:lp-root}
\end{equation}
In the first line we used $\mu(yx)=\mu(y)\mu_i(x)$. In the second line we
expanded both terms in the numerator. The sets missing $V_i$ cancel.
For each remaining set we fix the component $Q$ meeting $V_i$.
By Eq.~\eqref{eq:componentfactors}, the other components contribute a factor
$F_{V\setminus N[Q]}(y)$ after summation (Fig.~\ref{fig:delete}).
This gives the ratio in the second line.

\inlinehead{The cost of a selected vertex.}
Fix the input and output labels at every gate. A reset projects the
entrance labels onto the all-identity configuration. In the first
slab the entrance labels are those of the one-site inputs at their
first gates. The map $\mathcal L_k$ removes exactly the transitions
from identity to traceless labels. Thus the deleted vertex tensor
equals the original tensor on assignments with vacuum entrance and
no such transition on its assigned wires, and vanishes on all others.
Subtracting the deleted tensor retains precisely the latter assignments.
Gate averaging in the second moment matches the labels of both copies,
including both ends of each inter-gate wire. Thus every box in $S$ must either inherit a traceless label at its entrance or create one on a wire assigned to it. In the compressed description of Eq.~\eqref{eq:N}, creation corresponds to the exceptional term $\beta_k J$ in backward time. Since every wire belongs to just one box, distinct boxes cannot use the same creation.

\subsection{A quantitative sampling criterion}\label{sec:LP}
We now show that it suffices to compute $a_S$ for small sets $S$.
Fix a set of measured sites. For the coefficient bounds in this section,
we draw the gates and independently draw a string $y$ on these sites from the
product distribution $\mu$. We require, for every choice of measured sites,
\begin{equation}\label{eq:m}
 \|a_S\|_2\coloneqq\big(\E_{\Phi,\,y\sim\mu}|a_S(y)|^2\big)^{1/2}
 \le \eta^{|S|}\qquad(S\ne\varnothing).
\end{equation}
The algorithm itself draws the outcomes one at a time from the fitted conditional
probabilities. The distinction between the reference law $\mu$ and the true prefix
law $P_V$ will be important in the error analysis.

\inlinehead{Sampling criterion.}
We give a sufficient condition for estimating the next conditional probability
using $\exp(O_\Delta(\ell))$ coefficients with $|S|\le\ell$, where
$\ell=O(\log(2n/(\eps\delta)))$. The condition compares the decay $\eta$ in
Eq.~\eqref{eq:m} with three quantities. The first counts the possible connected
sets. The second, $\zeta$, bounds the absolute mass of the intermediate weights
and equals one for qubits. The third, $B$, controls the largest ratio used by
the algorithm on a typical prefix. We derive these bounds below and give the
resulting inequality in Eq.~\eqref{eq:finalLP}.

\inlinehead{Counting connected sets.}
For $j\ge3$, put $b_j\coloneqq(j-1)^{j-1}/(j-2)^{j-2}$. For a fixed vertex $v$,
\begin{equation}
 \sum_{\substack{Q\ni v\\G[Q]\ \mathrm{connected}}}w^{|Q|}
 \le u(1+u)
 \quad\text{if}\quad w\ge0,\quad u>0,\quad w(1+u)^{\Delta-1}\le u .
 \label{eq:rootcount}
\end{equation}
To see this, explore each set from $v$ by depth-first search with fixed neighbor
orders. The exploration tree, with the position of each child in the corresponding
neighbor list, determines the set. We obtain an upper bound by allowing every
tree with at most $\Delta$ slots at the root and $\Delta-1$ at every other vertex.
If the sum for a branch of height at most $j$ is at most $u$, then the next sum
is at most $w(1+u)^{\Delta-1}\le u$. Starting with a leaf of weight $w$ gives
the bound for every height. At the root we get $w(1+u)^\Delta\le u(1+u)$.
Taking $w=1/b_\Delta$ and $u=1/(\Delta-2)$ bounds the number of connected
sets of size $k$ containing $v$ by $O_\Delta(b_\Delta^k)$.

\inlinehead{The recursion.}
Fix a prefix $y$ with $P_V(y)>0$ and let $R_H\coloneqq P_H(y)/P_V(y)$.
The ratios $R_{V\setminus N[Q]}$ in Eq.~\eqref{eq:lp-root} are unknown.
Their coefficients $c_Q$, however, satisfy the same bound as $a_Q$. Indeed,
$a_Q(y)=\sum_{x'}\mu_i(x')a_Q(yx')$, so for each fixed $x$,
\[
 \|c_Q\|_2^2
 \le \mu_i(x)\,\E_{\Phi,\,yx'\sim\mu}|a_Q(yx')-a_Q(y)|^2
 \le \eta^{2|Q|}.
\]
In the first inequality we included all outcomes $x'$ in the nonnegative sum.
In the second we used that centering in $x'$ can only decrease the second moment.

We generate one equation for each term in Eq.~\eqref{eq:lp-root}.
Each equation is indexed by a set $H$ of remaining vertices and a subset
$A\subseteq H$ which we call the frontier. For a root term $Q_0$ we start
with $(H,A)=(V,N[Q_0])$. At any node we have
\begin{equation}
 R_H= R_{H\setminus A}+
 \sum_Q a_Q(y)\,R_{H\setminus(A\cup N_H[Q])},
 \label{eq:lp-rec}
\end{equation}
where the sum is over nonempty $Q\subseteq H$ each of whose components meets $A$.
Indeed, terms in the expansion of $F_H$ avoiding $A$ give the first summand.
In every other term, let $Q$ be the union of the components meeting $A$.
The remaining components avoid both $A$ and $N_H[Q]$, so summing over them
gives the indicated ratio.

For example, the first equation after choosing $Q_0$ has left-hand side
$R_V=1$ and first summand $R_{V\setminus N[Q_0]}$. Choosing a term $Q_1$
in its sum gives the next ratio $R_{V\setminus N[Q_0\cup Q_1]}$.
In general the child for $Q$ has vertex set $H\setminus A$ and frontier
$N_H[Q]\setminus A$. If this frontier is empty, the ratio already equals
$R_{H\setminus A}$ and the branch stops.

A path selects sets $Q_0,Q_1,\ldots$ and has cost $m\coloneqq\sum_j|Q_j|$.
Let $U_j\coloneqq\bigcup_{k=0}^jQ_k$ and $U_{-1}\coloneqq\varnothing$.
The two ratios passed to the child after selecting $Q_j$ are
\[
 \big(R_{V\setminus N[U_{j-1}]},R_{V\setminus N[U_j]}\big).
\]
Each component of $Q_j$ for $j>0$ meets the preceding frontier. Thus $U_j$
is connected and meets $V_i$. Moreover, by step $j+2$ all of $N[Q_j]$ has
been removed. Sets selected at steps of the same parity are therefore disjoint
and nonadjacent. Under the product law in Eq.~\eqref{eq:m}, the corresponding
coefficients are independent.

\inlinehead{Counting paths.}
We claim that a path is determined by the two sets
$\bigcup_{j\ {\rm even}}Q_j$ and $\bigcup_{j\ {\rm odd}}Q_j$.
To reconstruct it, take the connected components of each union separately.
By the preceding observation, these are exactly the components of the individual
steps. Join components of opposite parity when they overlap or are adjacent.
The root $Q_0$ is the unique even component meeting $V_i$, since the whole clique
is removed before step two. Each subsequent component touches one from the preceding
step, and no contact skips a step. Thus the distance from the root recovers the
step index of each component.

Write $U=\bigcup_jQ_j$. A vertex in $U$ can occur at an even step, an odd step,
or both, contributing $t$, $t$ or $t^2$ to the sum over labels. Since $U$ is
connected and meets $V_i$, Eq.~\eqref{eq:rootcount} gives
\begin{equation}\label{eq:path}
 \sum_{\rm paths} t^m
 \le \sum_{v\in V_i}\ \sum_{\substack{U\ni v\\G[U]\ \mathrm{connected}}}
             (2t+t^2)^{|U|}
 =O_\Delta(1)
 \quad\text{if}\quad t>0,\quad b_\Delta(2t+t^2)\le1 .
\end{equation}
The bound is uniform in the circuit size. Enumerating rooted trees of size at
most $\ell$ with these three vertex labels and rejecting invalid records takes
$\exp(O_\Delta(\ell))$ time.

\inlinehead{Signed intermediate laws.}
Take $\zeta=1$ for physical deletions. Otherwise take $\zeta>1$ such that
\begin{equation}\label{eq:signed}
  \zeta^{-1}+\sum_{Q\ni v,\ Q\ {\rm connected}}
       (\eta\zeta^\Delta)^{|Q|}<1
\end{equation}
uniformly in $v$. Then for every set of measured sites and every deletion set $D$,
\begin{equation}
 \E_\Phi\|P_{V\setminus D}\|_1\le\zeta^{|D|}.
 \label{eq:absmass}
\end{equation}
For physical deletions the left-hand side is one. Otherwise, fix the measured sites
and let $M_*$ be the maximum of $\zeta^{-|D|}\E_\Phi\|P_{V\setminus D}\|_1$
over $D$. Suppose a nonempty $D$ attains this maximum. Restore a vertex $v\in D$
and put $H=V\setminus(D\setminus\{v\})$. Expanding $F_H$ according to the
component containing $v$ gives
\[
 P_H(y)-P_{H\setminus\{v\}}(y)
 =\sum_{\substack{Q\subseteq H,\ Q\ni v\\G[Q]\ \mathrm{connected}}}
 a_Q(y)P_{H\setminus N[Q]}(y).
\]
The remaining weights have the independent factor $\mu$ on the outcomes in
$O(Q)$ and depend on gates disjoint from those used by $a_Q$.
Hence the expected absolute mass of each summand is bounded by
$\eta^{|Q|}\E_\Phi\|P_{H\setminus N[Q]}\|_1$ by Eq.~\eqref{eq:m}.
A spanning tree uses $|Q|-1$ edges inside $Q$, so
$|N[Q]|\le(\Delta-1)|Q|+2\le\Delta|Q|+1$.
Applying the triangle inequality and dividing by $\zeta^{|D|}$ yields
\[
 M_*\le M_*\left[\zeta^{-1}+
    \sum_{\substack{Q\ni v\\G[Q]\ \mathrm{connected}}}
       (\eta\zeta^\Delta)^{|Q|}\right]<M_*.
\]
Here restoring $v$ removes one deletion, and deleting $N[Q]$ then leaves at most
$|D|+\Delta|Q|$ deleted vertices. The strict inequality is Eq.~\eqref{eq:signed}.
It follows that the empty set attains the maximum, so $M_*=1$.

\inlinehead{A simultaneous bound on the ratios.}
A ratio can be large on a rare prefix. To bound all the variables of the linear
program at once, we seek constants $C,B\ge1$ independent of the circuit size
and the cutoff $\ell$ such that
\begin{equation}\label{eq:env}
  \E_{\Phi,\,y\sim P_V}\max_{U}|R_{V\setminus N[U]}|\le C B^\ell .
\end{equation}
The maximum is over connected sets of size at most $\ell$ meeting $V_i$ and over
the empty set. Here we draw the prefix from the \emph{true} law of the given circuit.
For any fixed $U$, this cancels the denominator,
\[
 \E_{\Phi,\,y\sim P_V}|R_{V\setminus N[U]}|
 =\E_\Phi\sum_{y:\,P_V(y)>0}|P_{V\setminus N[U]}(y)|
 \le\zeta^{|N[U]|}.
\]
The inequality follows from Eq.~\eqref{eq:absmass}. Summing the bound over $U$
using Eq.~\eqref{eq:rootcount} and $|N[U]|\le(\Delta+1)|U|$ gives
$B=b_\Delta\zeta^{\Delta+1}$.

\inlinehead{A sharper bound for physical deletions.}
For the explicit square-grid result we can use a smaller $B$ by grouping many
deletion sets together. Suppose the boxes form a $d$-dimensional grid including
time, with adjacent boxes differing by at most one step per coordinate.
For any positive integer $R$ we can take
\begin{equation}\label{eq:cover}
 B=b_{2d}^{d/R}\big(1+u(1+u)\big)^{d(R+2)^{d-1}},
 \qquad \eta(1+u)^{\Delta-1}\le u .
\end{equation}
First consider all deletion sets $D$ contained in a fixed set $W$. We use
\[
 F_{V\setminus D}=\sum_Q (-1)^{k(Q)}a_Q F_{V\setminus N[Q]},
\]
where $k(Q)$ is the number of components of $G[Q]$, all of which must meet $D$.
The sum includes $Q=\varnothing$. To verify the identity, expand the right-hand
side and fix an active set $S$. If $j$ of its components meet $D$, its coefficient
is $\sum_{r=0}^j(-1)^r\binom jr$, which is one if $S$ avoids $D$ and zero otherwise.

Take absolute values and allow every $Q$ whose components meet $W$. After dividing
by $F_V$ on its support and averaging over the true prefix, we find
\[
 \E_{\Phi,\,y\sim P_V}\max_{D\subseteq W}|R_{V\setminus D}|
 \le\sum_Q \E_\Phi\sum_y |a_Q(y)|P_{V\setminus N[Q]}(y)
 \le\sum_Q\eta^{|Q|}
 \le\big(1+u(1+u)\big)^{|W|}.
\]
The second inequality uses the independent product law on $O(Q)$,
Eq.~\eqref{eq:m} and positivity of $P_{V\setminus N[Q]}$.
For the last inequality we assign each component a distinct canonical root in
$W$ and apply Eq.~\eqref{eq:rootcount} independently at every possible root.

It remains to cover each $N[U]$ by one of a small number of sets $W$.
Lift a spanning tree of $U$ to the infinite grid, starting at a fixed lift of a
vertex of $V_i$. Replace each edge by at most $d$ unit steps. Partition the grid
into cubes of side $R$. Averaged over the $R^d$ shifts, a unit step crosses a cube
boundary with probability $1/R$. Thus for some shift the tree visits at most
$1+d\ell/R$ cubes, connected on the nearest-neighbor grid of cubes.

Enlarge each visited cube by one site on each side and project back to the original
grid, wrapping periodic axes and clipping open ones. The resulting union $W$
contains $N[U]$. Its size is at most $(R+2)^d+d\ell(R+2)^{d-1}$ since each cube
adjacent to an earlier one adds at most $R(R+2)^{d-1}$ sites.
Equation~\eqref{eq:rootcount} on the grid of cubes bounds the number of covers by
$O_{R,d,\Delta}(b_{2d}^{1+d\ell/R})$. Summing over the covers gives
Eq.~\eqref{eq:cover}.

\inlinehead{The linear program.}
Suppose the bounds above hold with constants satisfying
\begin{equation}\label{eq:finalLP}
 B\eta\zeta^{\Delta+1}<t,\qquad b_\Delta(2t+t^2)\le1 .
\end{equation}
Choose a rational $B'$ with $B<B'<t/(\eta\zeta^{\Delta+1})$.
We construct a tree of linear equations using Eqs.~\eqref{eq:lp-root}
and~\eqref{eq:lp-rec}. We omit each term whose inclusion would make the
cost of its path exceed $\ell$. Each retained equation has the form
\begin{equation}
 a=\alpha z+\sum_Q d_Q z_Q .
 \label{eq:node}
\end{equation}
At the root, $(a,z)=(P_V(x\mid y),1)$, $\alpha=\mu_i(x)$ and $d_Q=c_Q$.
At a descendant, $(a,z)=(R_H,R_{H\setminus A})$, $\alpha=1$ and $d_Q=a_Q(y)$.
The pair at the child corresponding to $Q$ is $(z,z_Q)$, so parent and child
share the variable $z$. If the child frontier is empty, we set $z_Q=z$.
Otherwise we introduce a new variable $z_Q$ for this child.

The exact ratios need not satisfy the truncated equations. For a node $u$,
write $e_u\coloneqq a-\alpha z-\sum_Q d_Q z_Q$ for its residual and $g_u$ for
the product of the absolute coefficients $|d_Q|$ along the path from the root to
$u$, with $g_{\rm root}=1$. We minimize the weighted loss $\sum_u g_u|e_u|$.
Fix the second root variable at one, constrain the first to $[0,1]$ and bound
every other variable in absolute value by $(B')^\ell$. Two linear inequalities
per node suffice to bound the absolute residual. We solve one linear program
per candidate symbol and normalize the vector of fitted root values. If they
all vanish we use the uniform distribution.

The algorithm constructs the same program even if $P_V(y)=0$. It only computes
the small-set coefficients. The ratios in the preceding description specify
the intended values of the variables and are used only in the analysis.

\inlinehead{Propagating the error to the root.}
By Eq.~\eqref{eq:env} and Markov's inequality, the probability that any true
ratio in the truncated tree exceeds the cap in absolute value is $O((B/B')^\ell)$.
On the complementary event the true values are feasible. Let $e_u$ and
$\widehat e_u$ be the residuals of the true and fitted values, respectively.
To compare the two assignments without dividing by a fitted variable, define
$D_u\coloneqq a\widehat z-\widehat a z$. Substituting Eq.~\eqref{eq:node}
with the residuals included gives
\[
 D_u=e_u\widehat z-\widehat e_u z+
 \sum_Q d_Q(z_Q\widehat z-\widehat z_Q z)
 =e_u\widehat z-\widehat e_u z-\sum_Q d_Q D_{uQ}.
\]
The term proportional to $\alpha$ cancels. The last equality holds because
the child pair is $(z,z_Q)$, with determinant zero for an empty frontier.
Since $z=\widehat z=1$ at the root, we obtain
\begin{equation}
 \begin{aligned}
 |P_V(x\mid y)-\widehat a_{\rm root}|
 &=|D_{\rm root}|\\
 &\le (B')^\ell\big(|e_{\rm root}|+|\widehat e_{\rm root}|\big)
       +\sum_Q |c_Q|\,|D_Q|\\
 &\le (B')^\ell\sum_u g_u\big(|e_u|+|\widehat e_u|\big)\\
 &\le 2(B')^\ell\sum_u g_u|e_u| .
 \end{aligned}
 \label{eq:lp-error}
\end{equation}
In the second line we used the cap on both assignments. In the third we
iterated the same inequality down the tree. The last line follows from
optimality of the fit since the true assignment is feasible.
\inlinehead{Averaging over the true prefix.}
At the true assignment the residuals come entirely from the omitted terms.
A path $\pi$ reaching its first omitted term contributes at most $g|R_H|$ to
the weighted loss, where $g$ includes the absolute coefficient of this last
term, $U$ is the union of the selected sets and $H=V\setminus N[U]$.
For this path of cost $m>\ell$, we have
\begin{equation}
 \begin{aligned}
 \E_{\Phi,\,y\sim P_V}\!\left[g\,|R_H|\right]
 &\le \E_\Phi\sum_y g\,|P_H(y)|\\
 &=\big(\E_{\Phi,\,y\sim\mu}g\big)\big(\E_\Phi\|P_H\|_1\big)\\
 &\le \eta^m\zeta^{(\Delta+1)m}.
 \end{aligned}
 \label{eq:lp-cancel}
\end{equation}
In the first line $P_V(y)$ cancels the denominator on its support and we extend
the sum to all prefixes. For the second line, $P_H$ has the independent factor
$\mu$ on the outcomes used by $g$ and depends on disjoint gates
(Sec.~\ref{sec:boxes}). To obtain the last line, write $g=g_{\rm even}g_{\rm odd}$
according to the parity of the steps. By Cauchy--Schwarz,
\[
 \E_{\Phi,\,y\sim\mu}g\le\|g_{\rm even}\|_2\,\|g_{\rm odd}\|_2
 \le\prod_j\eta^{|Q_j|}=\eta^m .
\]
Here we used independence within each parity, Eq.~\eqref{eq:m} and the analogous
bound for $c_{Q_0}$. Equation~\eqref{eq:absmass} gives the other factor since
$|N[U]|\le(\Delta+1)m$.

Set $\theta\coloneqq\eta\zeta^{\Delta+1}/t<1$. Summing Eq.~\eqref{eq:lp-cancel}
over omitted paths and using Eq.~\eqref{eq:path} gives
\[
 \E_{\Phi,\,y\sim P_V}\sum_u g_u|e_u|
 \le\sum_{\pi:\,m(\pi)>\ell}t^{m(\pi)}\theta^{m(\pi)}
 \le O_\Delta(1)\,\theta^\ell .
\]
On a prefix where a true ratio violates the cap we bound the error by one.
Otherwise we use Eq.~\eqref{eq:lp-error} for each symbol and normalize as in
Eq.~\eqref{eq:clip}. For the resulting conditional law $\widehat P$ we obtain
\[
 \E_{\Phi,\,y\sim P_V}\TV\big(P_V(\cdot\mid y),\widehat P(\cdot\mid y)\big)
 = O\!\left(\left(\frac{B}{B'}\right)^\ell+
 \left(\frac{B'\eta\zeta^{\Delta+1}}{t}\right)^\ell\right).
\]
Both bases are strictly below one. By Eq.~\eqref{eq:kernels}, the expected error
for the whole string is at most $n$ times this bound. Taking $\ell$ a sufficiently
large multiple of $\log(2n/(\eps\delta))$ and applying Markov's inequality gives
Eq.~\eqref{eq:sampling}. We account for finite precision in Sec.~\ref{sec:numbers}.

\Needspace{10\baselineskip}
\subsection{Input and measurement boundaries}\label{sec:boundary}
The coefficients in Eq.~\eqref{eq:m} can depend on both the product input and the measured prefix. We first bound the contributions from these two boundaries. Use $s=q^2-1$, $v=e_0$ and $w=(e_0+\sqrt{s}\,e_1)/q$ as in Eq.~\eqref{eq:P}. The pair projection sends a mismatch to $q(v\otimes v+w\otimes w)/(q^2+1)$.
\inlinehead{Input and measurement vectors.}
At the first gate, the incoming state includes any preceding noise on idle sites. A one-site state $\rho$ has squared traceless coordinates summing to $q\tr(\rho^2)-1\le q-1$. Its compressed vector of squared coefficients is therefore bounded entrywise by
\begin{equation}
 f=e_0+\frac{q-1}{\sqrt s}e_1=\frac{q}{q+1}(v+w),\qquad
 \langle v,f\rangle=\langle w,f\rangle=1 .
 \label{eq:f}
\end{equation}
At an observed site let $E_x\coloneqq(\cN^k)^\dagger(\proj x)$ include the
$1\le k\le b$ noise applications following its last gate.
Then $\mu_i(x)=\tr(E_x)/q>0$ under the hypotheses of Theorems~\ref{th:small}
and~\ref{th:all}. In $F_H$ we divide by this probability. Consequently the
readout coefficients are precisely the coordinates of the state
$E_x/\tr(E_x)$, whose vector of squared coefficients is also bounded by $f$.
An unobserved site contributes $v$.

Since $\|f\|_2>1$, taking a norm at each site would cost a factor exponential
in the volume. The next lemma shows that after logarithmically many cycles per
tile the cost is only exponential in the \emph{number of tiles}.
\begin{lemma}[Boundary estimate by random partitions]\label{lem:partboundary}
Let $\Lambda$ consist of $R$ connected components with $M$ sites in total.
Start in either time direction with a nonnegative vector bounded entrywise
by $f^{\otimes\Lambda}$, where $f=q(v+w)/(q+1)$. Apply $r$ cycles of
pair projections $P$, each covering every internal edge.
Replace crossing gates by identities on the inside. In addition to
identities, allow $j$ single-wire factors $J$ or $J^{\mathsf T}$ with
their scalar coefficients removed. The resulting vector $x$ satisfies
\[
 \|x\|_2^2\le
 \left(\frac{2q}{\sqrt{q^2-1}}\right)^{2j}
 2^R\big[1+(1-\eta_q)^{2r}\big]^{M-R},
 \qquad
 \eta_q=\frac{(q-1)^2}{q^2+1}\,
         \frac{1+q^{-4}}{(1+q^{-2})^2}\ge\frac{17}{125}.
\]
\end{lemma}

\begin{proof}
By entrywise nonnegativity in the orthonormal basis, it suffices to start at
$f^{\otimes\Lambda}$. We first consider $j=0$ and denote the product of pair
projections by $K$. Our goal is to represent $K f^{\otimes\Lambda}$ as an average
over partitions of the sites. Each block will cost at most a factor two in the
squared norm, so we will need to control the number of blocks that remain.

\inlinehead{A random partition.}
For $a\ge0$ put $h_a\coloneqq1+q^{-a}$ and for a set $A$ put
\[
 g_A=\frac{v^{\otimes A}+w^{\otimes A}}{h_{|A|}}.
\]
Thus $g_\varnothing=1$, $g_{\{i\}}=f$, and
$\langle v^{\otimes A},g_A\rangle=1$. Initially we have the partition into
singletons. We show that applying one pair projection to a product of the $g_A$
gives a convex combination of such products.

A projection within a block fixes the vector. Suppose the two sites $i,j$ lie
in distinct blocks $A,B$ of sizes $a,b'$. Put $c\coloneqq q/(q^2+1)$.
Expanding $g_A\otimes g_B$ gives four terms. The two constant words are fixed
and the two mismatches evolve by the rule in Lemma~\ref{lem:gap}.
Regrouping gives the following probabilities for the new blocks.
\[
\begin{array}{c|c}
\text{new blocks in place of }A,B & \text{probability}\\ \hline
 A\cup\{j\},\ B\setminus\{j\}
   & c\,h_{a+1}h_{b'-1}/(h_a h_{b'})\\
 A\setminus\{i\},\ B\cup\{i\}
   & c\,h_{a-1}h_{b'+1}/(h_a h_{b'})\\
 A\cup B
   &(1-2c)\,h_{a+b'}/(h_a h_{b'})
\end{array}
\]
Discard empty blocks. The probabilities sum to one since $P$ fixes the
vacuum. The number of blocks never increases. If $a,b'\ge2$, the last
probability is at least $\eta_q$, since $(1+uv)/[(1+u)(1+v)]$
is decreasing in each variable on $[0,1]^2$. If $a=1$, the only
update that could preserve the block count is the first. Its probability
is at most $c\le1-\eta_q$ when $b'\ge2$, since
$h_2/h_1\le h_{b'}/h_{b'-1}$ by log-convexity. If also $b'=1$,
every update merges the blocks. The case $b'=1$ alone is symmetric.
For $q=2$ one has $\eta_2=17/125$. For $q\ge3$, the bound
$\eta_q\ge(2/5)/(1+1/9)^2$ suffices for the uniform constant.

\inlinehead{Counting blocks after one cycle.}
Suppose a cycle starts with $k$ blocks. At least $k-R$ projections act on
distinct current blocks in every history. To see this, maintain an auxiliary
partition that initially equals the current one and only merges its blocks
when a gate joins them. It always coarsens the current partition. The internal
edges are covered and no block crosses components, so the auxiliary partition
ends with exactly $R$ blocks. Each of its $k-R$ mergers requires a projection
between distinct current blocks.

At such a projection, if the current count is $a$, then for any $y\ge1$
the conditional expectation of $y$ raised to the new count minus $R$ is at
most $y^{a-R}(1-\eta_q+\eta_q/y)$. Applying this bound for the first $k-R$
such projections and using that the count never increases gives, for the count
$k'$ at the end of the cycle,
\[
 \E[y^{k'-R}\mid \text{initial partition}]
 \le y^{k-R}(1-\eta_q+\eta_q/y)^{k-R}
 =\big[1+(1-\eta_q)(y-1)\big]^{k-R}.
\]
This only uses conditional probabilities.

To bound the squared norm, apply the partition description to $K^\dagger K$.
Both traversals cover all internal edges in every cycle. If $k_j$ is the number
of blocks after $j$ cycles, then $k_0=M$ and, for $r\ge1$,
\[
 \begin{aligned}
 \|K f^{\otimes\Lambda}\|_2^2
 &=\langle f^{\otimes\Lambda},K^\dagger K f^{\otimes\Lambda}\rangle\\
 &\le 2^R\,\E\,2^{k_{2r}-R}\\
 &\le 2^R\,\E\big[1+(1-\eta_q)\big]^{k_{2r-1}-R}\\
 &\le 2^R\big[1+(1-\eta_q)^{2r}\big]^{M-R}.
 \end{aligned}
\]
In the second line each final block contributes
$\langle f^{\otimes A},g_A\rangle=2/h_{|A|}\le2$. Next we used the one-cycle
bound at $y=2$. Iterating the update $y\mapsto1+(1-\eta_q)(y-1)$ gives
the last line. The same bound for $r=0$ follows directly from $k_0=M$.

\inlinehead{Including the exceptional factors.}
We now account for the $j$ occurrences of $J$ or $J^{\mathsf T}$.
In the nonorthogonal $v,w$ basis the pair update from labels $i,j$ to $k,l$
has coefficients
\[
 c\,{\bf1}_{k=l=i}+c\,{\bf1}_{k=l=j}
 +(1-2c){\bf1}_{i=j=k=l}.
\]
Identity wires impose equality, the two initial coefficients of $f$
are equal, and final inner products in the squared norm are
$q^{-1}+(1-q^{-1}){\bf1}_{i=j}$. Expand these sums. Every term is a
nonnegative constant times a count of labelings subject only to equalities.
Since $e_1=(qw-v)/\sqrt{q^2-1}$, the absolute value of each matrix
entry of $J$ or $J^{\mathsf T}$ in this basis is at most
$q/\sqrt{q^2-1}$. Replacing an identity by an exception thus costs at most
this factor and the deletion of one equality, which at most doubles
the count. There are $2j$ replacements in the squared norm.
\end{proof}

\subsection{Second moments of the box coefficients}\label{sec:moment}

To prove Eq.~\eqref{eq:m}, recall that each selected box either inherits a
traceless label at its entrance or creates one on an internal wire assigned to it.
A creation costs a factor proportional to the squared displacement. In a box
without a creation, we can follow an inherited label through the slab and use the
contraction of Sec.~\ref{app:sharp}. We first specify how much contraction we need
in one cycle.

Use a rectangular tiling with an even number of intervals or one interval per axis.
Assume each interval has length at least $2h'+2b+4$ or spans its axis. Write
$V_-$ and $V_+$ for the minimum and maximum tile volumes.
Reserve $r_0$ cycles of $b$ layers at each outer boundary.
Within each slab choose $r$ consecutive full cycles outside these end regions,
leaving at least $b$ layers of padding on either side of the selected run.
We allow unused layers. Assume every reference symbol has positive probability.

\inlinehead{One occupied cycle.}
By Eq.~\eqref{eq:N}, the compressed transfer along a wire of length $k$ in
backward time is
\[
 N_k=D_{\lambda_k}+\beta_kJ,\qquad
 \lambda_k=\|B^k\|_{\mathrm F}^2/s,\quad
 \beta_k=\|\mathbf b_k\|_2^2/\sqrt{s}.
\]
Choose $\max_{1\le k\le b}\lambda_k\le\lambda<1$. On a connected region $A$ of
$u$ sites let $Q_A=I-\proj{v^{\otimes u}}$ and $F_A=D_\lambda^{\otimes u}Q_A$
as in Sec.~\ref{app:sharp}. Write $\chi_A=Q_Aw^{\otimes u}/\|Q_Aw^{\otimes u}\|_2$
for the normalized direction left after removing the all-identity term.
A permissible contraction exponent $a>0$ satisfies
\begin{equation}\label{eq:a}
 F_A\left(\tfrac{16}{25}I+\tfrac9{25}|\chi_A\rangle\langle\chi_A|\right)F_A
 \ \le\ e^{-2a} I\qquad(u\ge V_-).
\end{equation}
For instance one can take
\[
 a=-\tfrac12\log\left(\tfrac{16}{25}+\tfrac9{25}
                    \exp[-(1-q^{-2})(1-\lambda^2)V_-]\right).
\]
Indeed $\|F_A\chi_A\|^2=((1+s\lambda^2)^u-1)/(q^{2u}-1)$.

To see why Eq.~\eqref{eq:a} suffices, collect the projections meeting the
growing region as in Sec.~\ref{app:sharp}. Edge coverage makes the collected graph
connected. Its two constant words restrict to constant words on $A$, so the
projection onto their span is bounded above by $\Pi_A$ tensored with the identity.
Use the first inequality in Lemma~\ref{lem:gap} and apply $F_A$ on both sides.
This removes the all-identity term and leaves the operator in Eq.~\eqref{eq:a}.
Thus one cycle contracts the norm by a factor at most $e^{-a}$. The bounds
multiply for disjoint growing regions, even if the vector does not factorize.

\inlinehead{Positioning the wire maps.}
At the entrance of each selected cycle in backward time, put the transfer of
the wire straddling that cut at each site. Such a wire has a gate at each end
by the padding. Entrances spaced $b$ layers apart use distinct wires since
successive gates at a site are at most $b$ layers apart. We assign a shared
cut only to the cycle that starts there in backward time. Place each remaining
transfer immediately before its receiving gate in forward time. This only
moves a map past idle layers on the same site.

\inlinehead{Sufficient condition for Eq.~\eqref{eq:m}.}
For each inter-gate wire $w$ let $d_w=2q/\sqrt s$ if its transfer lies in an
outer boundary segment and $d_w=e^a$ otherwise. We will use $d_w$ to bound
the extra cost of an exception on that wire. Define
\begin{align}
 X&=\max_{v_*}\sum_{w\ {\rm assigned\ to}\ v_*}d_w\beta_{k(w)},&
 Y&=3^D V_+(108/125)^{2r_0},\nonumber\\
 M&=2e^Y\left[(e^X-1)+e^{-ra/2^D}\right]. \label{eq:test}
\end{align}
\noindent
Then Eq.~\eqref{eq:m} holds with $\eta=\sqrt M$. The term $e^X-1$ accounts for
creating at least one traceless label in a box and $e^{-ra/2^D}$ for propagating
an inherited label. The factor $2e^Y$ accounts for the two outer boundaries.
In particular, we can use the actual wire lengths of the schedule to evaluate
the sufficient condition in Eq.~\eqref{eq:finalLP}.

\begin{proof}
Fix $S$, let $m=|S|$ and fix a partial outcome $y$. By the independent
second moments of the gates, $\E_\Phi|a_S(y)|^2$ is a nonnegative sum over
paired paths. As in Sec.~\ref{sec:boxes}, all active gates lie in the forward
cones of $S$. We therefore retain the spatial tiles of $S$ and those at distance
at most one from them in each tile coordinate. The union has at most $m$
connected components and at most $3^D V_+ m$ sites.

Outside this union only the identity label contributes. At a crossing gate, fixing
the exterior label to the identity on the input and output reduces the matrix
in Eq.~\eqref{eq:P} to $\diag(1,1/(q^2+1))$ on the inside. We may upper bound
this matrix entrywise by the identity once we have imposed the occupation
conditions below.

\inlinehead{Selecting disjoint regions.}
Fix the set $E$ of exceptional wires and remove their scalar factors
$\beta_k$. Let $j$ be the number of selected vertices with at least one
exception assigned to them. The other $m-j$ vertices each have a
nonzero entrance label. A nonzero label can be followed forward throughout
its slab. A gate with nonzero input has nonzero output, a diagonal wire
cannot change the label type, and $J^{\mathsf T}e_1=0$ excludes a
nonzero input at a creation. Thus the enlarged entrance tile (enlarged by
$h'$ sites in every direction) is occupied at every selected cut of the slab.
The same reasoning starts at the input of the first gate on initially idle
sites.

Within each slab choose the largest coordinate parity class of these tiles,
i.e., fix the parity of the tile index on every axis. This keeps at least
$(m-j)/2^D$ boxes in total. The enlargements by $h'+b$ are disjoint within each
slab, including across periodic seams since the number of intervals on each
subdivided axis is even.

We thus have at least $r(m-j)/2^D$ pairs of a region and a cycle. Skip the pairs
with an exception on the entrance cut in the region or in its growing cone during
the cycle. An exception can spoil at most one pair. For every remaining pair,
insert the occupation projection $Q_A$ at the entrance. We can now drop the
other label restrictions, replace crossing gates by identities and increase
all diagonal transfers to identities except on the selected entrance regions,
where we use $D_\lambda$. These changes can only increase the nonnegative sum.

\inlinehead{Combining the two boundaries and the interior.}
Consider one outer segment with $j_0$ exceptional transfers. After removing their
scalar factors, Lemma~\ref{lem:partboundary} bounds the squared norm of the
boundary vector by
\[
 \left(\frac{2q}{\sqrt s}\right)^{2j_0}
 2^m\big[1+(108/125)^{2r_0}\big]^{3^D V_+ m}
 \le \left(\frac{2q}{\sqrt s}\right)^{2j_0}(2e^Y)^m .
\]
We used $\eta_q\ge17/125$ and $1+x\le e^x$. By Cauchy--Schwarz, the contraction
is bounded by the product of the two boundary norms and the operator norm of the
interior. Each retained pair gives a factor $e^{-a}$ by Eq.~\eqref{eq:a}.
An interior exception can cost at most one such contraction, hence a factor $e^a$.
All other unscaled factors have norm at most one. Restoring the scalar factors,
the contribution of $E$ is at most
\[
 (2e^Y)^m e^{-ra(m-j)/2^D}\prod_{w\in E}d_w\beta_{k(w)} .
\]

Let $\mathcal W_v$ be the set of wires assigned to box $v$. Each exception must
belong to a box in $S$. For each such box the empty set of exceptions contributes
$e^{-ra/2^D}$, while we sum the weights of all nonempty subsets of $\mathcal W_v$.
Consequently,
\[
 \begin{aligned}
 \E_\Phi|a_S(y)|^2
 &\le (2e^Y)^m\prod_{v\in S}\left[
     e^{-ra/2^D}+\prod_{w\in\mathcal W_v}(1+d_w\beta_{k(w)})-1\right]\\
 &\le (2e^Y)^m\left[e^{-ra/2^D}+e^X-1\right]^m=M^m .
 \end{aligned}
\]
The second line follows from the definition of $X$. Averaging over $y\sim\mu$
proves Eq.~\eqref{eq:m} with $\eta=\sqrt M$.
\end{proof}

\Needspace{20\baselineskip}
\subsection{An explicit bound for qubits on a square lattice}\label{sec:numbers}
\begin{theorem}[Explicit two-dimensional bound]\label{th:small}
Consider qubits on an open or periodic rectangular grid in two dimensions.
Fix a product input and local measurement bases before drawing the gates.
Suppose the gates act on nearest neighbors or single sites and every edge is
used at least once in every four consecutive layers. Let $p>0$ and let
$\mathbf b$ be the displacement in Eq.~\eqref{eq:p}.
\begin{center}
\normalfont\renewcommand{\arraystretch}{1.25}\begin{tabular}{@{}lcc@{}}
\toprule
Noise schedule & $p_{\rm cap}$ & Sufficient condition on $\|\mathbf b\|_2$\\
\midrule
After each gate on its outputs & $\tfrac43\cdot10^{-9}$ & $\le 10^{-9}$\\
After each layer on every site, including idles & $\tfrac13\cdot10^{-9}$ & $\le 2.5\cdot10^{-10}$\\
\bottomrule
\end{tabular}
\end{center}
Let $\theta\coloneqq\min\{p,p_{\rm cap}\}$ using the row for the chosen noise
schedule. Assume that either $p\le p_{\rm cap}$ or the displacement satisfies
the bound in that row. For $L\ge220\log(2/\theta)$ a classical algorithm achieves
Eq.~\eqref{eq:sampling}. After one pass through the circuit, the cost is
$(2n/(\eps\delta))^{O(\theta^{-2/3})}$.
\end{theorem}

For amplitude damping, $\|\mathbf b\|_2=\gamma$ and $p=(4\gamma-\gamma^2)/3$. Thus the last column gives the two weak-noise rows on page~\pageref{thm:weak}. If every site participates in every layer, the two schedules coincide.

\begin{proof}[Proof of Theorem~\ref{th:small}]
We verify the sampling criterion in Eq.~\eqref{eq:finalLP} with $\Delta=26$
and $\eta=0.00165$. By Eq.~\eqref{eq:test}, we need to make both the cost of
creating a traceless label and that of propagating an existing label small.

\inlinehead{Bounding the displacement.}
Let $t_0\coloneqq\|\mathbf b\|_2$ and let $a_0$ be the largest eigenvalue of
the normalized Choi state $\omega$ of $\cN$. The argument in Eq.~\eqref{eq:bias}
gives $t_0=\|\cN(I/2)-I/2\|_1\le 2(1-a_0)$. For $a_0\ge1/2$ we have
\[
 1-\tfrac34p+\tfrac14t_0^2
 =\tr\omega^2
 \le a_0^2+(1-a_0)^2\le (1-t_0/2)^2+(t_0/2)^2 .
\]
The equality follows from the expansion in Lemma~\ref{lem:noise}.
The first inequality bounds the sum of squares of the remaining eigenvalues
by the square of their sum. The second uses $a_0\le1-t_0/2$ and monotonicity of
$x^2+(1-x)^2$ for $x\ge1/2$. For $a_0<1/2$ the same final bound follows from
$\tr\omega^2\le a_0$.

Thus $3p\ge4t_0-t_0^2\ge3t_0$ since $t_0\le1$. If $p\le p_{\rm cap}$, we get
$t_0\le3p/(4-p)\le0.751p$. If $p>p_{\rm cap}$, the table gives
$t_0\le0.75p_{\rm cap}$. Hence $t_0\le0.751\theta$ in both cases.

Choose a positive rational $P_*$ with $P_*\le\theta\le1.001P_*$,
by refining a certified interval for $p$. Below, $P_*$ is a scale parameter
and $P$ continues to denote the pair projection. Contractivity of trace
distance on the Bloch ball gives $\|B\|_{\rm op}\le1$, so for $1\le k\le4$,
\[
 \lambda_k\le1-p\le1-P_*,\qquad
 \beta_k\le k^2t_0^2/\sqrt3\le0.327\,k^2P_*^2 .
\]
The product reference symbols have probability at least $(1-4t_0)/2>1/4$.

\inlinehead{Choosing the scales.}
We choose a target tile area $W$ and a slab duration $h$ with $P_*Wh=450$.
This makes the contraction exponent large while keeping the total weight of
creations of order $P_*$. Put $z=\lceil\log(2/P_*)\rceil\ge22$. The depth
assumption implies $L\ge200z$ since
$\log(2/\theta)\ge\log(2/P_*)-\log(1.001)>z-1.001$.

Apply Theorem~\ref{thm:main} and keep the last
$T=\min\{L,\lceil C P_*^{-1}\log(2n/(\eps\delta))\rceil\}$ layers.
Choose the absolute constant $C$ large enough that $T\ge200z$ and the expected
truncation error is at most $\eps\delta/4$. We keep the original input when
$T=L$ and otherwise start the suffix on the all-zero state.
In both cases the input is a product state independent of the retained gates.
Set
\[
 u=\left\lfloor(100/P_*)^{1/3}\right\rfloor,\quad
 m_t=\lceil T/u\rceil,\quad h=\lfloor T/m_t\rfloor,\quad h'=h+1,\quad
 W=450/(P_* h).
\]
We use $m_t$ slabs whose lengths differ by at most one. We have $u\ge190z$.
For $z=22$ this follows from $u\ge4217$, and for $z\ge23$ we use
$u\ge\lfloor(50e^{z-1})^{1/3}\rfloor$. With multiple slabs the shortest length
is at least $\lfloor u/2\rfloor$, so $h\ge95z$. With one slab $h=T\ge200z$.

For $n<W$ use direct contraction. Otherwise take the least
integer $H$ such that $\prod_i\min(N_i,H)\ge W$, with $N_i$ the two side
lengths. On each axis take the largest even number of intervals not
exceeding $N_i/H$, or one if this gives zero, and balance their lengths.
Since $H\ge\sqrt W\ge\sqrt{4.5}\,h$ we have $H\ge2h'+2b+4$. Every
interval has length between $H$ and $2H$ unless it spans a shorter side.
Minimality gives $W\le V_-\le V_+\le4(H/(H-1))^2 W\le4.01W$.

Take $r_0=5z$ cycles at each outer boundary.
For multiple slabs set $r=\lfloor h/4\rfloor-4-r_0$. For a single slab subtract
a further $r_0$, since it meets both boundaries. This leaves the required padding
and gives $r\ge0.77h/4$ in either case. The boundary contribution satisfies
\[
 Y\le9\cdot4.01\,W(108/125)^{10z}
 \le\frac{9\cdot4.01\cdot450}{190z}\left[e(108/125)^{10}\right]^z<0.01.
\]
We used $1/P_*\le e^z/2$, $h\ge95z$ and $z\ge22$.

In the algorithm we can round the logarithm defining $z$ upwards by at most
$10^{-3}$ before taking the ceiling. The bounds above still hold with
$z-1.001$ replaced by $z-1.002$ in the depth comparison and $e^{z-1}$ by
$e^{z-1.001}$ in the lower bound on $u$. For $T$ we round the upper endpoint
of a certified interval as in Sec.~\ref{sec:sampling}.

\inlinehead{A sharper occupied-cycle estimate.}
Choose $\lambda=1-P_*$ and $a=0.73P_*W$ in Eq.~\eqref{eq:a}.
We use the concentration of the number of occupied sites in $\chi_A$ to
improve the general bound following that equation. Let $U=|A|\ge W$.
Under the squared coordinates of $\chi_A$, the number of occupied sites
has the binomial distribution with parameters $U$ and $3/4$, conditioned
to be positive. Indeed, each factor $w$ has squared coordinates $1/4,3/4$
and $Q_A$ removes the all-zero word.

Split $\chi_A$ into its light and heavy parts at weight $0.735U$. By Hoeffding's
inequality the squared norm of the light part is at most
$2\exp[-2(0.75-0.735)^2U]=2e^{-0.00045U}$. Dropping it changes the operator
in Eq.~\eqref{eq:a} by at most $3\sqrt2 e^{-0.000225U}$ in norm, by expanding
the rank-one term and using $\|F_A\|_\infty\le1$.
The resulting operator is block diagonal. Its light block has norm at most
$16/25=0.64$. Its heavy block has norm at most
$\lambda^{2\cdot0.735U}\le e^{-1.47P_*W}$.

To check the margin, write $x=P_*W=450/h\le0.216$. Then $e^{-1.47x}>0.64$
and $e^{-1.46x}-e^{-1.47x}\ge0.01x e^{-1.47x}>0.007x$.
This exceeds the discarded term since $U\ge W\ge4.5h^2$, $h\ge2090$ and
$x\ge450/\sqrt U$. Thus Eq.~\eqref{eq:a} holds and the exponent in
Eq.~\eqref{eq:test} satisfies
\[
 \frac{ra}{4}\ge\frac{0.77\cdot0.73\,P_*Wh}{16}
 =\frac{0.77\cdot0.73\cdot450}{16}>15.809 .
\]

\inlinehead{The cost of creations.}
Interior weights satisfy $e^a\le1.25$ and outer weights are at most
$4/\sqrt3<2.31$. Write $j_0=r_0$ for multiple slabs and $j_0=2r_0$ for a
single slab. At any one site, the runs of noise assigned to a slab have total
length at most $h+5$, including the run crossing its entrance. Those with an
outer weight have total length at most $4(j_0+6)$. Indeed, a run has length
at most four, the outer cycles occupy at most $4j_0$ layers, and we place
transfers away from selected cuts just before the receiving gate. The additional
$24$ layers allow for the end runs and padding. Hence
\[
 \frac{1.25(h+5)+1.06\cdot4(j_0+6)}h<1.52 ,
\]
where $1.06=2.31-1.25$. For noise on gate outputs alone each internal wire
has $k=1$. For noise on all sites, $k^2\le4k$, which multiplies this bound
by at most four. The smaller cap in the second row of the table compensates
for this factor. Since $V_+\le4.01W$ and $P_*Wh=450$, both cases give
\[
 X\le 1.52\cdot4.01\cdot450\cdot0.327\cdot\tfrac43\cdot10^{-9}
 <1.196\cdot10^{-6}.
\]
By Eq.~\eqref{eq:test},
\[
 M\le 2e^{0.01}\big(e^{1.196\cdot10^{-6}}-1+e^{-15.809}\big)
 <2.692\cdot10^{-6}<(0.00165)^2 .
\]

\inlinehead{Checking the sampling criterion.}
Take $\eta=0.00165$, $\Delta=26$, $d=3$, $R=8$ and $u_{\rm tree}=0.00174$
in Eq.~\eqref{eq:cover}. We have $\eta(1+u_{\rm tree})^{25}<0.001724<u_{\rm tree}$
and $B<4.31$. The spin-flip identity gives $\zeta=1$, so we can take $B'=4.31$.
For $t=0.0073$ both conditions in Eq.~\eqref{eq:finalLP} hold since
$b_{26}(2t+t^2)<0.977$ and $B'\eta<0.00712<t$.

\inlinehead{Cost of evaluating the coefficients.}
For each set of size at most $\ell$, inclusion-exclusion requires at most
$2^\ell$ contractions inside the union of its cones. Outside this union the
product reference factors cancel. By Eq.~\eqref{eq:path} we need only
$\exp(O(\ell))$ such coefficients per symbol. We distinguish two cases.

If $m_t\ge2$, then $h\ge\lfloor u/2\rfloor$ and $W=O(P_*^{-2/3})$.
Contracting in time order keeps $O(\ell W)$ sites at each cut.
If $m_t=1$, the tile area can be larger. We instead sweep along a longest
spatial axis. This axis has length at least $H$ and each enlarged tile has
area $O(W)$ and length at least $H\ge\sqrt W$ in this direction.
A slice thus contains $O(\ell\sqrt W)$ sites. Since $T=h\le u$, the space-time
cut has size $O(\ell h\sqrt W)=O(\ell P_*^{-2/3})$.

For $n<W$ we contract the entire circuit directly. With several slabs we
contract in time order. With one slab the shortest cross section has at most
$\sqrt n<\sqrt W$ sites. Both estimates hold with $\ell=1$.
A periodic seam changes only a constant factor.

\inlinehead{Finite precision.}
Each contraction has $\exp(O(nT))$ terms with $O(nT)$ bounded factors, and the
reference denominator is at least $4^{-n}$. As in Sec.~\ref{sec:sampling},
we round the local entries to $d_0$ fractional bits and contract the resulting
rational network exactly. For sufficiently large $d_0$ the rounded denominator
is at least $4^{-n}/2$. Telescoping the products and summing the $2^\ell$ terms
bounds each coefficient error by $2^{-d_0}\exp(O(nT+\ell))$.

Write $\mathcal L$ and $\widehat{\mathcal L}$ for the exact and rounded weighted
losses on the same bounded domain of variables. Each loss has $\exp(O(\ell))$
terms with at most $\ell$ path factors and variables bounded by $(B')^\ell$.
Telescoping once more gives
\[
 \sup_z|\mathcal L(z)-\widehat{\mathcal L}(z)|
 \le 2^{-d_0}\exp\!\big(O((nT+\ell+1)^2)\big).
\]
Here $z$ denotes the full assignment of variables. If the right-hand side is
at most $\xi$, an optimizer of the rounded problem has exact loss within $2\xi$
of the optimum. Indeed, for exact and rounded optimizers $z_*,\widehat z$,
\[
 \mathcal L(\widehat z)
 \le\widehat{\mathcal L}(\widehat z)+\xi
 \le\widehat{\mathcal L}(z_*)+\xi
 \le\mathcal L(z_*)+2\xi .
\]
On prefixes satisfying the cap, Eq.~\eqref{eq:lp-error} therefore adds at most
$2(B')^\ell\xi$ per symbol to the conditional error bound.
Choose $2nq(B')^\ell\xi\le\eps\delta/8$ and round the cumulative probabilities
to a dyadic mesh of width at most $\eps\delta/(8nq)$. This requires only polynomial
bit length. The rational linear programs have $\exp(O(\ell))$ variables and
constraints and can be solved in time polynomial in their bit size.
For direct contraction we use Eq.~\eqref{eq:clip} with the same rounding budget.

\inlinehead{Total error and runtime.}
Take $\ell$ a sufficiently large multiple of $\log(2n/(\eps\delta))$.
Let $P'$ denote the exact law of the retained circuit. By the triangle inequality,
\[
 \E_\Phi\TV(P_\Phi,Q_\Phi)
 \le\E_\Phi\TV(P_\Phi,P')+\E_\Phi\TV(P',Q_\Phi)
 \le\frac{\eps\delta}{4}+
    \left(\frac{\eps\delta}{2}+\frac{\eps\delta}{4}\right)=\eps\delta .
\]
The three contributions come from discarding the earlier layers, truncating the
recursion and using finite precision, respectively. Markov's inequality gives
Eq.~\eqref{eq:sampling}. With $P_*\le\theta\le1.001P_*$, the cost after reading
the circuit is $(2n/(\eps\delta))^{O(\theta^{-2/3})}$.
\end{proof}

\subsection{Weak noise in any fixed dimension}\label{sec:all}

We first explain the exponent in Eq.~\eqref{eq:weaktime}. To suppress inherited
labels we choose a tile volume $W$ and a slab duration $h$ with $pWh$ of constant
order. A cone can grow by one site per layer in each direction, so the tile
length on each subdivided axis must be at least of order $h$. Taking $W$ of
order $h^D$ gives $h$ of order $p^{-1/(D+1)}$ and $W$ of order $p^{-D/(D+1)}$.
For a circuit shorter than one such slab we sweep along a spatial axis.

\begin{theorem}[Explicit constants in fixed dimension]\label{th:all}
Use the model of Theorem~\ref{thm:weak} in dimension $D\ge2$
with $q\ge2$, edge coverage time $b$ and either noise schedule.
Define $s=q^2-1$, $p=1-\|B\|_{\rm F}^2/s>0$ and
\[
 K_q=s(1+2q),\qquad A=10^4 b K_q(D+1)4^D,\qquad
 p_0=A^{-2(D+1)},\qquad \theta=\min\{p,p_0\}.
\]
Suppose $p\le p_0$ or $\|\mathcal N(I/q)-I/q\|_1\le 2p_0$.
If $L\ge8A\log(2/\theta)$, a classical algorithm achieves Eq.~\eqref{eq:sampling}.
After one pass through the circuit the cost is
$(2n/(\eps\delta))^{O_{D,q,b}(\theta^{-D/(D+1)})}$.
\end{theorem}

\begin{proof}
\inlinehead{Choosing the target second moment.}
Put $d_*\coloneqq3^{D+1}$, $\Delta=d_*-1$ and $\eta=1/(100d_*^2)$.
We first verify that this $\eta$ suffices for the linear program, even when
the intermediate weights are signed. Set $\zeta=1+2\eta$ and $u=1.1\eta$.
Then $\zeta^{d_*}<1.01$ and
\[
 \eta\zeta^\Delta(1+u)^{\Delta-1}
 \le\eta\exp(3.1d_*\eta)<u .
\]
Thus Eq.~\eqref{eq:rootcount} bounds the sum in Eq.~\eqref{eq:signed} by
$u(1+u)<1-\zeta^{-1}$. For $B=b_\Delta\zeta^{d_*}$ and $t=1/(8d_*)$,
Eq.~\eqref{eq:finalLP} follows from
\[
 B\eta\zeta^{d_*}<3d_* (1.01)^2\eta<t,\qquad
 b_\Delta(2t+t^2)<3d_*(2t+t^2)<1 ,
\]
where $b_\Delta\le e(\Delta-1)<3d_*$.

\inlinehead{Choosing the scales.}
Take a certified scale $P_*\le\theta\le2P_*$ and put
$z=\lceil\log(2/P_*)\rceil$. By Eq.~\eqref{eq:bias} and the hypothesis,
$\|\cN(I/q)-I/q\|_1\le2\theta$, also when $p>p_0$. Lemma~\ref{lem:noise}
and the same telescoping argument as in Eq.~\eqref{eq:small} give
\[
 \lambda_k\le1-P_*/K_q,\qquad
 \beta_k\le16q b^2 P_*^2/\sqrt{s},\qquad
 \mu_i(x)\ge1/q-2b\theta\ge1/(2q).
\]
As in Sec.~\ref{sec:numbers}, we apply Eq.~\eqref{eq:fixedpair} and retain
$T=\min\{L,\lceil C_{D,q,b}P_*^{-1}\log(2n/(\eps\delta))\rceil\}$ layers.
We choose the constant so that $T\ge4Az$ and the expected truncation error
is at most $\eps\delta/4$.

Use balanced slabs with cap $u=\lfloor P_*^{-1/(D+1)}\rfloor$,
number $\lceil T/u\rceil$, minimum length $h$ and maximum length at most
$h+1$. We have $u\ge4Az$. Indeed at $P_*=p_0$ this follows from
$A\ge 4(2+2(D+1)\log A)+1$, and the ratio of
$P_*^{-1/(D+1)}$ to $1+\log(2/P_*)$ increases as $P_*$ decreases
in this range. Thus $h\ge Az$. The same bounds hold if the logarithm is
rounded upwards by at most $10^{-3}$. Set $W=A/(P_* h)$.
For $n\ge W$, choose the least integer $H$ such that $\prod_i\min(N_i,H)\ge W$
and balance the intervals as in Sec.~\ref{sec:numbers}, with an even number
of intervals or one per axis. Since $h\le P_*^{-1/(D+1)}$, we have
$H\ge W^{1/D}\ge A^{1/D}h\ge4h$. Thus the separation condition of
Sec.~\ref{sec:moment} holds and $W\le V_-\le V_+\le4^D W$.
Taking $r_0=10z$ and $r=\lfloor h/b\rfloor-2r_0-4$ leaves $r\ge h/(2b)$.

\inlinehead{Checking the second moment.}
Put $\lambda=1-P_*/K_q$. In the choice of $a$ after Eq.~\eqref{eq:a} we can
replace $V_-$ by $W$ since this only decreases $a$.
Let $x=(1-q^{-2})(1-\lambda^2)W\le 2A/(hK_q)\le1$. Then
\[
 a=-\tfrac12\log\!\left(1-\tfrac9{25}(1-e^{-x})\right)
 \ge \tfrac9{50}(1-e^{-x})\ge\tfrac9{100}x
 \ge \frac{P_*W}{20K_q}.
\]
We used $-\log(1-y)\ge y$, $1-e^{-x}\ge x/2$ and $1-q^{-2}\ge3/4$.
Consequently,
\[
 \frac{ra}{2^D}\ge\frac{A}{40 bK_q2^D}=250(D+1)2^D,\qquad
 X\le100\,4^D b^2 A P_*,\qquad
 Y\le12^D W (108/125)^{20z}.
\]
For $X$ we counted at most $(h+1)V_+$ wires per box, each with
$d_w\le2q/\sqrt{s}$ since $e^a\le5/4$. Using $4^D b^2\le A^2$ and
$P_*\le A^{-2(D+1)}$ gives $X\le100A^{3-2(D+1)}\le\eta^2/16$.
Also, $W\le1/P_*\le e^z/2$ and $z\ge2(D+1)\log A$, so
$Y\le12^D e^{-1.9z}/2<0.01$.
Since $e^X-1\le2X$ and $e^{-ra/2^D}\le\eta^2/16$, Eq.~\eqref{eq:test}
gives $M<\eta^2$.

\inlinehead{Runtime.}
With multiple slabs, contracting in time order uses
$O_D(\ell W)=O_D(\ell A P_*^{-D/(D+1)})$ sites at a cut.
With one slab, sweeping a longest spatial axis gives a cut of size
$O_D(\ell h W^{1-1/D})=O_D(\ell A^{1-1/D}P_*^{-D/(D+1)})$.
Both estimates include direct contraction when $n<W$, as in
Sec.~\ref{sec:numbers}. The precision argument there used only bounded local
entries, a positive lower bound on the reference probabilities and a bounded
feasible domain. Hence it also applies to the signed intermediate weights.
Taking $\ell=O_{D,q,b}(\log(2n/(\eps\delta)))$ proves the claimed runtime.
\end{proof}

For $p\le p_0$ this proves Theorem~\ref{thm:weak} with $C_0=8A$ and $\log(1/p_0)=O(D^2+D\log(bq))$.

\section{Lower bounds on the retained depth}\label{sec:lower}
In Theorem~\ref{thm:necessity} we vary either the input at fixed gates or the
hidden gates at a known input. In both cases we detect an exponentially small
local signal by measuring many sites with disjoint backward light cones, as in
the product-state argument of Kastoryano, Reeb and Wolf~\cite{cutoff}, Lemma~8.

\subsection{Distinguishing two fixed inputs}

If $B=0$, a full layer erases the input. For $B\ne0$, one product measurement
suffices to distinguish two product inputs for logarithmically many full layers.

The backward light cone of site $i$ consists of the gates and sites that can
influence it. Let $\chi_t$ bound the number of outputs whose cones intersect
that of $i$, including $i$ itself, over any interval of at most $t$ layers.
We use $\chi_t=4^t$ for arbitrary connectivity and $\chi_t=\min\{4^t,(4t+1)^D\}$
on a $D$-dimensional nearest-neighbor lattice.

\begin{theorem}[Distinguishability by a product measurement]\label{thm:lower}
Suppose every site participates in a gate in every layer and $B\ne0$. Let $\rho^{(x)}=\proj{x}^{\otimes n}$ for two orthogonal basis states $x=0,1$, and put $a=\normF B^2/(q^4-1)$. There is a single-qudit basis depending only on $\cN$ such that measuring $\last(\rho^{(x)})$ in this basis at every site gives distributions $P_{x,S}$ satisfying, for $1\le m\le L$,
\begin{equation}
 \E_S\big[1-\TV(P_{0,S},P_{1,S})\big]
 \le \exp\left(-\frac{n a^m}{2(q+1)\chi_m}\right).
 \label{eq:lower}
\end{equation}
In particular, for fixed noise and any $0<c'<1/\log(4/a)$ (or $0<c'<1/\log(1/a)$ on the lattice), the trace distance between the two output states tends to one in probability for $m\le c'\log n$.
\end{theorem}

With noise on all sites, a single idle layer can change the conclusion. Measuring in the $Z$ basis and preparing the corresponding $X$ eigenstate gives $B\ne0$, yet $\cN^2$ prepares the maximally mixed state. A full layer followed by an idle layer therefore erases the input in two steps despite site coverage with $b=2$.

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
Let $\Delta\mathbf w_i$ denote the difference of the two coordinate vectors at
site $i$. Initially $\|\Delta\mathbf w_i\|_2^2=2q$. We first bound how much of
this difference survives a single gate. Condition on the preceding layers and
let $\Delta\sigma$ be the difference of the reduced states on the support of
the gate, of dimension $d\in\{q,q^2\}$. After the gate and the noise we have
\begin{equation}
 \E_{\mathrm{gate}}\|\Delta\mathbf w'_i\|_2^2
 =\normF B^2\,\frac{d\,\tr[(\Delta\sigma)^2]}{d^2-1}
 \ge a\|\Delta\mathbf w_i\|_2^2 .
 \label{eq:local}
\end{equation}
For the equality, Eq.~\eqref{eq:twirl} gives the covariance
$d\,\tr[(\Delta\sigma)^2]I_s/(d^2-1)$ just before the noise, and the translation
$\mathbf b$ cancels in the difference. For the inequality, the squared coordinates
in $d\,\tr[(\Delta\sigma)^2]$ include those supported only on $i$, and $d\le q^2$.

\inlinehead{Choosing the measurement.}
Let $\Pi$ project onto the traceless matrices diagonal in the measurement basis.
This replaces $B$ by $\Pi B$ at the final gate in Eq.~\eqref{eq:local}. The Haar
average of $\Pi$ is $(q-1)I_s/s$ by unitary invariance and $\tr\Pi=q-1$.
Hence we can fix one basis for all sites such that
\begin{equation}
 h=\frac{\normF{\Pi B}^2}{\normF B^2}\ge\frac1{q+1}.
 \label{eq:basis}
\end{equation}
Let $D_i$ denote the total variation distance between the two outcome laws at
site $i$ and write $\Delta\mathbf w_i^{(t)}$ for the difference after $t$ layers.
For the difference $x$ of the two probability vectors we have
$\|x\|_2^2=\|\Pi\Delta\mathbf w_i^{(m)}\|_2^2/q$. Its positive and negative
parts have equal mass, so $\|x\|_1^2\ge2\|x\|_2^2$. Thus
\[
 \begin{aligned}
 \E_S D_i^2
 &\ge\frac1{2q}\E_S\|\Pi\Delta\mathbf w_i^{(m)}\|_2^2\\
 &\ge\frac{ha}{2q}\E_S\|\Delta\mathbf w_i^{(m-1)}\|_2^2\\
 &\ge\frac{ha^m}{2q}\|\Delta\mathbf w_i^{(0)}\|_2^2=h a^m .
 \end{aligned}
\]
In the second line we applied Eq.~\eqref{eq:local} to the last gate with
$B$ replaced by $\Pi B$. In the third we iterated the unprojected bound for
the preceding $m-1$ layers and used $\|\Delta\mathbf w_i^{(0)}\|_2^2=2q$.
\inlinehead{Combining independent sites.}
Greedily choose outputs with disjoint backward light cones. Intersecting cones
share an input site. Each cone contains at most $2^m$ inputs, each influencing
at most $2^m$ outputs. One choice thus excludes at most $4^m$ outputs, including
itself. On a lattice the excluded sites are within distance $2m$ and hence
number at most $(4m+1)^D$. We obtain a set $\mathcal I$ of size at least $n/\chi_m$.

For fixed gates, each product input induces a product law on $\mathcal I$.
Over the random gates, the $D_i$ for $i\in\mathcal I$ are independent since
they depend on disjoint gates.

The classical affinity $F(P,Q)=\sum_x\sqrt{P(x)Q(x)}$ is multiplicative on product laws and satisfies
\begin{equation}
 1-\TV(P,Q)\le F(P,Q)\le\sqrt{1-\TV(P,Q)^2}\le1-\tfrac12\TV(P,Q)^2 .
 \label{eq:aff}
\end{equation}
The first inequality follows by summing pointwise minima. The second follows by
applying Cauchy--Schwarz to the sum and difference of the square roots.
Writing $P^{\mathcal I}$ for the marginal on $\mathcal I$, we obtain
\[
 \begin{aligned}
 \E_S[1-\TV(P_{0,S},P_{1,S})]
 &\le \E_S F(P^{\mathcal I}_{0,S},P^{\mathcal I}_{1,S})\\
 &\le \E_S\prod_{i\in\mathcal I}(1-D_i^2/2)\\
 &=\prod_{i\in\mathcal I}(1-\E_S D_i^2/2)
 \le \exp\big(-|\mathcal I|h a^m/2\big).
 \end{aligned}
\]
In the first line we used monotonicity of total variation under marginalization.
In the second we used the product structure at fixed gates and Eq.~\eqref{eq:aff}.
The last line uses independence over the gates and the bound on $\E_S D_i^2$.

Since $|\mathcal I|\ge n/\chi_m$ and $h\ge1/(q+1)$, this proves Eq.~\eqref{eq:lower}.
For $m\le c'\log n$ in the stated range, the exponent tends to $-\infty$.
Markov's inequality and monotonicity of trace distance under measurement give
part~(i) of Theorem~\ref{thm:necessity}. At $m=0$ the two inputs remain orthogonal,
so their trace distance is exactly one.
\end{proof}

\subsection{Predicting the output for a known input}
Even for a known input, a hidden layer can rotate the bias created by non-unital
noise. We quantify the resulting uncertainty when every layer covers all sites.

\begin{proposition}[Prediction from the final layers]\label{prop:predict}
Suppose $\mathbf b\ne0$, $B\ne0$, $L\ge m+2$ and every site participates in every layer. Fix an input independently of the gates. Measure all sites in a fixed common basis with $h=\normF{\Pi B}^2/\normF B^2>0$. Let $Q_S$ be any distribution determined by the input, the architecture and the gates in the last $m$ layers alone. Then
\begin{equation}
 \E_\Phi[1-\TV(P_\Phi,Q_S)]
 \le \exp\left(-\frac{n h\|\mathbf b\|_2^2 a^{m+1}}{4q \chi_{m+1}}\right).
 \label{eq:predict}
\end{equation}
\end{proposition}
\begin{proof}
Let $V$ denote the layer immediately before $S$. We first average over the gates
preceding $V$. Writing $\overline P_{S,V}\coloneqq\E[P_\Phi\mid S,V]$, we have
\[
 \E_\Phi[1-\TV(P_\Phi,Q_S)]
 \le \E_{S,V}[1-\TV(\overline P_{S,V},Q_S)]
\]
by convexity of total variation, since $Q_S$ is fixed given $S$. The layer
preceding $V$ covers all sites. Averaging its independent unitary $1$-designs
and applying the noise gives the product input $\cN(I/q)^{\otimes n}$ to $V$,
even if the original input was entangled.

\inlinehead{The variance at one site.}
Let $p_i=p_i(S,V)$ denote the marginal of $\overline P_{S,V}$ at site $i$.
We claim that
\begin{equation}
 v_i\coloneqq\E_{S,V}\|p_i-\E_V p_i\|_2^2
 \ge \frac{h a^{m+1}}{q}\|\mathbf b\|_2^2 .
 \label{eq:predict-variance}
\end{equation}
Here $\E_V$ averages over $V$ at fixed $S$. To see this, subtract the mean
state immediately after the unitaries of $V$ and propagate the difference
through the remaining noise and gates. By linearity this gives $p_i-\E_V p_i$
after measurement. On the support of the gate $U$ acting on $i$ in $V$, the
difference is $U(\sigma-I/d)U^\dagger$, where $\sigma$ is the reduced input
to $U$. The coordinates on $i$ alone give
$d\,\tr[(\sigma-I/d)^2]\ge\|\mathbf b\|_2^2$.
Equation~\eqref{eq:local} thus gives a mean squared length of at least
$a\|\mathbf b\|_2^2$ after the noise in $V$. Applying the same bound for the
$m$ subsequent layers gives Eq.~\eqref{eq:predict-variance}, since projecting
at the last gate contributes $h$ and converting coordinates to probabilities
contributes $1/q$. For $m=0$ we project at $V$ itself.

\inlinehead{Allowing correlations in the prediction.}
Choose $|\mathcal I|\ge n/\chi_{m+1}$ sites with disjoint backward light cones
through $V$ and $S$. For fixed $S,V$, the product input to $V$ gives
$\overline P_{S,V}^{\mathcal I}=\bigotimes_{i\in\mathcal I}p_i$.
No such factorization is assumed for $Q_S$. Taking square roots entrywise,
we find
\[
 \begin{aligned}
 \E_V[1-\TV(\overline P_{S,V},Q_S)]
 &\le \E_V F(\overline P_{S,V}^{\mathcal I},Q_S^{\mathcal I})\\
 &=\left\langle\bigotimes_{i\in\mathcal I}\E_V\sqrt{p_i},
                   \sqrt{Q_S^{\mathcal I}}\right\rangle\\
 &\le\prod_{i\in\mathcal I}\|\E_V\sqrt{p_i}\|_2 .
 \end{aligned}
\]
In the first line we marginalized and used Eq.~\eqref{eq:aff}. The second uses
independence of the gates of $V$ in disjoint cones at fixed $S$. The last
line follows from Cauchy--Schwarz since $\sqrt{Q_S^{\mathcal I}}$ has unit norm.

To estimate a factor, draw an independent copy $V'$ at fixed $S$ and write
$p_i'=p_i(S,V')$. Then
\[
 \begin{aligned}
 \E_S\|\E_V\sqrt{p_i}\|_2^2
 &=\E_{S,V,V'}F(p_i,p_i')\\
 &\le 1-\tfrac14\E_{S,V,V'}\|p_i-p_i'\|_2^2
 =1-v_i/2 .
 \end{aligned}
\]
We used Eq.~\eqref{eq:aff} and $\|p_i-p_i'\|_1^2\ge2\|p_i-p_i'\|_2^2$,
followed by the variance identity for independent copies.
The factors depend on disjoint gates of $S$, so averaging their product gives
\[
 \E_\Phi[1-\TV(P_\Phi,Q_S)]
 \le\prod_{i\in\mathcal I}\E_S\|\E_V\sqrt{p_i}\|_2
 \le\prod_{i\in\mathcal I}(1-v_i/2)^{1/2}
 \le\exp\left(-\tfrac14\sum_{i\in\mathcal I}v_i\right).
\]
The second inequality is Cauchy--Schwarz. Substituting
Eq.~\eqref{eq:predict-variance} and $|\mathcal I|\ge n/\chi_{m+1}$ proves
Eq.~\eqref{eq:predict}.
\end{proof}

\subsection{Amplitude damping with and without idle sites}

For amplitude damping with $0<\gamma<1$, put $u\coloneqq1-\gamma$. Then
$\|\mathbf b\|_2^2=\gamma^2$, $a=(2u+u^2)/15$ and, for measurement in the
computational basis, $h=u^2/(2u+u^2)>0$. If all layers cover all sites and
$L\ge m+2$, Proposition~\ref{prop:predict} gives an expected error tending
to one for $m=o(\log n)$, even for the known input $\proj0^{\otimes n}$.
The conditions $\mathbf b\ne0$ and $h>0$ have simple explanations. Unital
noise preserves the maximally mixed input, and when $\Pi B=0$ the measurement
is insensitive to the state before the final noise.

\inlinehead{Allowing idle sites and arbitrary local bases.}
For amplitude damping $\mathcal A_\gamma$, site coverage alone suffices under either noise schedule and arbitrary connectivity. For any fixed local measurement bases and $L\ge m+2b$,
\begin{equation}
 \E_\Phi[1-\TV(P_\Phi,Q_S)]\le
 \exp\left(-\frac{n\gamma^2 (u^2/5)^{m+b}}{24 b\chi_{m+b}}\right).
 \label{eq:idle}
\end{equation}
We first identify a hidden layer that acts on many sites. By site coverage,
some layer $V$ among the $b$ immediately before $S$ acts on at least $n/b$
sites. Let $S'$ consist of the $m'$ layers after $V$, so
$m\le m'\le m+b-1$. We may give the predictor all the gates in $S'$,
since it can ignore the additional layers.

At least $b$ layers precede $V$. Averaging over them gives a product input
to $V$ with factors $\mathcal A_\gamma^{k_i}(I/2)$, where $1\le k_i\le b$.
Indeed, the last averaged gate on each site replaces its support by the
maximally mixed state independently of the rest. With noise only on gate
outputs we have $k_i=1$. In either case the length of the Bloch vector at
site $i$ is $1-u^{k_i}\ge\gamma$.

Consider a site touched by $V$. In the variance bound of
Proposition~\ref{prop:predict}, each gate retains at least a fraction
$a=(2u+u^2)/15\ge u^2/5$ of the mean squared length by Eq.~\eqref{eq:local}.
An idle layer retains at least $u^2$, the smallest squared singular value of $B$.
For the final measurement, group the last gate on this site with the $r-1$ idle
layers that follow it. Put $r'=r$ for noise on all sites and $r'=1$ for noise
on gate outputs. Since $\Pi$ has rank one in any basis, the combined factor is at least
\[
 \frac{\normF{\Pi B^{r'}}^2}{15}\ge\frac{u^{2r}}{15}\ge\frac13\left(\frac{u^2}{5}\right)^r .
\]
Including the measurement factor $1/q=1/2$ and using $m'+1\le m+b$ gives
\[
 v_i\ge\frac{\gamma^2}{6}\left(\frac{u^2}{5}\right)^{m'+1}
 \ge \frac{\gamma^2}{6}\left(\frac{u^2}{5}\right)^{m+b}.
\]
Among the sites touched by $V$, we can choose at least $n/(b\chi_{m+b})$ with
disjoint backward cones down to $V$. Applying the affinity bound
$\exp(-\sum_i v_i/4)$ gives Eq.~\eqref{eq:idle}. Since $\chi_{m+b}\le4^{m+b}$,
its exponent tends to $-\infty$ for fixed $0<\gamma<1$ and $m\le c\log n$
whenever $0<c<1/\log(20/u^2)$. This proves part~(ii) of Theorem~\ref{thm:necessity}.

\inlinehead{Weak noise.}
On an alternating chain with amplitude damping, Eq.~\eqref{eq:sharper} gives $O(\gamma^{-1}\log(2+n\gamma))$ layers at fixed accuracy and failure probability. Tracking a single site loses a constant factor at every two-site gate even as $\gamma\to0$. The optimal dependence on $\gamma$ in this limit remains open.

\Needspace{12\baselineskip}
\makeatletter
\let\auto@bib@innerbib\@empty
\let\auto@bib\@empty
\let\write@bibliographystyle\relax
\makeatother
\renewcommand{\bibsection}{

\end{document}
\section*{References}}

\begin{thebibliography}{99}
\raggedright
\normalsize\setlength{\itemsep}{3.6pt}\setlength{\parskip}{0pt}
\bibitem{fefferman} B. Fefferman, S. Ghosh, M. Gullans, K. Kuroiwa, and K. Sharma,
Effect of nonunital noise on random-circuit sampling,
\href{https://doi.org/10.1103/PRXQuantum.5.030317}{PRX Quantum \textbf{5}, 030317 (2024)}.
\bibitem{mele} A.~A. Mele, A. Angrisani, S. Ghosh, S. Khatri, J. Eisert, D. Stilck Fran\c ca, and Y. Quek,
Noise-induced shallow circuits and the absence of barren plateaus,
\href{https://doi.org/10.1038/s41567-026-03245-z}{Nature Physics \textbf{22}, 751--756 (2026)}, \href{https://arxiv.org/abs/2403.13927v3}{\mbox{arXiv:2403.13927v3}}.
\bibitem{abin} D. Aharonov, M. Ben-Or, R. Impagliazzo, and N. Nisan,
Limitations of noisy reversible computation,
\href{https://arxiv.org/abs/quant-ph/9611028}{\mbox{arXiv:quant-ph/9611028}} (1996).
\bibitem{refrigerator} M. Ben-Or, D. Gottesman, and A. Hassidim,
Quantum refrigerator, \href{https://arxiv.org/abs/1301.1995}{\mbox{arXiv:1301.1995}} (2013).
\bibitem{shtanko} O. Shtanko and K. Sharma,
Complexity of local quantum circuits under nonunital noise,
\href{https://doi.org/10.1103/xwz2-wfr4}{PRX Quantum \textbf{6}, 030347 (2025)}, \href{https://arxiv.org/abs/2411.04819}{\mbox{arXiv:2411.04819}}.
\bibitem{angrisani} A. Angrisani, A.~A. Mele, M.~S. Rudolph, M. Cerezo, and Z. Holmes,
Simulating quantum circuits with arbitrary local noise using Pauli propagation,
\href{https://doi.org/10.1103/fb28-wlv2}{PRX Quantum \textbf{7}, 020313 (2026)}, \href{https://arxiv.org/abs/2501.13101v2}{\mbox{arXiv:2501.13101v2}}.
\bibitem{wallman} J.~J. Wallman, C. Granade, R. Harper, and S.~T. Flammia,
Estimating the coherence of noise,
\href{https://doi.org/10.1088/1367-2630/17/11/113020}{New J. Phys. \textbf{17}, 113020 (2015)}.
\bibitem{markov} I.~L. Markov and Y. Shi,
Simulating quantum computation by contracting tensor networks,
\href{https://doi.org/10.1137/050644756}{SIAM J. Comput. \textbf{38}, 963--981 (2008)}.
\bibitem{martinez} V. Martinez, A. Angrisani, E. Pankovets, O. Fawzi, and D. Stilck Fran\c ca,
Efficient simulation of parametrized quantum circuits under nonunital noise through Pauli backpropagation,
\href{https://doi.org/10.1103/j1gg-s6zb}{Phys. Rev. Lett. \textbf{134}, 250602 (2025)}.
\bibitem{memory} J. Nelson, J. Rajakumar, and M.~J. Gullans,
Non-Clifford gates are required for long-term memory,
\href{https://doi.org/10.4230/LIPIcs.CCC.2026.38}{CCC 2026, LIPIcs \textbf{383}, 38:1--38:13 (2026)}, \href{https://arxiv.org/abs/2510.08451}{\mbox{arXiv:2510.08451}}.
\bibitem{aharonov} D. Aharonov, X. Gao, Z. Landau, Y. Liu, and U. Vazirani,
A polynomial-time classical algorithm for noisy random circuit sampling,
\href{https://doi.org/10.1137/23M1596557}{SIAM J. Comput. (2026)}, \href{https://arxiv.org/abs/2211.03999}{\mbox{arXiv:2211.03999}}.
\bibitem{barak} B. Barak, C.-N. Chou, and X. Gao,
Spoofing linear cross-entropy benchmarking in shallow quantum circuits,
\href{https://arxiv.org/abs/2005.02421}{\mbox{arXiv:2005.02421}} (2020).
\bibitem{dalzell} A.~M. Dalzell, N. Hunter-Jones, and F.~G.~S.~L. Brand\~ao,
Random quantum circuits anticoncentrate in log depth,
\href{https://doi.org/10.1103/PRXQuantum.3.010333}{PRX Quantum \textbf{3}, 010333 (2022)}, \href{https://arxiv.org/abs/2011.12277v2}{\mbox{arXiv:2011.12277v2}}.
\bibitem{nelson} J. Nelson, J. Rajakumar, C. Yin, Y.~F. Zhang, and M.~J. Gullans,
A polynomial-time classical sampler for noisy quantum circuits from statistical mechanics,
\href{https://arxiv.org/abs/2610.00548}{\mbox{arXiv:2610.00548}} (2026).
\bibitem{iqp} S. Shravan, M. Raza, and A. Shlosberg,
Efficient simulation of noisy IQP circuits with amplitude-damping noise,
\href{https://arxiv.org/abs/2604.05036}{\mbox{arXiv:2604.05036}} (2026).
\bibitem{pu} L.-Y. Pu, C. Wang, X.-Y. Dong, Y. Wu, and D. Lv,
Efficient classical algorithm for non-unital noisy quantum circuit sampling,
\href{https://arxiv.org/abs/2612.01582}{\mbox{arXiv:2612.01582}} (2026).
\bibitem{lee} S.-u. Lee, S. Ghosh, C. Oh, K. Noh, B. Fefferman, and L. Jiang,
Classical simulation of noisy random circuits from exponential decay of correlation,
\href{https://arxiv.org/abs/2510.06328v2}{\mbox{arXiv:2510.06328v2}} (2026).
\bibitem{franca} D. Stilck Fran\c ca and R. Garc\'ia-Patr\'on,
Limitations of optimization algorithms on noisy quantum devices,
\href{https://doi.org/10.1038/s41567-021-01356-3}{Nature Physics \textbf{17}, 1221--1227 (2021)}.
\bibitem{deshpande} A. Deshpande, P. Niroula, O. Shtanko, A.~V. Gorshkov, B. Fefferman, and M.~J. Gullans,
Tight bounds on the convergence of noisy random circuits to the uniform distribution,
\href{https://doi.org/10.1103/PRXQuantum.3.040329}{PRX Quantum \textbf{3}, 040329 (2022)}.
\bibitem{gaorouze} L. Gao and C. Rouz\'e,
Complete entropic inequalities for quantum Markov chains,
\href{https://doi.org/10.1007/s00205-022-01785-1}{Arch. Ration. Mech. Anal. \textbf{245}, 183--238 (2022)}, \href{https://arxiv.org/abs/2102.04146v3}{\mbox{arXiv:2102.04146v3}}.

\bibitem{gaojunge} L. Gao, M. Junge, N. LaRacuente, and H. Li,
Complete positivity order and relative entropy decay,
\href{https://doi.org/10.1017/fms.2024.117}{Forum of Mathematics, Sigma \textbf{13}, e31 (2025)}, \href{https://arxiv.org/abs/2209.11684}{\mbox{arXiv:2209.11684}}.
\bibitem{gaozhao} L. Gao and L. Zhao, Tight entropy contraction of generalized quantum depolarization, \href{https://arxiv.org/abs/2608.19685}{\mbox{arXiv:2608.19685}} (2026).
\bibitem{watrous} J. Watrous, \emph{The Theory of Quantum Information} (Cambridge University Press, Cambridge, 2018), \href{https://cs.uwaterloo.ca/~watrous/TQI/}{author's electronic edition}.
\bibitem{noh} K. Noh, L. Jiang, and B. Fefferman,
Efficient classical simulation of noisy random quantum circuits in one dimension,
\href{https://doi.org/10.22331/q-2020-09-11-318}{Quantum \textbf{4}, 318 (2020)}.
\bibitem{cheng} S. Cheng, C. Cao, C. Zhang, Y. Liu, S.-Y. Hou, P. Xu, and B. Zeng,
Simulating noisy quantum circuits with matrix product density operators,
\href{https://doi.org/10.1103/PhysRevResearch.3.023005}{Phys. Rev. Research \textbf{3}, 023005 (2021)}.
\bibitem{wei} Z.-Y. Wei, J. Rajakumar, J. Nelson, J. Eisert, D. Malz, M.~J. Gullans, and A.~V. Gorshkov,
Noise-induced suppression of MPO truncation errors in noisy random circuits and Lindbladian dynamics,
\href{https://arxiv.org/abs/2603.20400v2}{\mbox{arXiv:2603.20400v2}} (2026).
\bibitem{cichy} S. Cichy, P.~K. Faehrmann, L. Bittel, J. Eisert, and H. Pashayan,
Classical simulation of noisy quantum circuits via locally entanglement-optimal unravelings,
\href{https://doi.org/10.1103/jj2r-y777}{Phys. Rev. A \textbf{114}, 022430 (2026)}, \href{https://arxiv.org/abs/2508.05745v2}{\mbox{arXiv:2508.05745v2}}.
\bibitem{napp} J.~C. Napp, R.~L. La Placa, A.~M. Dalzell, F.~G.~S.~L. Brand\~ao, and A.~W. Harrow,
Efficient classical simulation of random shallow 2D quantum circuits,
\href{https://doi.org/10.1103/PhysRevX.12.021021}{Phys. Rev. X \textbf{12}, 021021 (2022)}.
\bibitem{zhang} Y.~F. Zhang, S.-u. Lee, L. Jiang, and S. Gopalakrishnan,
Classically sampling noisy quantum circuits in quasi-polynomial time under approximate Markovianity,
\href{https://arxiv.org/abs/2510.06324}{\mbox{arXiv:2510.06324}} (2025).
\bibitem{koenig} R. K\"onig and M. Tomamichel,
Parallel classical simulation of noisy shallow circuits: no quantum advantage in 1D,
\href{https://arxiv.org/abs/2609.39448}{\mbox{arXiv:2609.39448}} (2026).
\bibitem{fawzi} O. Fawzi, A. M\"uller-Hermes, and A. Shayeghi,
A lower bound on the space overhead of fault-tolerant quantum computation,
\href{https://doi.org/10.4230/LIPIcs.ITCS.2022.68}{ITCS 2022, LIPIcs \textbf{215}, 68:1--68:20 (2022)}, \href{https://arxiv.org/abs/2202.00119}{\mbox{arXiv:2202.00119}}.
\bibitem{quek} Y. Quek, D. Stilck Fran\c ca, S. Khatri, J.~J. Meyer, and J. Eisert,
Exponentially tighter bounds on limitations of quantum error mitigation,
\href{https://doi.org/10.1038/s41567-024-02536-7}{Nature Physics \textbf{20}, 1648--1658 (2024)}, \href{https://arxiv.org/abs/2210.11505v3}{\mbox{arXiv:2210.11505v3}}.
\bibitem{ibarrondo} R. Ibarrondo and D. Stilck Fran\c ca,
Average contraction coefficients of quantum channels, preprint
\href{https://arxiv.org/abs/2508.08214}{\mbox{arXiv:2508.08214}} (2025).
\bibitem{percolated} J. Nelson, J. Rajakumar, and M.~J. Gullans,
Limitations of noisy geometrically local quantum circuits,
\href{https://arxiv.org/abs/2510.06346v2}{\mbox{arXiv:2510.06346v2}} (2026).
\bibitem{harrowlow} A.~W. Harrow and R.~A. Low,
Random quantum circuits are approximate 2-designs,
\href{https://doi.org/10.1007/s00220-009-0873-6}{Commun. Math. Phys. \textbf{291}, 257--302 (2009)}, \href{https://arxiv.org/abs/0802.1919v3}{\mbox{arXiv:0802.1919v3}}.
\bibitem{bfp} R. Bissacot, R. Fern\'andez, and A. Procacci,
On the convergence of cluster expansions for polymer gases,
\href{https://doi.org/10.1007/s10955-010-9956-1}{J. Stat. Phys. \textbf{139}, 598--617 (2010)}.
\bibitem{moitra} A. Moitra,
Approximate counting, the Lov\'asz local lemma, and inference in graphical models,
\href{https://doi.org/10.1145/3268930}{J. ACM \textbf{66}, 10 (2019)}.
\bibitem{chengpeps} S. Cheng,
Bath-induced locality in random projected entangled pair states: classical simulability, sampling, and the sign problem,
\href{https://arxiv.org/abs/2612.16862}{\mbox{arXiv:2612.16862}} (2026).
\bibitem{cutoff} M.~J. Kastoryano, D. Reeb, and M.~M. Wolf,
A cutoff phenomenon for quantum Markov chains,
\href{https://doi.org/10.1088/1751-8113/45/7/075307}{J. Phys. A \textbf{45}, 075307 (2012)}, \href{https://arxiv.org/abs/1111.2123v2}{\mbox{arXiv:1111.2123v2}}.
\end{thebibliography}
